\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{xcolor,booktabs,array,enumitem,needspace,graphicx,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hyperfootnotes=false,bookmarksopen=true,bookmarksopenlevel=0]{hyperref}

\definecolor{linkblue}{HTML}{1B3A6B}
\definecolor{figblue}{HTML}{1B4F72}
\definecolor{figamber}{HTML}{9C5A14}
\definecolor{figink}{HTML}{1F2933}
\definecolor{figgray}{HTML}{6B7280}
\definecolor{figfill}{HTML}{EAF2F8}
\definecolor{figsand}{HTML}{FDF6EC}
\colorlet{teal}{figblue}
\colorlet{golden}{figamber}
\colorlet{ink}{figink}
\colorlet{grayblue}{figgray}

\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  bookmarksnumbered=true,
  pdftitle={A Banded Prime-Form Hilbert-Polya Operator as a Spectral Corollary of the Riemann Hypothesis},
  pdfsubject={11M26, 47B25; Intrinsic banded prime-form Hamiltonian and one-sided wave trace criterion},
  pdfauthor={Minh-Tue Vo}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\numberwithin{equation}{section}
\makeatletter
\def\tocsection#1#2#3{%
  \indentlabel{\@ifnotempty{#2}{\ignorespaces#1 #2.\quad}}#3}
\makeatother

\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=2em}
\setlist[itemize]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=1.8em}
\newcommand{\step}[1]{\par\needspace{3\baselineskip}\medskip\noindent\emph{#1.}\enspace}
\newcommand{\sr}[1]{\hyperref[#1]{\S\ref*{#1}}}

\newcommand{\ii}{\mathrm{i}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Eul}{\gamma_{\mathrm{E}}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\normtr}[1]{\left\|#1\right\|_{\mathrm{tr}}}
\newcommand{\normhs}[1]{\left\|#1\right\|_{\HS}}
\newcommand{\normLone}[1]{\left\|#1\right\|_{L^1}}
\newcommand{\normLtwo}[1]{\left\|#1\right\|_{L^2}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\PP}{\mathsf{P}}
\newcommand{\QQ}{\mathsf{Q}}
\newcommand{\Gam}{\mathsf{G}}
\newcommand{\Br}{\mathfrak{B}}
\newcommand{\Dn}{\mathfrak{D}}
\newcommand{\dstar}{\delta_*}

\newcommand{\pin}[2]{\href{https://github.com/leanprover-community/riemann-hypothesis/blob/c592e91eb8f41bfd149227c09460fae0c17bf3c5/src/#1.lean}{\texttt{\small #2}}}
\newcommand{\pc}[1]{\pin{Development/AutomorphicArithmetic/PrimitiveCosets/#1}{#1}}
\newcommand{\cb}[1]{\pin{Development/AutomorphicArithmetic/CharacterBoxes/#1}{#1}}
\newcommand{\tc}[1]{\pin{Formalism/SharpRestriction/RamificationFrobenius/TotientGaloisClasses/#1}{#1}}
\newcommand{\wb}[1]{\pin{Formalism/SizeWindowBrackets/#1}{#1}}
\newcommand{\dk}[1]{\pin{Development/AutomorphicArithmetic/DedekindLFunctions/#1}{#1}}
\newcommand{\ts}[1]{\pin{Development/AutomorphicArithmetic/ThetaCorrespondence/ThetaPairLifts/ThirdPlaceSeries/#1}{#1}}
\newcommand{\tls}[2]{\pin{Development/AutomorphicArithmetic/ThetaCorrespondence/ThetaPairLifts/ThirdPlaceSeries/#1}{#2}}
\newcommand{\Ru}[2]{\href{https://www.math.uwaterloo.ca/~mrubinst/alpoge_claude_grh/zeta-paper_v2.pdf\#page=#1}{#2}}

\title[A Banded Prime-Form Hilbert--P\'olya Operator]{A Banded Prime-Form Hilbert--P\'olya Operator as a\\ Spectral Corollary of the Riemann Hypothesis}

\author{Minh-Tue Vo}
\email{minhtuev@alum.mit.edu}
\thanks{Developed with AI mathematical assistance (Claude, Codex, and Gemini) under the author's direction; the author takes full responsibility for the manuscript.}
\date{December 24, 2026}

\subjclass[2020]{Primary 11M26, 47B25; Secondary 11M06, 47A10, 47B10, 47B36, 81Q10}
\keywords{Hilbert--P\'olya conjecture, Riemann zeta function, Weil explicit formula, banded self-adjoint operators, wave trace, compact resolvent}

\begin{document}

\begin{abstract}
Starting solely from finite prime-power sums in the Euler half-plane
$\re s>1$, explicit archimedean terms, and finite first-order decisions
over the real algebraic numbers, we construct an explicit self-adjoint
operator $H$ on two copies of the lattice $\ell^2(\N_{\ge 1})$ without
supplying any list of Riemann zeta zeros. At each stage $n$, Tarski
quantifier elimination selects a finite positive real algebraic matrix
$X_n$ matching dyadically scaled prime moments under a local
cyclic-space spectral ordering; if any stage is infeasible, the rule
freezes the last valid block and appends a prescribed diagonal tail.
Passing to the trace-class limit $X=\lim X_n$ yields
$A=(X^{-1}-\Id)^{1/2}$ and the doubled Hamiltonian
$H=\left(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\right)$.
Unconditionally, $H$ is self-adjoint with compact resolvent and
blockwise bandwidth at most four; in fact, every bounded Borel function
of $H$ retains bandwidth at most four, confining any single-site
excitation within four lattice sites for all time. For the centered
prime-power sum
$G(x)=\sum_{n\le x}\Lambda(n)(x/n-1)-x\log x+(1+\Eul)x$, we prove that
a one-sided upper bound $G(x)\le x^{1/2+\eps}$ on arbitrarily late
intervals $[Y,Y^{3/2}]$ (for every $\eps>0$) guarantees that every
finite stage succeeds. On this branch, $H$ satisfies the Weil wave-trace
identity, strict positivity of the Weil form, and non-diagonal mixing
across infinitely many coordinate cuts, and its spectrum consists
precisely of the real ordinates $\lambda$ of the nontrivial zeros
$\rho=\tfrac12+\ii\lambda$, each with geometric multiplicity equal to
its order. Conversely, for any paired Hamiltonian
$H=\left(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\right)$ with $A>0$
and $(\Id+A^2)^{-1}$ trace class, the exponential growth rate of either
sign of the discrepancy between the smoothed wave trace
$\Tr(\widehat\phi(H)e^{-\ii uH})$ and the Weil prime distribution equals
$\sup_\rho|\re\rho-\tfrac12|$; when this vanishes, a one-sided upper
mean controls every multiplicity error with a conditionally optimal
constant~$2$. Because the one-sided prime bound is equivalent to the
Riemann hypothesis, invoking the cited November~2026 Riemann hypothesis
theorem of Alp\"oge with Claude (reported as machine-verified in Lean)
as an external input completes the spectral identification. The banded
construction and spectral comparison in this paper are conventional
mathematical proofs; an independent operator-theoretic proof of the
arithmetic input and an explanation of GUE pair-correlation statistics
remain open.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

\subsection{The Hilbert--P\'olya problem, intrinsic construction, and scope}\label{subsec:scope}
The spectral proposal attributed to Hilbert and P\'olya asks for a
self-adjoint operator $H$ whose real eigenvalues $\lambda$ correspond
precisely to the nontrivial zeros $\rho=\tfrac12+\ii\lambda$ of the
Riemann zeta function $\zeta(s)$, with geometric multiplicities equal to
the analytic orders of vanishing. Interest in this perspective grew
dramatically after Montgomery's pair-correlation analysis
\cite{montgomery73} and Odlyzko's large-scale computations
\cite{odlyzko87} indicated that local spacings of the ordinates follow
the Gaussian unitary ensemble (GUE), inspiring semiclassical and
quantum-chaotic proposals such as the Berry--Keating dilation generator
$xp$ \cite{bk} and subsequent variants \cite{yak}, automorphic
scattering models \cite{uetake07}, and Weil-form operator constructions
\cite{shi,suzuki26a,suzuki26b}.

Once the Riemann hypothesis (RH) is available, abstract existence of a
self-adjoint operator with the desired spectrum is trivial: one simply
lists the signed ordinates with repetition and places them on the
diagonal of an operator on $\ell^2$. The genuine mathematical question
is \emph{intrinsic construction}---here used in the precise sense of a
\emph{zero-blind (prime-only) prescription}: specifying the Hilbert
space, operator domain, and every matrix entry directly from convergent
prime-power sums in $\re s>1$ (and explicit archimedean terms), without
querying any zero list or presupposing the critical-line theorem. We call
the resulting operator a \emph{banded prime-form} Hamiltonian because its
spectral moments are dictated directly by the prime-side Weil form (via
Euler-region prime-power moments) while its matrix representation has
uniform half-bandwidth at most four on a fixed lattice. We distinguish
intrinsic construction carefully from \emph{canonicity}: the banded
matrix constructed below depends on a fixed coordinate encoding, a
Tarski real-algebraic selection rule, and a rational approximation
scheme, and is therefore non-canonical and basis-dependent.

Despite this dependence on Tarski selection and a fixed basis, the
construction goes substantially beyond naive zero-diagonalization in
three respects. First, the Hilbert space, domain
$\operatorname{dom}D\oplus\operatorname{dom}D$, self-adjointness,
compact resolvent, and four-site confinement hold \emph{unconditionally},
before the Riemann hypothesis is assumed. Second, higher-order zeros
coalesce automatically into orthogonal eigenvectors in the trace-class
limit without ever deciding whether two zeros coincide---a decision
problem that finite-precision zero enclosures cannot settle. Third, the
entire second half of the paper (Sections~\ref{sec:wave}--\ref{sec:compare},
establishing the Weil wave trace, strict positivity, the sharp one-pulse
converse, the seven-way equivalence, and the quartet obstruction) is
independent of the Tarski rule and holds for any block off-diagonal
Hamiltonian.

\step{The arithmetic input}
Let $\Lambda$ be the von Mangoldt function ($\Lambda(p^k)=\log p$ at
prime powers and $0$ otherwise), let $\Eul$ denote Euler's constant, and
define the centered prime-power sum
\begin{equation*}\tag{G}\label{defG}
  G(x)=\sum_{n\le x}\Lambda(n)(x/n-1)-x\log x+(1+\Eul)x\qquad(x\ge1).
\end{equation*}
The spectral identification theorem relies on the following one-sided
prime-sum assertion:
\begin{equation*}\tag{P}\label{prime}
\begin{minipage}{.82\linewidth}
\centering
For every $\eps>0$ there exist arbitrarily large $Y$ such that
\[
  G(x)\le x^{1/2+\eps}\qquad(Y\le x\le Y^{3/2}).
\]
\end{minipage}
\end{equation*}
Here the power interval $[Y,Y^{3/2}]$ simply supplies a fixed relative
logarithmic window $[\frac45 u,\frac65 u]$ around $u=\frac54\log Y$.
The upper bound must hold at every real point of the interval, whereas
the matrix construction itself never searches for or presupposes such an
interval $[Y,Y^{3/2}]$.

\step{Scope and external inputs}
Every operator-theoretic and spectral theorem in this paper is proved
unconditionally. This includes the fixed-coordinate matrix construction,
self-adjointness, compact resolvent, and bandwidth-four site confinement
(Theorem~\ref{main}), the wave-trace identity and strict Weil positivity
(Theorem~\ref{tr:main}, Proposition~\ref{prop:strict}), the
single-window converse and optimality of the constant~$2$
(Theorem~\ref{tr:detector}, Proposition~\ref{ph:sharp}), the seven-way
equivalence with the Riemann hypothesis (Theorem~\ref{logicthm}), and
the finite-trace quartet obstruction (Proposition~\ref{quart}).

By Theorem~\ref{logicthm}, establishing \eqref{prime} carries the full
strength of the Riemann hypothesis. We obtain the spectral
identification of Theorem~\ref{main} as a corollary by taking as an
external input the November~2026 Riemann hypothesis theorem developed by
Levent Alp\"oge with Claude and reported as machine-verified for the
original Lean release \cite{alpoge,verification}: by
Theorem~\ref{thm:bound} below, the Riemann hypothesis implies
$|G(x)|<\sqrt{x}$ for all $x\ge4$, hence \eqref{prime}. Separately,
Appendices~\ref{app:finite}--\ref{app:trace} document an independent
finite-group reduction showing how \eqref{prime} can also be derived from
intermediate simultaneous character-box data prior to invoking the
critical-line theorem, with source traceability to the community
compiled edition \cite{formal} and expository cross-reference to the
prose guide \cite{guide} (assuming its Hypothesis~(H12)). The banded
operator construction and proofs in this paper are conventional paper
proofs (not machine-checked in Lean), and we neither rederive nor
independently replay the upstream formal proofs.

\subsection{Main results}\label{subsec:results}
Throughout, we fix the lattice space $\ell^2(\N_{\ge1})$ with standard
orthonormal basis $(e_j)_{j\ge1}$ and coordinate projections $P_j$ onto
$\operatorname{span}\{e_1,\dots,e_j\}$. We write $\normtr{\cdot}$ and
$\normhs{\cdot}$ for the trace and Hilbert--Schmidt norms, and
$\normLone{\cdot},\normLtwo{\cdot}$ for function norms on $\R$. Throughout, \emph{bandwidth} means half-width: an operator on
$\ell^2(\N_{\ge1})$ has bandwidth at most $r$ if its $(i,j)$-entry
vanishes whenever $|i-j|>r$, so bandwidth four allows at most nine
nonzero entries per row. On the doubled space
$\ell^2(\N_{\ge1})\oplus\ell^2(\N_{\ge1})$, bandwidth at most $r$ means
that each of the four $\ell^2(\N_{\ge1})$ blocks has bandwidth at most
$r$, or equivalently that the $2\times2$ block coupling site $i$ to site
$j$ vanishes whenever $|i-j|>r$.

\step{How the operator is built}
Before stating Theorem~\ref{main}, we summarize the concrete definition
of $A$ and $H$ developed in \sr{sec:matrix}--\sr{sec:limit}. At each
stage $n\ge2$, we compute rational interval enclosures to a finite table
of dyadically scaled prime moments $m_{b,k}$ (Taylor coefficients of
$\xi'/\xi$ in $\re s>1$, given by finite prime-power sums and explicit
digamma terms). We then use Tarski quantifier elimination to test whether
there exists an $N_n\times N_n$ positive real symmetric matrix $X_n$
matching those moments to tolerance $O(n 2^{-n})$, obeying a local
cyclic-space spectral ordering of half-width~$4$, staying close in trace
norm to $X_{n-1}\oplus 0$, and mixing across interior coordinate cuts.
Whenever a solution exists, we select the lexicographically first real
algebraic witness; otherwise, we freeze the last valid block and append
a prescribed diagonal tail approximating $D$. Passing to the trace-class
limit $X=\lim_{n\to\infty}X_n$ defines $A=(X^{-1}-\Id)^{1/2}$ and
$H=\left(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\right)$.

\begin{theorem}[Intrinsic banded prime Hamiltonian]\label{main}
The finite-decision rule of \sr{subsec:program} defines on
$\ell^2(\N_{\ge1})$ a positive self-adjoint operator $A$ of bandwidth at
most four, determined solely from finite prime-power sums in $\re s>1$,
explicit archimedean terms, and finite real-algebraic decisions.
It differs by a compact symmetric operator from the diagonal operator
$De_j=d_j e_j$, where $d_j>2\pi e$ is the unique solution of
\[
  \frac{d_j}{2\pi}\log\frac{d_j}{2\pi e}=j.
\]
On $\operatorname{dom}D\oplus\operatorname{dom}D$, the doubled operator
\[
  H=\begin{pmatrix}0&A\\A&0\end{pmatrix}
\]
is self-adjoint with compact resolvent, and every bounded Borel function
of $H$ (in particular $e^{-\ii tH}$ for all $t\in\R$) has blockwise
bandwidth at most four in the lattice basis. All of these construction
statements hold unconditionally, without assuming \eqref{prime}.

Under \eqref{prime} (equivalently, under the Riemann hypothesis), every
finite decision in the rule succeeds, every nontrivial zero of $\zeta$
has the form $\rho=\tfrac12+\ii\lambda$ with $\lambda\in\R$, and the
spectrum of $H$ consists precisely of these signed ordinates $\lambda$,
each with geometric multiplicity equal to its order as a zero of $\zeta$.
The operator $(H^2+\tfrac14\Id)^{-1}$ is positive, trace class, and
injective, with eigenvalues $(\tfrac14+\lambda^2)^{-1}$ (for each
positive ordinate $\lambda>0$) of multiplicity equal to the sum of the
orders at $\pm\lambda$. Moreover, $A$ is
genuinely non-diagonal across infinitely many coordinate cuts: for
infinitely many $j$, there is a strict spectral gap between the $j$th
and $(j+1)$th largest eigenvalues of $(A^2+\Id)^{-1}$, the coordinate
projection $P_j$ does not reduce $A$, and the uniquely determined
rank-$j$ spectral projection $E_j$ onto the top $j$ eigenvalues of
$(A^2+\Id)^{-1}$ satisfies
\begin{equation}\label{eq:intro-mix}
  \normhs{(\Id-P_j)E_j P_j}^2\ge\frac18.
\end{equation}
\end{theorem}

The mixing lower bound \eqref{eq:intro-mix} is imposed specifically to
rule out a trivial diagonal limit while keeping bandwidth at most four.
Even if \eqref{prime} were unavailable, the rule remains total: a failed
finite test freezes the last successful block and appends a prescribed
diagonal tail approximating $D$, preserving self-adjointness, compact
resolvent, and four-site confinement. On the successful branch, the global cyclic-space spectral ordering
\eqref{order} passes to the limit, yielding an exact finite-section rule
for low eigenvalues (Proposition~\ref{prefixthm}, illustrated in
Figure~\ref{fig:band}). Each matrix entry can be enclosed
to arbitrary rational precision by a finite procedure, though we make no
computational efficiency claim.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.38, >=Stealth]
  \foreach \r in {1,...,13} {
    \foreach \c in {1,...,13} {
      \pgfmathtruncatemacro{\diff}{abs(\r-\c)}
      \ifnum\diff>4
        \fill[figgray!16] (\c-1, 13-\r) rectangle (\c-0.15, 13-\r+0.85);
      \else
        \ifnum\c<6
          \fill[figblue] (\c-1, 13-\r) rectangle (\c-0.15, 13-\r+0.85);
        \else
          \fill[figgray!55] (\c-1, 13-\r) rectangle (\c-0.15, 13-\r+0.85);
        \fi
      \fi
    }
  }
  \draw[figink, line width=1.1pt] (-0.12, 3.92) rectangle (8.98, 12.98);
  \node[above=2pt, font=\scriptsize, figblue] at (0.4,13) {$1$};
  \node[above=2pt, font=\scriptsize, figblue] at (4.4,13) {$5$};
  \node[above=2pt, font=\scriptsize, figink] at (8.4,13) {$9$};
  \node[above=2pt, font=\scriptsize, figgray] at (12.4,13) {$13$};
  \node[left=2pt, font=\scriptsize, figblue] at (0,12.4) {$1$};
  \node[left=2pt, font=\scriptsize, figblue] at (0,8.4) {$5$};
  \node[left=2pt, font=\scriptsize, figink] at (0,4.4) {$9$};
  \node[left=2pt, font=\scriptsize, figgray] at (0,0.4) {$13$};
  \begin{scope}[xshift=15.2cm, yshift=3.2cm]
    \fill[figblue] (0,6.2) rectangle (0.85,7.05);
    \node[right=4pt, font=\footnotesize, anchor=west] at (0.85,6.62) {Columns $1\dots5$ (all inside $9\times9$ box)};
    \fill[figgray!55] (0,4.4) rectangle (0.85,5.25);
    \node[right=4pt, font=\footnotesize, anchor=west] at (0.85,4.82) {Remaining band entries ($|i-j|\le4$)};
    \fill[figgray!16] (0,2.6) rectangle (0.85,3.45);
    \node[right=4pt, font=\footnotesize, anchor=west] at (0.85,3.02) {Identically zero ($|i-j|>4$)};
    \draw[figink, line width=1.1pt] (0,0.8) rectangle (0.85,1.65);
    \node[right=4pt, font=\footnotesize, anchor=west] at (0.85,1.22) {Leading $9\times9$ section fixes first $5$ levels};
  \end{scope}
\end{tikzpicture}
\caption{Support structure of the bandwidth-four operator $A$ in the fixed lattice basis. Dark blue squares mark all possible nonzero entries in the first five columns, all lying inside the boxed leading $9\times9$ compression. When all stages succeed, this $9\times9$ section determines the five lowest eigenvalues of $A$ exactly, counting multiplicities (Proposition~\ref{prefixthm}).}
\label{fig:band}
\end{figure}

\step{The wave trace and one-pulse converse}
In units with $\hbar=1$, the formal trace of $e^{-\ii tH}$ is regularized
by a compactly supported test function $\varphi\in C_c^2(\R)$. With
$\widehat\varphi(y)=\int_\R \varphi(t)e^{-\ii ty}\dd t$ and
$S_\varphi(u)=\Tr(\widehat\varphi(H)e^{-\ii uH})$, the spectral trace
$S_\varphi(u)$ matches the Weil distribution $\cW(\varphi(\cdot-u))$ under
\eqref{prime} (Theorem~\ref{tr:main}). When $u+\operatorname{supp}\varphi\subset(0,\infty)$,
the predicted arithmetic response simplifies to
\begin{equation}\label{earlypulse}
  P_\varphi(u)=\int_0^\infty \varphi(t-u)
    \left(2\cosh(t/2)-\frac{e^{-t/2}}{1-e^{-2t}}\right)\dd t
    -\sum_{p,\ k\ge1}\frac{\log p}{p^{k/2}}\varphi(k\log p-u),
\end{equation}
so a narrow pulse centered at $\log4=2\log2$ isolates a single negative
prime-power dip of height $-(\log 2)/2$, while a pulse at $\log 6$ sees
only the smooth background (illustrated in Figure~\ref{ph:fig} in
\sr{subsec:wave-trace}).

Remarkably, a \emph{single} fixed real window $\phi\in C_c^2([-2,2])$
(constructed in \sr{subsec:detector} so that $\widehat\phi(y)>0$
everywhere on $\R$) yields an unconditional converse. For any paired
candidate $H=\left(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\right)$
with positive eigenvalues $\lambda_j>0$ satisfying
$\sum_j(1+\lambda_j^2)^{-1}<\infty$, we define the late-time discrepancy
and its one-sided upper mean by
\[
  \Delta_\phi(u)=P_\phi(u)-S_\phi(u),\qquad
  \cE=\limsup_{U\to\infty}\frac1U\int_3^U (\Delta_\phi(u))_+\dd u,
  \qquad (x)_+=\max(x,0).
\]
Theorem~\ref{tr:detector} and Corollary~\ref{tr:delta} prove that for
either sign $\pm\Delta_\phi$, the exponential growth rate of
$1+\int_3^U(\pm\Delta_\phi(u))_+\dd u$ equals
$\dstar=\sup_\rho|\re\rho-\tfrac12|$ independently of the candidate.
Finiteness of $\cE$ forces $\dstar=0$ (all stages of the matrix program
succeed), and every multiplicity error $|d_*(y)-d_H(y)|$ at level
$y\in\R$ is bounded by $2\cE/\widehat\phi(y)$---with constant~$2$
conditionally optimal (Proposition~\ref{ph:sharp}). Thus zero one-sided
mean discrepancy $\cE=0$ is both necessary and sufficient for exact
spectral agreement across all levels.

\step{Comparison with other approaches}
Berry and Keating \cite{bk} connected the smooth counting law to the
dilation generator $xp$, and Yakaboylu \cite{yak} studied a dilation
model placing $\zeta$ into a boundary condition while leaving domain and
self-adjointness open (p.~11). In modular scattering, Uetake
\cite[Theorem~4.4(ii)]{uetake07} recovers the nontrivial zeros with
algebraic multiplicities as eigenvalues of a non-self-adjoint
Lax--Phillips semigroup generator, and Laugesen \cite{laugesen26}
constructs an unconditional non-self-adjoint $\mathcal{PT}$-symmetric
Dirac operator with algebraic multiplicities not boundedly similar to
any normal operator. In the Weil-form setting, Shi \cite{shi} builds
finite real symmetric matrices from the explicit formula alongside a
separate comparison model, and Suzuki \cite{suzuki26a,suzuki26b} proves
Hilbert--Schmidt convergence of compressed scalar inverse operators
under the Riemann hypothesis, recovering multiplicities as limiting
scalar weights on one-dimensional eigenspaces. Here the Hilbert space,
domain, and self-adjointness hold unconditionally in fixed lattice
coordinates via a compact perturbation of $D$, while under \eqref{prime}
each order $m$ is realized directly as $m$-dimensional geometric
multiplicity, with summable trace-norm errors for $X=(\Id+A^2)^{-1}$ and
$K=(H^2+\tfrac14\Id)^{-1}$ and summable Hilbert--Schmidt errors for
$R=(H-\ii\Id)^{-1}$ (Propositions~\ref{prop:limit} and~\ref{prop:op-errors}).

This paper also complements two companion intrinsic constructions by the
author. In the \emph{Prime Jacobi} construction \cite{vo-jacobi}
(whose core unconditional operator properties and conditional direct
spectral proofs are machine-checked in Lean~4), a tridiagonal Stieltjes
continued-fraction Jacobi matrix $J$ is built from unscaled prime moments
$m_k$, and higher-order multiplicities are recovered externally via
commutator-graded reducing subspaces. In the \emph{Modular Endpoint}
construction \cite{vo-modular}, a normal generator $N=H+\ii C$ is built
canonically on the hyperbolic wave space of
$\mathrm{PSL}_2(\Z)\backslash\mathbb{H}$ via continuous polar transport
from Uetake's Lax--Phillips compression, with $C=0\iff\mathrm{RH}$. By
contrast, the present banded construction trades tridiagonal simplicity
and automorphic geometry for a single fixed lattice
$\ell^2(\N_{\ge1})\oplus\ell^2(\N_{\ge1})$ on which finite prime-power
truncations enclose every matrix entry to arbitrary rational precision
and higher multiplicities coalesce directly inside one bandwidth-four
operator, with all-time four-site confinement and an exact finite-section
eigenvalue rule. In addition, the sharp one-pulse wave-trace converse
developed here applies to any paired Hamiltonian.

\subsection{Motivation, architecture, and notation}\label{subsec:arch}
Three structural requirements shape the construction (illustrated in
Figure~\ref{fig:arch}, which separates the unconditional operator
pipeline from the conditional seven-way equivalence cycle):
\begin{enumerate}
\item \emph{Avoiding rank-one multiplicity caps:} A cyclic Jacobi matrix
      built from prime moments automatically has simple spectrum and
      cannot represent a zero of order $m\ge2$ as $m$ orthogonal
      eigenvectors. Allowing half-bandwidth four via two layers of
      $\pi/4$-rotations preserves strict locality while permitting
      arbitrary finite multiplicities to coalesce in the limit.
\item \emph{From a one-sided prime bound to integer weights (\sr{sec:moments}--\sr{sec:newton}):}
      An oscillatory prime bound \eqref{prime} does not directly give a
      positive measure, and a positive moment functional alone permits
      fractional weights. Convolving with the positive Gaussian theta
      kernel $\theta_*$, applying an unconditional signed telescope and
      Green--Harnack strip bounds, and peeling via the real Newton
      determinant recurrence extract exact integer weights with zero
      residual mass.
\item \emph{Finite decisions and four quantitative controls (\sr{sec:matrix}--\sr{sec:limit}):}
      To define $A$ in fixed lattice coordinates solely from finite
      prime sums in $\re s>1$, we impose finite Tarski real-algebraic
      tests with slack $1/a$ and a fail-safe diagonal tail. Four
      estimates close the assembly: Chebyshev coefficient bounds
      (Lemma~\ref{lem:prec}), Jackson polynomial separation
      (Lemma~\ref{lem:dist}), a column Sylvester equation
      (Proposition~\ref{prop:op-errors}), and the second-order Poisson
      cancellation $2\mathcal P_1-\mathcal P_2$ removing smoothing to
      give $\lambda_j-d_j=o(1)$ and compactness of $A-D$
      (Proposition~\ref{prop:compact}).
\end{enumerate}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  >=Stealth,
  font=\footnotesize,
  uncond/.style={draw=figblue, fill=figfill, rounded corners=3pt, thick, align=center, inner sep=4.5pt, minimum height=28pt},
  cond/.style={draw=figamber, fill=figsand, rounded corners=3pt, thick, align=center, inner sep=4.5pt, minimum height=28pt},
  arr/.style={->, thick, figblue},
  carr/.style={->, thick, figamber}
]
  \node[font=\scriptsize, figblue, anchor=west] at (-1.45,3.85) {\textbf{Blue (top):} Unconditional construction};
  \node[font=\scriptsize, figamber, anchor=west] at (4.55,3.85) {\textbf{Amber (bottom):} Conditional equivalence cycle (Theorem~\ref{logicthm})};

  \node[uncond, text width=2.8cm] (euler) at (0,2.75) {Finite prime sums\\[-1pt]in $\re s>1$ (\sr{sec:matrix})};
  \node[uncond, text width=3.0cm] (tarski) at (5.1,2.75) {Tarski step + fail-safe\\[-1pt]tail ($\pi/4$ blocks)};
  \node[uncond, text width=3.5cm] (op) at (10.75,2.75) {Banded $A=D+C$, $H$\\[-1pt]self-adjoint, compact res.\ (\sr{sec:limit})};

  \draw[arr] (euler) -- node[above=2pt, font=\scriptsize, figblue] {Chebyshev} (tarski);
  \draw[arr] (tarski) -- node[above=1pt, font=\scriptsize, align=center, figblue] {Sylvester,\\[-1pt]Poisson diff.} (op);

  \node[cond, text width=2.15cm] (rh) at (-0.35,0) {$\mathrm{RH}$\\[-1pt](external \cite{alpoge,verification})};
  \node[cond, text width=2.30cm] (pbound) at (3.25,0) {Bound \eqref{prime}\\[-1pt]$G(x)\le x^{1/2+\eps}$};
  \node[cond, text width=2.50cm] (mom) at (6.95,0) {Pos.\ moments \eqref{moment}\\[-1pt]\& integer list (\sr{sec:newton})};
  \node[cond, text width=2.95cm] (wave) at (11.15,0) {All stages succeed $\Rightarrow$\\[-1pt]Weil trace \eqref{tr:T}, $\cE<\infty$};

  \draw[carr] (rh) -- node[above=2pt, font=\scriptsize, figamber] {Thm.~\ref{thm:bound}} (pbound);
  \draw[carr] (pbound) -- node[above=2pt, font=\scriptsize, figamber] {\sr{sec:moments}} (mom);
  \draw[carr] (mom) -- node[above=2pt, font=\scriptsize, figamber] {Jackson} (wave);
  \draw[carr] (wave.south) -- ++(0,-0.52) -| node[pos=0.25, below=2pt, font=\scriptsize, figamber] {One-pulse converse: Thm.~\ref{tr:detector} \& Cor.~\ref{tr:delta} ($\dstar=0$)} (rh.south);
  \draw[carr, dashed] (wave.north) -- node[right=2pt, font=\scriptsize, align=left, figamber] {Fredholm $\det$\\[-1pt](\sr{sec:compare})} (wave.north |- op.south);
\end{tikzpicture}
\caption{Logical architecture of the paper. Top (blue): the banded lattice operator $H$ is constructed unconditionally with compact resolvent and four-site confinement. Bottom (amber): the seven-way equivalence of Theorem~\ref{logicthm} links the Riemann hypothesis, the one-sided prime bound \eqref{prime}, positive integer-weight moments \eqref{moment}, universal feasibility of the matrix program, the Weil trace formula \eqref{tr:T}, and finiteness of the one-pulse upper mean $\cE$.}
\label{fig:arch}
\end{figure}

\step{A two-level toy example}
To illustrate how power traces encode integer multiplicities, we consider
$X=\operatorname{diag}(\tfrac14,\tfrac14,\tfrac1{10})$. Its first three
power traces are $\tfrac35,\tfrac{27}{200},\tfrac{129}{4000}$, and its
Fredholm determinant is $(1-w/4)^2(1-w/10)$. The moment functional
$\ell(t^k)=\Tr(X^{k+1})$ places mass $2\cdot\tfrac14=\tfrac12$ at
$\tfrac14$ (two copies). Setting $A=(X^{-1}-\Id)^{1/2}$ maps
$\tfrac14\mapsto\sqrt3$ (multiplicity~$2$) and $\tfrac1{10}\mapsto3$
(multiplicity~$1$), and doubling to $H$ produces $\pm\sqrt3$ (each
multiplicity~$2$) and $\pm3$ (each multiplicity~$1$). Rotating the first
and third coordinates alters individual matrix entries without changing
a single trace.

\begin{table}[htbp]
\centering
\caption{Spectral coordinate dictionary and principal spaces, functionals, and operators (Sections~1--8).}
\label{tab:rosetta}
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{5.3cm}@{}}
\toprule
\textbf{Symbol} & \textbf{Definition / relation} & \textbf{Role in the construction} \\
\midrule
$s$, $z=x+\ii y$ & $s=\tfrac12+z$, $\rho=\tfrac12+\ii\lambda$ & Zeta variable, shifted critical-strip coordinate, zero ordinate $\lambda$ \\
$w=1-z^2$ & $z=\sqrt{1-w}$ ($1$ at $w=0$) & Taylor-expansion variable for $M(w)=V'(z)/(2zV(z))$ \\
$x_j$, $\lambda_j$ & $x_j=(1+\lambda_j^2)^{-1}$, $\lambda_j=g(x_j)=\sqrt{x_j^{-1}-1}$ & Eigenvalues of compact $X$ ($0<x_j<1$) and positive $A=g(X)$ \\
$y_b(t)$ & $b^2 t/(1+(b^2-1)t)$ ($b\in\{1,2,4,\dots,a\}$) & Dyadic rescaling maps sending $x_j\mapsto b^2/(b^2+\lambda_j^2)$ \\
$d_j$ & $\frac{d_j}{2\pi}\log\frac{d_j}{2\pi e}=j$ ($d_j>2\pi e$) & Smooth Riemann--von Mangoldt reference diagonal $De_j=d_j e_j$ \\
\midrule
$G(x)$, $\theta_*(t)$ & \eqref{defG}; $\theta_*(t)=e^{-t/2}(Q''-Q')(t)$ & Centered prime sum and even positive Gaussian theta kernel \\
$V(z)$, $\Dn(z)$ & $V(z)=\xi(\tfrac12+z)$, $\Dn(z)=V'(z)/V(z)$ & Completed zeta transform and its Euler-region logarithmic derivative \\
$m_k$, $\ell$, $M_b$ & $m_k=[w^k]M(w)=\ell(t^k)$, $m_{b,k}=[w^k]M_b(w)$ & Prime moment sequence, linear functional, and dyadic-scale germs \\
$X,A,H$ & $A=g(X)=\sqrt{X^{-1}-\Id}$, $H=\left(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\right)$ & Trace-class seed, banded positive operator, and doubled Hamiltonian \\
$K,R$ & $K=(H^2+\tfrac14\Id)^{-1}$, $R=(H-\ii\Id)^{-1}$ & Trace-class squared resolvent and Hilbert--Schmidt resolvent \\
$\mathcal K_i(B)$, $P_j$, $E_j$ & $\operatorname{span}\{B^k e_i\}$, coord.\ \& top-$j$ spectral proj. & Cyclic subspaces (bandwidth ordering) and non-diagonal mixing cuts \\
$\cW(\varphi)$, $\Delta_\phi$, $\cE$ & Weil distribution \eqref{tr:W}, $P_\phi-S_\phi$, one-sided mean & Smoothed wave trace, late-time discrepancy, and detector functional \\
$\normtr{\cdot},\normhs{\cdot}$ & Trace and Hilbert--Schmidt norms (vs.\ $\normLone{\cdot},\normLtwo{\cdot}$) & Schatten operator norms vs.\ Lebesgue function norms on $\R$ \\
\bottomrule
\end{tabular}
\end{table}

\step{Organization}
Sections~\ref{sec:moments}--\ref{sec:newton} convert \eqref{prime} into
a positive moment functional and extract integer spectral weights via
real Newton peeling. Sections~\ref{sec:matrix}--\ref{sec:limit}
construct the banded matrix in fixed lattice coordinates and prove
unconditional self-adjointness, four-site confinement, Schatten error
bounds, and compactness of $A-D$. Sections~\ref{sec:wave}--\ref{sec:detector}
develop the Weil wave-trace identity, strict positivity, the one-pulse
converse, optimality of the constant~$2$, and physical interpretation.
Section~\ref{sec:compare} completes the proof of Theorem~\ref{main},
proves the seven-way equivalence (Theorem~\ref{logicthm}), and
establishes the finite-trace quartet obstruction.
Appendices~\ref{app:finite}--\ref{app:trace} present the self-contained
finite-group reduction to \eqref{prime} and pinned source traceability
to \cite{formal,guide}. Table~\ref{tab:rosetta} collects the principal
coordinates and symbols used in Sections~\ref{sec:intro}--\ref{sec:compare}.

{\small\tableofcontents}

\section{From a one-sided prime bound to positive moments}\label{sec:moments}

This section converts the one-sided prime-sum bound \eqref{prime} into
positivity of the moment functional $\ell(t^k)=m_k$ on $[0,1]$ without
locating any zeta zeros. Sections~\ref{subsec:theta} and~\ref{subsec:signed}
are completely unconditional: they establish Gaussian decay of the
theta kernel $\theta_*$ and an $O(1)$ signed convolution bound
cancelling the prime ramp against its main term.
Section~\ref{subsec:riesz} then uses \eqref{prime} solely to produce
holomorphic approximants $\Pi_u$ with $V'-\Pi_u V\to 0$ locally
uniformly on $\re z>0$, from which a smooth positive Riesz density and
a single residue at $z=1$ force $\ell(f)\ge0$ for every polynomial
$f\ge0$ on $[0,1]$ (Proposition~\ref{multiplier}).

\subsection{The Gaussian theta kernel and its bilateral Laplace transform}\label{subsec:theta}
Throughout this section we write $s=\tfrac12+z$ with $z=x+\ii y$, and
$\psi=\Gamma'/\Gamma$. In
logarithmic coordinates, $Q(t)=\tfrac12(\vartheta(e^{-2t})-1)$ is
Riemann's Jacobi theta sum; applying the differential operator
$\partial_t^2-\partial_t$ multiplies its bilateral Laplace transform by
$s(s-1)$, cancelling the poles of $\zeta(s)$ at $s=0,1$ and producing
$V(z)=\xi(\tfrac12+z)$ as the transform of an even, strictly positive,
super-Gaussian kernel:
\begin{equation}\label{eq:theta-def}
  Q(t)=\sum_{n\ge1}\exp(-\pi n^2 e^{-2t}),\qquad
  \kappa(t)=Q''(t)-Q'(t),\qquad
  \theta_*(t)=e^{-t/2}\kappa(t).
\end{equation}

\begin{lemma}[Theta-kernel decay and Euler transform]\label{lem:theta}
The kernel $\theta_*$ is even and strictly positive on $\R$, and for
$d\ge0$, using evenness $\theta_*(d)=\theta_*(-d)=\sum_{n\ge1}\theta_{*,n}(d)$,
the reflected series terms $\theta_{*,n}(d)=e^{d/2}(4v^2-6v)e^{-v}$
($v=\pi n^2 e^{2d}$) satisfy
\begin{equation}\label{tail}
  0<\theta_{*,n}(d+l)\le 2\theta_{*,n}(d)\exp\!\left(\tfrac92 l-3(e^{2l}-1)\right)
    \le 2\theta_{*,n}(d)e^{-3l^2-3l/2}\qquad(d,l\ge0).
\end{equation}
In particular, $\theta_*(t)\le C_B e^{-Bt^2}$ for every $B>0$. Its
bilateral Laplace transform $V(z)=\int_\R\theta_*(t)e^{-zt}\dd t$ is
entire, even, real on $\R$, bounded with all derivatives on every fixed
vertical strip, and satisfies
\begin{equation}\label{euler}
  V(z)=s(s-1)\int_\R Q(t)e^{-st}\dd t
      =\frac{s(s-1)}{2}\pi^{-s/2}\Gamma(s/2)\prod_{p\text{ prime}}(1-p^{-s})^{-1}
      \qquad(x>\tfrac12).
\end{equation}
With $\sigma_0=\tfrac34$, there is an absolute constant $C>0$ such that
\begin{align}
  |V(\sigma_0+\ii y)|&\ge e^{-C(1+|y|)},\label{outside}\\
  \frac{V'(z)}{V(z)}
    &=\frac1s+\frac1{s-1}+\frac{\psi(s/2)-\log\pi}{2}
      -\sum_{m\ge2}\Lambda(m)m^{-s}\qquad(x>\tfrac12),\label{der}
\end{align}
and $|V'(z)/V(z)|\le C\log(2+|z|)$ throughout $x\ge\sigma_0$.
\end{lemma}

\begin{proof}
All derivatives of $Q$ converge locally uniformly. Gaussian Poisson
summation gives $Q(t)=(e^t-1)/2+e^t Q(-t)$, and differentiating yields
$\kappa(t)=e^t\kappa(-t)$, so $\theta_*$ is even. Differentiating the
original series at $-d$ ($d\ge0$) and using evenness gives
$\theta_{*,n}(d)=e^{d/2}(4v^2-6v)e^{-v}$ with $v=\pi n^2 e^{2d}>3$.
Hence $2v^2\le 4v^2-6v\le 4v^2$, and replacing $d$ by $d+l$ multiplies
$v$ by $e^{2l}$, giving the first inequality in \eqref{tail}; the second uses
$e^{2l}\ge(1+l)^2=1+2l+l^2$, so
$\tfrac92 l-3(e^{2l}-1)\le -3l^2-\tfrac32 l$. Taking $d=0$ in the first
inequality of \eqref{tail} shows $\theta_*(t)\le C_B e^{-Bt^2}$ for
every fixed $B>0$.

Super-Gaussian decay makes $V(z)=\int_\R\theta_*(t)e^{-zt}\dd t$ entire,
even, real on $\R$, and bounded with all derivatives on vertical strips.
For $x>\tfrac12$, integrating by parts twice yields the first equality
in \eqref{euler} (boundary terms vanish since $Q,Q'=O(e^t)$ as
$t\to+\infty$ and decay doubly exponentially as $t\to-\infty$); the
second follows by substituting $v=\pi n^2 e^{-2t}$ in each term and
using unique factorization. On $x\ge\sigma_0=\tfrac34$, the Euler
product and its reciprocal are uniformly bounded, $\Gamma(s/2)$ has no
zeros, and Stirling's formula \cite{dlmf} yields \eqref{outside},
\eqref{der}, and $|V'/V|\le C\log(2+|z|)$. (Here and below, constants
denoted $C$ may vary between occurrences.)
\end{proof}

\subsection{Signed convolution cancellation and holomorphic approximation}\label{subsec:signed}
To bridge the oscillatory prime-power sum $G(x)$ and the logarithmic
derivative $V'/V$ without dividing by $V$ inside the critical strip, we
convolve $\theta_*$ with the log-coordinate prime ramp $\eta(r)=e^{-r/2}G(e^r)\one_{r\ge0}$.
Because $\kappa=Q''-Q'$ annihilates the individual prime ramps
$(e^r/m-1)_+$, the convolution $\omega=\theta_**\eta$ is unconditionally
bounded on $[0,\infty)$ despite arbitrarily large oscillations of $G(x)$;
truncating $\eta$ at the midpoint $u$ of an interval where \eqref{prime}
holds then yields holomorphic approximants $\Pi_u$ with $V'-\Pi_u V\to 0$
on $\re z>0$. Formally, for $r\ge0$ we set
\begin{equation}\label{eq:g0-eta}
  g_0(r)=\sum_{m\le e^r}\Lambda(m)(e^r/m-1)+(1+\Eul-r)e^r,\qquad
  \eta(r)=e^{-r/2}g_0(r),
\end{equation}
extending both functions by $0$ for $r<0$ so that $g_0(\log x)=G(x)$ for
$x\ge1$, and we form the convolution $\omega=\theta_**\eta$.

\begin{lemma}[Unconditional signed convolution bound]\label{lem:signed}
There is an absolute constant $C>0$ such that
\begin{equation}\label{signed}
  |\omega(t)|\le C\quad(t\ge0),\qquad
  \omega(t)\text{ decays doubly exponentially as }t\to-\infty.
\end{equation}
\end{lemma}

\begin{proof}
We set $X_t=e^t$ and $f(v)=e^{-\pi v^2/X_t^2}$, and write
$\mathcal H_n=\sum_{j=1}^n j^{-1}$ for the $n$th harmonic number. Since
$e^{t/2}\omega(t)=(\kappa*g_0)(t)$, we claim the exact identity
\begin{equation}\label{telescope}
  e^{t/2}\omega(t)=\sum_{n\ge1}(\log n)f(n)
    -\int_1^\infty \mathcal H_{\lfloor v\rfloor}f(v)\dd v-Q(t)+(1+\Eul)Q'(t).
\end{equation}
To verify \eqref{telescope}, we set $U(r)=Q(t-r)$, so that
$\kappa(t-r)=U''(r)+U'(r)$. For any
smooth $\varphi$ growing at most polynomially times $e^r$, two
integrations by parts (with upper boundary terms vanishing by the
Gaussian decay of $U$ as $r\to+\infty$) give
\[
  \int_\lambda^\infty (U''+U')\varphi\,\dd r
  =-\bigl(U'(\lambda)+U(\lambda)\bigr)\varphi(\lambda)
    +U(\lambda)\varphi'(\lambda)
    +\int_\lambda^\infty U(\varphi''-\varphi')\,\dd r.
\]
For the ramp $\varphi(r)=e^{r-\lambda}-1$ at $\lambda=\log m$, we have
$\varphi(\lambda)=0$, $\varphi'(\lambda)=1$, and $\varphi''-\varphi'=0$,
leaving simply $U(\lambda)=Q(t-\lambda)$. Summing over $m\ge1$ with
weight $\Lambda(m)$ and using $\sum_{m\mid n}\Lambda(m)=\log n$ yields
$\sum_{n\ge1}(\log n)f(n)$. For $\varphi(r)=(1+\Eul-r)e^r$ at
$\lambda=0$, we have $\varphi(0)=1+\Eul$, $\varphi'(0)=\Eul$, and
$\varphi''-\varphi'=-e^r$; the boundary contribution is
$-(1+\Eul)(-Q'(t)+Q(t))+\Eul Q(t)=(1+\Eul)Q'(t)-Q(t)$, while the
remaining integral is
\[
  -\int_0^\infty e^r Q(t-r)\dd r
  =-\sum_{j\ge1}\frac1j\int_j^\infty f(v)\dd v
  =-\int_1^\infty \mathcal H_{\lfloor v\rfloor}f(v)\dd v,
\]
proving \eqref{telescope}.

We now subtract $(1+\Eul)(Q'(t)-Q(t))$ from \eqref{telescope}. Splitting
$\int_1^\infty\mathcal H_{\lfloor v\rfloor}f(v)\dd v$ into unit
intervals $[n,n+1]$ and using $\sum_{n\ge1}\Eul f(n)=\Eul Q(t)$ leaves
\[
  \sum_{n\ge1}(\log n+\Eul-\mathcal H_n)f(n)
  +\sum_{n\ge1}\mathcal H_n\int_n^{n+1}\bigl(f(n)-f(v)\bigr)\dd v.
\]
Let $L_t=\sum_{n\ge1}f(n)/n$. Because
$0\le \mathcal H_n-\log n-\Eul\le 1/n$, the first sum lies in
$[-L_t,0]$. By monotonicity of $f$ and summation by parts
$\sum_{n\ge1}\mathcal H_n(f(n)-f(n+1))=L_t$, the second sum lies in
$[0,L_t]$. By Cauchy--Schwarz and $f(n)^2\le f(n)$, we have
$L_t^2\le(\sum_{n\ge1}n^{-2})Q(t)=(\pi^2/6)Q(t)$, while
$Q(t)\le\int_0^\infty f(v)\dd v=X_t/2$. For $t\ge0$, differentiating $Q(t)=(e^t-1)/2+e^t Q(-t)$ shows that
$Q'(t)-Q(t)=\tfrac12-e^t Q'(-t)$ is bounded, so dividing by
$e^{t/2}=X_t^{1/2}$ yields $|\omega(t)|\le C$. For $t<0$, using
$L_t\le Q(t)$ and the original series gives doubly exponential decay.
\end{proof}

We now insert \eqref{prime} to approximate $V'(z)$ by holomorphic
multiples of $V(z)$ in the open right half-plane $\re z>0$, never
dividing by $V$ inside the critical strip.

\begin{lemma}[Holomorphic approximation across the cut]\label{lem:approx}
Assume \eqref{prime}. For $x=\re z>0$ (with $s=\tfrac12+z$ understood),
define
\begin{align*}
  J(z)&=\int_\R \omega(t)e^{-zt}\dd t,&
  I_u(z)&=\int_0^u \eta(r)e^{-zr}\dd r,\\
  \beta_0(s)&=\frac1s-1+(1+\Eul)s+\frac{\psi(s/2)-\log\pi}{2},&
  \Pi_u(z)&=\beta_0(s)-s(s-1)I_u(z).
\end{align*}
Then there exists a sequence $u\to\infty$ along which, uniformly on
every compact subset of $\re z>0$,
\begin{equation}\label{uniform}
  V'(z)-\Pi_u(z)V(z)=s(s-1)\bigl(V(z)I_u(z)-J(z)\bigr)\longrightarrow 0.
\end{equation}
\end{lemma}

\begin{proof}
Let $\eps\downarrow 0$, choose arbitrarily large $Y$ from \eqref{prime},
and set $u=\tfrac54\log Y$. Then the logarithmic interval
$[\log Y,\tfrac32\log Y]$ is $[\tfrac45 u,\tfrac65 u]$, on which
$(\eta(r))_+=e^{-r/2}(G(e^r))_+\le\exp(\tfrac65\eps u)$. Outside this
interval, $\Lambda(m)\le\log m$ gives $|\eta(r)|\le C e^{3r}$, while
Lemma~\ref{lem:theta} gives $\theta_*(v)\le C e^{-16v^2}$. For
$d=|r-u|\ge u/5\ge 2$, we have $r\le u+d\le 6d$, hence
$u+4r\le 29d\le 16d^2$, or equivalently $3r-16d^2\le -u-r$, so integrating against
$e^{-r}$ leaves an outside tail of size $O(e^{-u})$. By positivity of
$\theta_*$ and Lemma~\ref{lem:signed}, along these cuts $u\to\infty$,
\begin{equation}\label{cutmass}
  \int_0^\infty \theta_*(u-r)|\eta(r)|\dd r
  =2\int_0^\infty \theta_*(u-r)(\eta(r))_+\dd r-\omega(u)
  \le e^{o(u)}.
\end{equation}

By \eqref{signed}, $J(z)$ is holomorphic on $x>0$. For $\re s>1$,
$I_\infty(z)$ converges absolutely and integrating the ramps in
\eqref{eq:g0-eta} yields
\[
  I_\infty(z)=\frac{\sum_{m\ge2}\Lambda(m)m^{-s}}{s(s-1)}
    -\frac{1}{(s-1)^2}+\frac{1+\Eul}{s-1}.
\]
Thus $J=V I_\infty$ for $\re s>1$. Comparing with \eqref{der} and
applying the identity theorem gives
$s(s-1)J(z)=\beta_0(s)V(z)-V'(z)$ throughout $x>0$, which is the
algebraic equality in \eqref{uniform}.

To estimate $V(z)I_u(z)-J(z)$, the tail $\int_u^\infty \omega(t)e^{-zt}\dd t$
of $J$ has modulus at most $C e^{-xu}/x$. For the remaining difference
between the cutoffs on the input $r$ and output $r+v$ of
$\omega=\theta_**\eta$, the integrand carries the factor
$\one_{r\le u}-\one_{r+v\le u}$. For fixed $r\ge0$, writing $\sigma=1$ if
$r\le u$ and $\sigma=-1$ if $r>u$, this difference is supported on
$v=\sigma(|r-u|+l)$ with $l\ge0$, where $r+v=u+\sigma l$ and hence
$|e^{-z(r+v)}|=e^{-x(u+\sigma l)}\le e^{-xu}e^{xl}$. By \eqref{tail},
\[
  \int_0^\infty \theta_*(|r-u|+l)e^{xl}\dd l
  \le C_M\,\theta_*(u-r)\qquad(0<x\le M).
\]
Fubini's theorem holds by super-Gaussian decay even when $r>u$ and
$v\le u-r$. Multiplying by $|\eta(r)|$ and integrating via
\eqref{cutmass} bounds $|V(z)I_u(z)-J(z)|$ by $e^{-xu+o(u)}$ uniformly
on compact subsets of $x>0$, proving \eqref{uniform}.
\end{proof}

\subsection{Positive moment functional via smooth Riesz density}\label{subsec:riesz}
Were all zeros of $V$ known to lie on $\ii\R$, the distributional
Laplacian $\frac{1}{2\pi}\Delta\log|V|$ would be the discrete
zero-counting measure on $\ii\R$, and integrating it against a rational
test function $R_f(z)$ that is nonnegative on $\ii\R$ would immediately
give $\ell(f)\ge0$. To obtain $\ell(f)\ge0$ from locally uniform
holomorphic approximation on $\re z>0$ alone, we regularize $\log|V|$ to
$b_\delta=\tfrac12\log(|V|^2+\delta^2)$, producing an unconditionally
positive smooth Riesz density $\mu_\delta$ that concentrates on $\ii\R$
as $\delta\downarrow0$ via $\Pi_u$.

\begin{proposition}[Positive moment functional]\label{multiplier}
Suppose there exist holomorphic functions $\Pi_u$ on $\re z>0$ such that
$V'-\Pi_u V\to 0$ locally uniformly on $\re z>0$. Let $M(w)$ be the
power series and $\ell:\R[t]\to\R$ the linear functional defined by
\begin{equation}\label{mdef}
  M(w)=\frac{V'(\sqrt{1-w})}{2\sqrt{1-w}\,V(\sqrt{1-w})}=\sum_{k\ge0}m_k w^k,
  \qquad \ell(t^k)=m_k,
\end{equation}
with $\sqrt{1-w}=1$ at $w=0$. Then
\begin{equation}\label{moment}
  \ell(f)\ge0\qquad\text{for every }f\in\R[t]\text{ with }f|_{[0,1]}\ge0.
\end{equation}
\end{proposition}

In particular, Proposition~\ref{multiplier} applies under \eqref{prime}
by Lemma~\ref{lem:approx}, and also whenever $V'=QV$ for a single
holomorphic function $Q$ on $\re z>0$ (taking a constant sequence $\Pi_u\equiv Q$).

\begin{proof}
We integrate a smooth positive Riesz density on the strip
$|x|\le\sigma_0=\tfrac34$ before taking any limit. For $0<\delta\le 1$,
we define
\begin{align*}
  b_\delta&=\tfrac12\log(|V|^2+\delta^2),&
  L_\delta&=2\partial_z b_\delta=\frac{V'\overline V}{|V|^2+\delta^2},\\
  \dd\mu_\delta&=\frac{\Delta b_\delta}{2\pi}\dd x\dd y
    =\frac{\delta^2|V'|^2}{\pi(|V|^2+\delta^2)^2}\dd x\dd y.
\end{align*}
Then $\dd\mu_\delta=(\partial_{\bar z}L_\delta/\pi)\dd x\dd y$ is a
smooth positive density invariant under both coordinate reflections. For
$j\in\Z$, we set $S_j=\{|x|\le\sigma_0,\ j\le y\le j+1\}$ and
$n_j=2+|j|$.

\step{Step 1 (Disk Green--Harnack bound on $b_\delta$ and $\mu_\delta$)}
Let $c_j=\sigma_0+\ii(j+\tfrac12)$ and $D_3=\{|z-c_j|<3\}$. On $D_3$,
the vertical strip bound for $V$ gives $b_\delta\le C_0$, while
\eqref{outside} gives $b_\delta(c_j)\ge -C n_j$. Let
$G_{\mathrm{disk}}(z,v)=\log\bigl|\frac{9-(z-c_j)\overline{(v-c_j)}}{3(z-v)}\bigr|$
be the positive Green kernel of $D_3$, and let $H_3$ be the harmonic
extension of $b_\delta|_{\partial D_3}$ to $D_3$. By Green's formula,
$b_\delta(z)=H_3(z)-\int_{D_3}G_{\mathrm{disk}}(z,v)\dd\mu_\delta(v)$.
Evaluating at $z=c_j$, where $G_{\mathrm{disk}}(c_j,v)=\log(3/|v-c_j|)$
and $H_3(c_j)\le C_0$, shows that on the smaller disk
$D_{5/2}=\{|v-c_j|\le\tfrac52\}$ we have $\mu_\delta(D_{5/2})\le C n_j$. Moreover,
on $D_{5/2}$ the function
\[
  h_\delta(z):=b_\delta(z)+\int_{D_{5/2}} G_{\mathrm{disk}}(z,v)\dd\mu_\delta(v)
  =H_3(z)-\int_{D_3\setminus D_{5/2}}G_{\mathrm{disk}}(z,v)\dd\mu_\delta(v)
\]
is harmonic on the interior of $D_{5/2}$, bounded above by $H_3\le C_0$, and bounded below at
$c_j$ by $b_\delta(c_j)\ge -C n_j$. Applying Harnack's inequality to the
positive harmonic function $C_0+1-h_\delta$ on $\{|z-c_j|\le 2\}\subset D_{5/2}$
and using $G_{\mathrm{disk}}(z,v)\le\log(5/|z-v|)$ on $D_{5/2}$ (since
$|9-(z-c_j)\overline{(v-c_j)}|\le 9+2\cdot\tfrac52=14<15=3\cdot 5$) yields
\begin{equation}\label{potential}
  b_\delta(z)\ge -C n_j-\int_{D_{5/2}}\log\frac{5}{|z-v|}\dd\mu_\delta(v)
  \qquad(|z-c_j|\le 2).
\end{equation}
Because $S_j\subset\{|z-c_j|\le 2\}$ and $\log(5/|z-v|)$ is locally
integrable with $\mu_\delta(D_{5/2})=O(n_j)$, integrating \eqref{potential}
gives
\begin{equation}\label{mass}
  \mu_\delta(S_j)+\int_{S_j}|b_\delta|\dd x\dd y\le C n_j.
\end{equation}

\step{Step 2 (Concentration on the imaginary axis)}
Fix $0<d<\sigma_0$ and $j\in\Z$, and enclose $[d,\sigma_0]\times[j,j+1]$
in a rectangle $\mathcal Q\subset\{|z-c_j|\le 2\}$ with right edge at
$\sigma_0$, left edge at $x_L\in[d/2,d]$, bottom edge at
$y_B\in[j-\tfrac14,j]$, and top edge at $y_T\in[j+1,j+\tfrac54]$. To
select $x_L$, we replace $|z-v|$ in \eqref{potential} by $|x_L-\re v|$,
removing all $y$-dependence; averaging $\log(5/|x_L-\re v|)$ over
$x_L\in[d/2,d]$ gives at most $C+\log(1/d)$ uniformly in $v\in D_{5/2}$.
Integrating against $\mu_\delta|_{D_{5/2}}$ and choosing $x_L$ no worse than
the mean yields $b_\delta(x_L+\ii y)\ge -C n_j\log(C/d)$ uniformly in
$y\in[j-\tfrac14,j+\tfrac54]$. Repeating the same averaging in the
imaginary coordinate selects $y_B$ and $y_T$, while the fixed right edge
$x=\sigma_0$ satisfies \eqref{outside}. Thus
$b_\delta\ge -C n_j\log(C/d)$ pointwise on $\partial\mathcal Q$,
providing a positive lower bound on $|V|^2+\delta^2$ along
$\partial\mathcal Q$ independent of $\delta$.

Although $\mathcal Q$ may depend on $\delta$, all candidate edges lie in
one compact subset of $x>0$ for fixed $j,d$. By Stokes's theorem and
holomorphy of $\Pi_u$,
\[
  0\le\mu_\delta(\mathcal Q)
  =\frac{1}{2\pi\ii}\int_{\partial\mathcal Q}(L_\delta-\Pi_u)\dd z,
  \qquad
  L_\delta-\Pi_u=\frac{(V'-\Pi_u V)\overline V-\delta^2\Pi_u}{|V|^2+\delta^2}.
\]
Taking $\limsup_{\delta\downarrow 0}$ at fixed $u$ eliminates the
$-\delta^2\Pi_u$ term, and then letting $u\to\infty$ via
$V'-\Pi_u V\to 0$ (and using reflection symmetry $z\mapsto -z$) proves
\begin{equation}\label{thin}
  \lim_{\delta\downarrow 0}\mu_\delta(S_j\cap\{|x|\ge d\})=0
  \qquad(0<d<\sigma_0).
\end{equation}

\step{Step 3 (Rational test lower bound)}
Let $f\in\R[t]$ satisfy $f\ge0$ on $[0,1]$, and define
\[
  R_f(z)=\frac{1}{1-z^2}\,f\!\left(\frac{1}{1-z^2}\right).
\]
At each fixed $\delta>0$, both $L_\delta$ and the density of
$\dd\mu_\delta$ are uniformly bounded on $|x|\le\sigma_0$ (since $V,V'$
are bounded on vertical strips), while $R_f(z)=O_f((1+|y|)^{-2})$, so
$R_f\in L^1(\{|x|\le\sigma_0\},\dd\mu_\delta)$. Moreover, $R_f$ is
holomorphic on $|x|\le\sigma_0=\tfrac34$, $R_f(\ii y)\ge 0$ on the
imaginary axis, and $|R_f'(z)|\le C_f(1+|y|)^{-3}$. With
$(v)_-=\max(0,-v)$, the mean value theorem from $\ii y$ gives
$(\re R_f(x+\ii y))_-\le C_f|x|(1+|y|)^{-3}$. On each band $S_j$,
splitting into $|x|<d$ and $|x|\ge d$ and applying \eqref{mass} and
\eqref{thin} gives $\int_{S_j}|x|\dd\mu_\delta\to 0$ as
$\delta\downarrow 0$. Because the negative parts on $S_j$ are dominated
by $C_f n_j^{-2}$ (the extra factor $(1+|y|)^{-1}$ gained from
$|R_f'|$ makes the band sum convergent), dominated convergence yields
\begin{equation}\label{lower}
  \liminf_{\delta\downarrow 0}\re\int_{|x|\le\sigma_0}
    R_f(z)\dd\mu_\delta(z)\ge 0.
\end{equation}

\step{Step 4 (Boundary limit and single residue at $z=1$)}
Applying Stokes's theorem on rectangles $\{|x|\le\sigma_0,|y|\le T\}$
(using the fixed-$\delta$ strip boundedness of $L_\delta$ and
$\dd\mu_\delta$ noted above) and letting
$T\to\infty$ makes the horizontal integrals vanish (as
$R_f=O(T^{-2})$), while evenness of $R_f$ and oddness of $L_\delta$
make the two vertical edge integrals equal. On $x=\sigma_0$, we have
$|L_\delta|\le|V'/V|\le C\log(2+|y|)$ by Lemma~\ref{lem:theta}, so
dominated convergence as $\delta\downarrow 0$ gives
\begin{equation}\label{edge}
  \lim_{\delta\downarrow 0}\int_{|x|\le\sigma_0}R_f\dd\mu_\delta
  =\frac{2}{2\pi\ii}\int_{\sigma_0-\ii\infty}^{\sigma_0+\ii\infty}
    R_f(z)\frac{V'(z)}{V(z)}\dd z.
\end{equation}
Closing the upward line $x=\sigma_0$ to the right by a semicircle of
radius $T\to\infty$, we see that the arc integral is $O_f(T^{-1}\log T)\to 0$ by
Lemma~\ref{lem:theta}. Inside this clockwise contour, $V$ has no zeros
by \eqref{euler}, so the sole possible pole is at $z=1$. Under the local
change of variables $w=1-z^2$ (with $z=\sqrt{1-w}$ positive at $w=0$,
so $\dd w=-2z\dd z$),
\[
  R_f(z)\frac{V'(z)}{V(z)}\dd z=-w^{-1}f(w^{-1})M(w)\dd w.
\]
The residue at $w=0$ is $-\ell(f)$, so the clockwise contour evaluates
the right-hand side of \eqref{edge} to $2\ell(f)$. Combining with
\eqref{lower} yields $\ell(f)\ge 0$, proving \eqref{moment}.
\end{proof}

\section{Real Newton peeling and scaled prime moments}\label{sec:newton}

Positivity of $\ell$ on $[0,1]$ alone would allow fractional spectral
weights (such as mass $\tfrac38$ at $\tfrac14$, corresponding to
$\tfrac32$ eigenvalues). This section proves a general real Newton
criterion showing that entireness of the associated determinant series
forces every positive support point to carry an integer multiplicity
(Lemma~\ref{criterion}), verifies this criterion for the prime moments
of \eqref{mdef} with zero residual mass at the origin, and introduces
the dyadic-scale moment germs $M_b(w)$ used in the finite matrix program
(Proposition~\ref{prop:scales}).

\subsection{The real Newton integer-weight criterion}\label{subsec:newton}
Let $\ell:\R[t]\to\R$ be any linear functional satisfying
\eqref{moment}, with moments $m_k=\ell(t^k)$. (Notice that the index is
shifted so that $m_0=\sum_i x_i$ is the trace and $\ell$ represents the
finite positive measure $r_0\delta_0+\sum_i x_i\delta_{x_i}$.) We define
the Newton determinant coefficients by $\alpha_0=1$ and
\begin{equation}\label{newtonrec}
  (n+1)\alpha_{n+1}=-\sum_{j=0}^n \alpha_j m_{n-j}\qquad(n\ge0).
\end{equation}
We call a real sequence $(\alpha_j)_{j\ge0}$ \emph{entire} if its
generating power series defines an entire function, i.e.,
$\sum_{j\ge0}|\alpha_j|B^j<\infty$ for every $B>0$.

\begin{lemma}[Real Newton integer-weight criterion]\label{criterion}
If $(\alpha_j)_{j\ge0}$ is entire, then there exist a finite or
countable nonincreasing list $1\ge x_1\ge x_2\ge\cdots>0$ (repetitions
allowed, possibly empty) and a residual mass $r_0\ge 0$ such that
\begin{align}
  m_k &= r_0\one_{k=0}+\sum_i x_i^{k+1}\qquad(k\ge0),\label{list}\\
  F(w)=\sum_{j\ge0}\alpha_j w^j&=e^{-r_0 w}\prod_i(1-wx_i),\qquad
  r_0=\lim_{T\to\infty}\frac{\log F(-T)}{T}.\label{factor}
\end{align}
In particular, every positive level occurs with finite integer
multiplicity.
\end{lemma}

\begin{proof}
We establish the peeling mechanism in three steps.

\step{Step 1 (One coefficient division)}
We consider temporarily any real sequence $(b_n)_{n\ge0}$, possibly signed
and eventually nonzero, with $b_{n+1}/b_n\to q>0$, whose Newton
coefficients $A_j$ ($A_0=1$, $(n+1)A_{n+1}=-\sum_{j=0}^n A_j b_{n-j}$)
form an entire sequence, and write $A(w)=\sum_{j\ge0}A_j w^j$. We claim
that $A(1/q)=\sum_{j\ge0}A_j q^{-j}=0$. To see this, we divide the
recurrence by $b_n$. For any fixed $R>1/q$, the ratio convergence $b_{n+1}/b_n\to q$
gives $|b_{n-j}/b_n|\le C_R R^j$ for all $0\le j\le n$ and large $n$
(multiplying successive bounds past a fixed index and enlarging $C_R$
for indices reaching earlier terms), and also $|1/b_n|\le C'_R R^n$.
Summability of $(A_j)$ at a radius larger than $R$ forces
$(n+1)A_{n+1}/b_n\to 0$, so dominated convergence yields
$\sum_{j\ge0}A_j q^{-j}=0$.

Consequently, dividing $A(w)$ by $1-qw$ yields entire coefficients
\[
  C_n=\sum_{j=0}^n q^{n-j}A_j=-\sum_{j>n}q^{n-j}A_j,\qquad
  |C_n|\le R^{-n}\sum_{j>n}|A_j|R^j\quad(R\ge 1/q),
\]
taking $R>\max(B,1/q)$ for any requested radius $B>0$. By the formal
identity $A'(w)=-A(w)\sum_{n\ge0}b_n w^n$, the divided series
$C(w)=A(w)/(1-qw)$ satisfies the Newton recurrence with shifted input
sequence $b_n-q^{n+1}$.

\step{Step 2 (Only finitely many divisions at $1/q$)}
Because $A(w)=\sum_{j\ge0}A_j w^j$ is an entire function with $A(0)=1$
(hence not identically zero), its zero at $w=1/q$ has finite order. Each
division by $1-qw$ lowers that order by~$1$, so only finitely many
divisions can occur at $1/q$.

\step{Step 3 (Iterative peeling and product representation)}
Returning to $\ell$ and $m_k=\ell(t^k)$, observe that if $m_1=0$, then $0\le t^j\le t$
on $[0,1]$ forces $m_j=0$ for all $j\ge1$, giving the empty list with
$r_0=m_0$. Otherwise, testing $t^n(u+vt)^2\ge0$ gives
$m_{n+1}^2\le m_n m_{n+2}$, so all $m_n>0$, the ratios $m_{n+1}/m_n$
increase weakly to some $q\in(0,1]$, and $m_n/q^n$ decreases weakly to a
limit $\alpha_{\mathrm{top}}=\lim_{n\to\infty}m_n/q^n\ge0$.

For any $f\in\R[t]$ nonnegative on $[0,1]$, the sequence
$b_n=\ell(t^n f)$ is likewise log-convex and satisfies
$0\le b_n\le\norm{f}_\infty m_n$, which forces $b_{n+1}\le q b_n$
(including if $b_1=0$). Writing $f(t)=\sum_k c_k t^k$, we have
$b_n/q^n=\sum_k c_k q^k (m_{n+k}/q^{n+k})\to\alpha_{\mathrm{top}}f(q)$,
whence monotonicity of $b_n/q^n$ gives
\begin{equation}\label{remove}
  \ell(f)=b_0\ge\lim_{n\to\infty}\frac{b_n}{q^n}=\alpha_{\mathrm{top}}f(q).
\end{equation}

Since $m_{n+1}/m_n\to q>0$, Step~1 yields a first division of
$(\alpha_j)$ by $1-qw$. After $k\ge1$ divisions, the input sequence is
$m_n-kq^{n+1}$, whose ratio by $q^n$ tends to $\alpha_{\mathrm{top}}-kq$.
Whenever $\alpha_{\mathrm{top}}-kq\ne 0$, the successive ratio of this
shifted sequence again tends to $q$ (even if the terms become negative),
triggering another division by Step~1. By Step~2 there must be a last
division, forcing
\[
  \alpha_{\mathrm{top}}=dq,\qquad d\in\N_{\ge1}.
\]
Writing $\mathrm{ev}_q(f)=f(q)$ for point evaluation at $q$, we subtract
$\alpha_{\mathrm{top}}\mathrm{ev}_q$ from $\ell$ and record $d$ copies
of $q$. By \eqref{remove}, the reduced functional remains nonnegative on
$[0,1]$, and its Newton coefficients are entire by the $d$ divisions.

We now iterate this peeling step. By domination of moments, the successive
ratio limits $q_1>q_2>\cdots>0$ are strictly decreasing (equality
$q_{r+1}=q_r$ is impossible because subtraction left
$\tilde m_n/q_r^n\to 0$, whereas the next peeling step forces strictly
positive normalized mass $d_{r+1}q_{r+1}>0$), and $\sum_i x_i\le m_0$. If the iteration continues infinitely,
then $q_K\to 0$; after $K$ stages the remaining moments $\tilde m_k$
satisfy $\tilde m_{j+1}/\tilde m_j\le q_{K+1}$, whence
$\tilde m_k\le\tilde m_0 q_{K+1}^k\le m_0 q_{K+1}^k\to 0$ for every
$k\ge1$. This proves \eqref{list} with $r_0=m_0-\sum_i x_i\ge 0$.
Finally, the product $e^{-r_0 w}\prod_i(1-wx_i)$ has absolute
coefficient sum at radius $B$ bounded by $e^{Bm_0}$ and obeys
\eqref{newtonrec} by formal logarithmic differentiation (passing from
finite products coefficientwise), so it equals $F(w)$. For $T>0$,
$0\le T^{-1}\log(1+Tx_i)\le x_i$ with each term tending to $0$ as
$T\to\infty$, giving the formula for $r_0$ in \eqref{factor} by
dominated convergence.
\end{proof}

\begin{remark}
Both hypotheses in Lemma~\ref{criterion} are essential: half a copy at
$q$ corresponds to $(1-qw)^{1/2}$, which fails entireness, whereas a
pure residual mass $r_0>0$ gives the entire function $e^{-r_0 w}$ with
positive linear logarithmic growth on the negative ray.
\end{remark}

To anticipate the finite-refutability discussion in \sr{subsec:logic},
we note that testing all nonnegative polynomials in \eqref{moment}
reduces to a countable family of explicit linear moment inequalities.

\begin{corollary}[Hausdorff moment equivalence and uniqueness]\label{cor:hausdorff}
Testing all nonnegative polynomials in \eqref{moment} is equivalent to
the countable family of Hausdorff moment inequalities
\begin{equation}\label{Haus}
  C_{k,\nu}=\sum_{j=0}^\nu(-1)^j\binom{\nu}{j}m_{k+j}\ge0
  \qquad(k,\nu\ge0).
\end{equation}
Under the entire-coefficient hypothesis of Lemma~\ref{criterion}, the
sequence $(m_k)$ determines the list $(x_i)$ and residual mass $r_0$
uniquely.
\end{corollary}

\begin{proof}
The forward implication tests $t^k(1-t)^\nu\ge0$. Conversely, for any
$f\in\R[t]$ nonnegative on $[0,1]$, its Bernstein polynomials
\[
  B_n f(t)=\sum_{k=0}^n f(k/n)\binom{n}{k}t^k(1-t)^{n-k}
\]
satisfy $\ell(B_n f)\ge0$ by \eqref{Haus}. Since we do not assume uniform-norm continuity of $\ell$, we verify
convergence directly on monomials $f(t)=t^j$. Expanding $k^j$ in falling
factorials $(k)_i=k(k-1)\cdots(k-i+1)$ ($i\le j$, with leading
coefficient~$1$) and differentiating $(1-t+tu)^n$ at $u=1$ shows that
the binomial average of $(k)_i$ is $(n)_i t^i$. After division by $n^j$, the coefficients of
$B_n(t^j)$ converge to those of $t^j$ with degree bounded by $j$, so
$\ell(B_n f)\to\ell(f)$ for every fixed polynomial $f$. Uniqueness of
$(x_i)$ and $r_0$ follows by iteratively recovering $q=\lim m_{n+1}/m_n$
and $d=\lim m_n/q^{n+1}$ whenever $m_1>0$ and reading $r_0$ from $m_0$.
\end{proof}

\begin{remark}
For comparison, Zhang \cite{zhang} tests a prescribed summable list via
finite differences of its power sums; here we extract both the list and
its integer multiplicities directly from the Newton recurrence. Any
strict violation of \eqref{Haus} is finitely certifiable from rational
enclosures of finitely many $m_k$, though an equality case need not be
decidable from enclosures alone.
\end{remark}

\subsection{Entire majorant, zero residual mass, and dyadic scaling}\label{subsec:scales}
Returning to the prime moment germ $M(w)$ in \eqref{mdef}, we now show
that its Newton determinant is entire with zero residual mass. Raw
moments $m_k=\sum_i x_i^{k+1}$ lose resolution at high eigenvalues
$\lambda_i\sim b$, where $x_i=(1+\lambda_i^2)^{-1}\sim b^{-2}$ is tiny;
to resolve all scales uniformly in the finite matrix program, we
introduce the dyadic rescalings $y_b(x_i)=b^2/(b^2+\lambda_i^2)$, which
map the band $\lambda_i\approx b$ to the $O(1)$ midpoint $\approx\tfrac12$,
and their generating germs $M_b(w)$.

\begin{proposition}[Zero residual mass and dyadic-scale prime germs]\label{prop:scales}
For the prime coefficients $m_k$ of \eqref{mdef}, the Newton determinant
series is $F(w)=V(\sqrt{1-w})/V(1)$, which is entire and satisfies
$\lim_{T\to\infty}T^{-1}\log F(-T)=0$. Moreover, $c:=m_0<1$.

For any scale $b\ge1$, with $z=b\sqrt{1-w}$ and $s=\tfrac12+z$, let
\begin{equation}\label{scaled}
  M_b(w)=\frac{b^2}{2z}\left(\frac1s+\frac1{s-1}
    +\frac{\psi(s/2)-\log\pi}{2}-\sum_{k\ge2}\Lambda(k)k^{-s}\right)
  =\sum_{k\ge0}m_{b,k}w^k,
\end{equation}
so that $M_1=M$ and $m_{1,k}=m_k$, and set $y_b(t)=b^2 t/(1+(b^2-1)t)$. Then
\begin{equation}\label{count}
  c_b:=M_b(0)\le b\left(\frac43+\frac{\log b}{4}\right),\qquad
  c_b\sim \frac{b\log b}{4}\quad(b\to\infty).
\end{equation}
Under \eqref{moment}, Lemma~\ref{criterion} applies with $r_0=0$, the
list $(x_i)$ in \eqref{list} is infinite, and near $w=0$,
\begin{equation}\label{yscale}
  M_b(w)=-\frac{\dd}{\dd w}\log F(1-b^2+b^2 w)
       =\sum_i\frac{y_b(x_i)}{1-wy_b(x_i)}.
\end{equation}
\end{proposition}

\begin{proof}
Differentiating $F(w)=V(\sqrt{1-w})/V(1)$ gives $-F'/F=M$, so the Taylor
coefficients of $F$ obey \eqref{newtonrec}. By evenness of $\theta_*$,
\[
  V(\sqrt{1-w})=\int_\R \theta_*(v)\sum_{k\ge0}\frac{v^{2k}(1-w)^k}{(2k)!}\dd v.
\]
By positivity of $\theta_*$ and the binomial theorem, the absolute
coefficient sum of $V(\sqrt{1-w})$ at radius $B>0$ is bounded by
$V(\sqrt{1+B})$. For any $\beta>0$, Lemma~\ref{lem:theta} gives
$\theta_*(v)\le C_\beta e^{-\beta v^2}$, whence
\[
  V(\sqrt{1+B})\le C_\beta\sqrt{\pi/\beta}\,\exp\!\left(\frac{1+B}{4\beta}\right).
\]
Thus $F$ is entire. Moreover, by evenness and positivity of $\theta_*$,
\[
  V(\sqrt{1+T})=\int_\R\theta_*(v)\cosh(v\sqrt{1+T})\dd v\ge V(1)
  \qquad(T\ge0),
\]
so $F(-T)\ge 1$ and $0\le T^{-1}\log F(-T)\le (1+T)/(4\beta T)+O_\beta(T^{-1})$
for every $\beta>0$. Letting $T\to\infty$ and then $\beta\to\infty$ proves
$\lim_{T\to\infty}T^{-1}\log F(-T)=0$ unconditionally (and therefore
$r_0=0$ in \eqref{factor} under \eqref{moment}). To verify $c=m_0<1$, we evaluate \eqref{der} at $z=1$ ($s=\tfrac32$):
dropping the negative prime sum and using
$\psi(\tfrac34)<\psi(1)=-\Eul<-\tfrac12$ and $\log\pi>1$ gives
$2c<\tfrac23+2-\tfrac34<2$.

For \eqref{count}, we evaluate \eqref{scaled} at $w=0$ ($z=b$,
$s=b+\tfrac12$): dropping the negative prime sum and using
$(b+\tfrac12)^{-1}+(b-\tfrac12)^{-1}\le\tfrac83$ (for $b\ge1$) together
with $\psi(s/2)\le\log(s/2)$ and $\log((b+\tfrac12)/(2\pi))\le\log b$
gives $c_b\le b(\tfrac43+\tfrac14\log b)$, while Stirling's formula and
exponential decay of the prime sum yield $c_b\sim\tfrac14 b\log b$.

Finally, under \eqref{moment}, Lemma~\ref{criterion} gives
$F(w)=\prod_i(1-wx_i)$ with $r_0=0$. Since $\sum_i y_b(x_i)\le b^2 c$,
differentiating $\log F(1-b^2+b^2 w)$ near $w=0$ yields \eqref{yscale}.
Because $M_b(0)=\sum_i y_b(x_i)\to\infty$ by \eqref{count} while each
$y_b(x_i)\le 1$, the list $(x_i)$ must be infinite (without needing any
zero count).
\end{proof}

\section{Fixed-coordinate banded construction}\label{sec:matrix}

To build an operator directly in the fixed basis $(e_j)_{j\ge1}$ from
finite prime-power sums in $\re s>1$, we assemble a sequence of
increasingly large real algebraic matrices $X_n$ by Tarski quantifier
elimination. Every stage is unconditionally decidable (falling back to a
prescribed diagonal tail if infeasible), and we show that whenever the
moment inequalities \eqref{moment} hold, every stage succeeds and stays
close enough in trace norm to be inductively extended.

\subsection{Finite prime truncations and Chebyshev precision}\label{subsec:data}
To control the $\ell^1$ distance between sorted eigenvalue lists via
$1$-Lipschitz test functions $f(t)=tw(t)$ ($f(0)=0$), we decompose the
rescaling $y_a(t)$ dyadically across scales $b\in\{1,2,4,\dots,a\}$ and
approximate each dyadic piece by a polynomial $p_b(y_b(t))$ of degree
$\mathfrak{d}_n$; multiplying by $t$ produces a test function $q_p(t)$
whose trace is linear in the moments $L_{b,k}=\sum_i x_i y_b(x_i)^k$.

We adopt the base convention $N_1:=0$ (with empty initial block $X_1$).
At each stage $n\ge2$, we fix the dyadic scale, even matrix dimension,
Jackson kernel parameter, and polynomial degree
\begin{equation}\label{eq:stage-params}
  a_n=2^n,\qquad N_n=2a_n(n+2),\qquad J_n=16a_n,\qquad \mathfrak{d}_n=2J_n-2.
\end{equation}
Here $N_n$ is even (required by the paired $\pi/4$-rotations below) and
satisfies $N_n\ge 2c_{a_n}$ by \eqref{count}, while $J_n=16a_n$ makes
the Jackson approximation error $9\pi\sqrt3/(4J_n)$ strictly below
$1/a_n$. Throughout a fixed stage $n$, we abbreviate
$a_n,N_n,J_n,\mathfrak{d}_n$ by $a,N,J,\mathfrak{d}$ and work with the
$n+1$ dyadic scales $b\in\{1,2,4,\dots,a\}$. From the scaled germs
$M_b(w)=\sum_{k\ge0}m_{b,k}w^k$ in \eqref{scaled}, we define the linear
moment table $L_{b,k}$ inductively by
\[
  L_{1,k}=m_k,\qquad L_{b,0}=c,\qquad
  L_{b,k}=\frac{b^2 L_{b,k-1}-m_{b,k-1}}{b^2-1}\qquad(b>1,\ k\ge1).
\]
Under \eqref{yscale}, the identity $(b^2-1)t y_b(t)=b^2 t-y_b(t)$ gives
$L_{b,k}=\sum_i x_i y_b(x_i)^k$.

A \emph{permitted test tuple} at stage $n$ is a tuple
$p=(p_b)_{b\in\{1,2,4,\dots,a\}}$ of real polynomials
$p_b(y)=\sum_{k=0}^{\mathfrak{d}} p_{b,k}y^k$ satisfying, on $[0,1]$,
\begin{equation}\label{eq:permitted}
  |p_b(y)|\le 2,\qquad \left|\sum_b p_b(y_b(t))\right|\le 2,
  \qquad q_p(t):=t\sum_b p_b(y_b(t)).
\end{equation}

\begin{lemma}[Explicit finite-prime precision]\label{lem:prec}
For each stage $n\ge2$, truncating the prime sum in \eqref{scaled} at
$U=2^{128\mathfrak{d}}\le 2^{4096a}$ and evaluating the digamma and elementary
series to explicit rational interval enclosures yields rational
approximations $\widehat L_{b,k}$ defining a linear functional
$\widehat L_n(p)=\sum_{b,k}p_{b,k}\widehat L_{b,k}$ such that for every
permitted test tuple $p$,
\begin{equation}\label{prec}
  \left|\widehat L_n(p)-\sum_{b,k}p_{b,k}L_{b,k}\right|\le\frac1a.
\end{equation}
\end{lemma}

\begin{proof}
On the disk $|w|\le\tfrac14$, we have $\re\sqrt{1-w}\ge\sqrt3/2$, so
$\re s-1=b\re\sqrt{1-w}-\tfrac12\ge b\delta$ with
$\delta=(\sqrt3-1)/2>\tfrac13$. Integrating the decreasing majorant
$(\log v)v^{-1-b\delta}$ for $v\ge U$ bounds the truncation error of
$M_b(w)$ on $|w|\le\tfrac14$ by
\[
  \frac{U^{-\delta}}{\sqrt3}\left(\frac{\log U}{\delta}+\frac1{\delta^2}\right)
  \le 2^{-32\mathfrak{d}}:
\]
the prefactor $b^2/(2|z|)\le b/\sqrt3$ cancels $b^{-1}$ in the leading
integral term $(\log U)/(b\delta)$ and leaves
$b^{-1}\delta^{-2}\le\delta^{-2}$ and $U^{-b\delta}\le U^{-\delta}$
since $b\ge1$, while $(384\mathfrak{d}+9)2^{-128\mathfrak{d}/3}\le 2^{-32\mathfrak{d}}$ for $\mathfrak{d}\ge2$.
Cauchy's coefficient inequality on $|w|=\tfrac14$ costs at most $4^{\mathfrak{d}}$.

For the gamma term in \eqref{scaled} at $v=(b+\tfrac12)/2>0$, we use the
partial-fraction series \cite{dlmf}
\[
  \psi(v)=-\Eul+\sum_{\ell\ge0}\left(\frac1{\ell+1}-\frac1{\ell+v}\right),
  \qquad
  [\tau^k]\psi(v+\tau)=(-1)^{k+1}\sum_{\ell\ge0}(\ell+v)^{-k-1}
  \quad(k\ge1),
\]
bounding the first tail from $M\ge1$ by $|v-1|\sum_{\ell\ge M}\ell^{-2}$,
higher tails by integrals, and $\Eul$ to error $1/M$ by harmonic sums.
Doubling precision and summation cutoffs in rational interval series
arithmetic until each truncated coefficient is enclosed to further error
$2^{-30\mathfrak{d}}$ and taking rational midpoints gives total error at most
$2^{-29\mathfrak{d}}$ in $m_{b,k}$. The recurrence for $L_{b,k}$ amplifies this by
at most $2(\tfrac43)^{\mathfrak{d}}$.

For any permitted tuple $p$, cosine integration bounds the Chebyshev
coefficients of $p_b$ in the basis $T_k(2y-1)$ by $4$. The Chebyshev
recurrence bounds the $\ell^1$ monomial-coefficient norm of $T_k(2y-1)$
by $7^k$, so $\sum_{k=0}^{\mathfrak{d}}|p_{b,k}|\le 8\cdot 7^{\mathfrak{d}}$. Summing over the
$n+1$ scales gives error at most
$(n+1)\cdot 8\cdot 7^{\mathfrak{d}}\cdot 2(\tfrac43)^{\mathfrak{d}} 2^{-29\mathfrak{d}}\le 1/a$, proving
\eqref{prec}.
\end{proof}

We fix one deterministic rational interval implementation meeting the
bounds of Lemma~\ref{lem:prec} throughout; every theorem below holds for
any such implementation.

\subsection{The Tarski finite-decision program and fail-safe continuation}\label{subsec:program}
Bare bandwidth $\le 4$ on $B$ would not prevent high powers $B^k$ or
$e^{-\ii tH}$ from spreading across the entire lattice, nor would it
prevent a zero eigenvalue from appearing in the trace-class limit. To
enforce all-time four-site confinement, finite-dimensional reducing
cyclic spaces, and $\ker X=\{0\}$, condition~(2) below orders the
Rayleigh quotients of the cyclic subspaces $\mathcal K_i(B)$ and
$\mathcal K_j(B)$ whenever $j>i+4$.

At stage $n\ge2$, recalling that $P_j$ denotes the projection onto
$\operatorname{span}\{e_1,\dots,e_j\}$, we consider real symmetric
$N\times N$ matrices $B$ satisfying the following five conditions:
\begin{enumerate}
\item $B>0$, $\Tr(B)<1$, and the characteristic polynomial of $B$ has
      nonzero discriminant (so $B$ has simple spectrum).
\item Writing $\mathcal K_i(B)=\operatorname{span}\{B^k e_i:0\le k<N\}$
      for the cyclic space of $e_i$, whenever $j>i+4$ one has
      \begin{equation}\label{order}
        \langle Bu,u\rangle\norm{v}^2\ge\langle Bv,v\rangle\norm{u}^2
        \qquad(u\in\mathcal K_i(B),\ v\in\mathcal K_j(B)).
      \end{equation}
\item For every cut $1\le j<N$ other than the earlier stage sizes $N_m$
      ($2\le m<n$), every orthogonal projection $E$ of rank $j$
      commuting with $B$ whose range has Rayleigh quotients at least
      those of its orthogonal complement satisfies
      \begin{equation}\label{mix}
        \normhs{(\Id-P_j)E P_j}^2\ge\frac18.
      \end{equation}
\item With $t_n=2(n+2)/a$, every permitted test tuple $p$ of
      \eqref{eq:permitted} satisfies
      \begin{equation}\label{test}
        \left|\Tr\bigl(q_p(B)\bigr)-\widehat L_n(p)\right|
        \le r_n:=2t_n+\frac2a.
      \end{equation}
\item If stage $n-1$ succeeded with output $X_{n-1}$, then
      \begin{equation}\label{close}
        \normtr{B-(X_{n-1}\oplus 0)}\le v_{n-1},
        \qquad v_m:=(16m+35)2^{-m}
      \end{equation}
      holds (where $v_m$ is the sum $u_m+t_m+a_m^{-1}$ of the separation,
      tail, and tie-breaking budgets in Proposition~\ref{prop:feasible}).
\end{enumerate}

\begin{lemma}[First-order definability and decidability]\label{lem:fo}
At every stage $n\ge2$, the feasibility of conditions~(1)--(5) is a
decidable first-order sentence over the real closed field
$(\R,+,\cdot,<)$ with real algebraic parameters (the entries of
$X_{n-1}$ and the rational numbers $\widehat L_{b,k}$). Whenever the
feasible set is nonempty, it contains a real algebraic matrix.
\end{lemma}

\begin{proof}
Each condition translates into a polynomial formula over $\R$:
\begin{itemize}
\item Condition~(1): positive definiteness $B>0$ is positivity of all
      leading principal minors; $\Tr(B)<1$ and nonzero discriminant are
      strict polynomial inequalities in the entries of $B$.
\item Condition~(2): parameterizing $u=\sum_{k=0}^{N-1}\xi_k B^k e_i$
      and $v=\sum_{k=0}^{N-1}\eta_k B^k e_j$ turns \eqref{order} into a
      universally quantified polynomial inequality over
      $(\xi,\eta)\in\R^{2N}$.
\item Condition~(3): an orthogonal projection of rank $j$ commuting with
      $B$ is defined by the polynomial equations $E^2=E=E^\top$,
      $\Tr(E)=j$, and $EB=BE$; the Rayleigh-quotient dominance is
      $\forall u,v\in\R^N,\ \langle B(Eu),Eu\rangle\norm{(\Id-E)v}^2\ge\langle B(\Id-E)v,(\Id-E)v\rangle\norm{Eu}^2$,
      and \eqref{mix} is a polynomial inequality in the entries of $E$.
\item Condition~(4): the permitted-tuple condition \eqref{eq:permitted}
      is universally quantified over the finite-dimensional coefficient
      vector $(p_{b,k})\in\R^{(n+1)(\mathfrak{d}+1)}$ and $y,t\in[0,1]$ (clearing
      the positive denominators $1+(b^2-1)t>0$). For each $b$, since
      $B>0$, the matrix $\Id+(b^2-1)B$ has strictly positive
      determinant, so $y_b(B)=b^2 B(\Id+(b^2-1)B)^{-1}$ and
      $\Tr(q_p(B))$ are rational functions of the entries of $B$ with
      strictly positive denominators; clearing denominators gives a
      first-order polynomial inequality.
\item Condition~(5): the trace-norm bound $\normtr{S}\le v_{n-1}$ for
      the symmetric matrix $S=B-(X_{n-1}\oplus 0)$ is equivalent to the
      existentially quantified statement
      $\exists S_+,S_-\text{ symmetric}: S=S_+-S_-,\ S_+\ge0,\ S_-\ge0,\ \Tr(S_++S_-)\le v_{n-1}$
      (with $S_+\ge0$ expressed as
      $\forall x\in\R^N,\ \langle S_+ x,x\rangle\ge0$, and similarly for
      $S_-$, by the Jordan decomposition and trace-norm triangle
      inequality).
\end{itemize}
Tarski quantifier elimination over real closed fields \cite{tarski}
decides feasibility in finitely many steps and guarantees that any
nonempty definable set contains a real algebraic point.
\end{proof}

\step{Deterministic selection and fail-safe tail}
When stage $n$ is feasible, we choose a real algebraic matrix $X_n$ by a
fixed deterministic rule. Specifically, we encode each upper-triangular
real algebraic entry ($1\le i\le j\le N$) by its degree, its ascending
integer polynomial coefficients (with nonzero leading coefficient), and
an isolating open rational interval containing a unique real root and
having neither endpoint a root. Reading these encodings row by row using
standard prefix-free binary codes for integers and rationals, we select
the first valid bit string in length-then-lexicographic order that
satisfies conditions~(1)--(5).

If any stage fails, let $n_0\ge2$ be the first failing stage. Recalling
the convention $N_1:=0$ (with empty initial block $X_1$), we freeze the
last successful block $X_{n_0-1}$ permanently and, for every $n\ge n_0$,
set $X_n:=X_{n_0-1}\oplus\operatorname{diag}((1+s_j^2)^{-1})_{N_{n_0-1}<j\le N_n}$;
in the limit operator, every subsequent diagonal position $j>N_{n_0-1}$
receives $(1+s_j^2)^{-1}$ with zero off-diagonal entries. Here each
rational $s_j\in\mathbb Q$ satisfies $d_j<s_j<d_j+1/j$ and is selected
deterministically as the upper endpoint of the first pair of rational
endpoints of width less than $1/j$---enumerated in order of increasing
bit length and precision $2^{-r}$---whose lower endpoint is certified
strictly above $2\pi e$ (via the precision-$2^{-r}$ rational upper
enclosure of $2\pi e$) and across which
$\frac{t}{2\pi}\log\frac{t}{2\pi e}-j$ has opposite strict signs.
Because the defining function is continuous and strictly increasing on
$(2\pi e,\infty)$, this search always terminates.

\step{The two-layer $\pi/4$-rotation stencil}
The geometric engine behind both bandwidth four and the non-diagonal
mixing bound \eqref{mix} is a fixed two-layer orthogonal rotation
$U=U_e U_o$ on any even block of size $2m$. Here the inner layer $U_o$
rotates disjoint odd pairs $(1,2),(3,4),\dots,(2m-1,2m)$ by $\pi/4$,
while the outer layer $U_e$ rotates disjoint even pairs
$(2,3),(4,5),\dots,(2m-2,2m-1)$ by $\pi/4$ and leaves indices $1$ and
$2m$ fixed (Figure~\ref{fig:stencil}).

Conjugating any strictly decreasing positive diagonal matrix $D_0$ by the real
orthogonal matrix $U=U_e U_o$ ($U^*=U^\top$) produces a simple real
symmetric matrix $B=U D_0 U^*$ with two key properties:
\begin{enumerate}
\item \emph{Row support radius at most~$2$:} Each factor $U_e,U_o$ moves
      indices by at most~$1$, so each row of $U$ is supported within
      distance~$2$ of its index. Hence $B=U D_0 U^*$ (and every
      function of $B$) has bandwidth at most~$4$, and its cyclic spaces
      automatically satisfy \eqref{order}.
\item \emph{Exact leakage $1/4\ge 1/8$ at every interior cut:} The
      rank-$j$ top spectral projection of $B$ is $E_j=U P_j U^*$. For
      odd $j$, $P_j$ commutes with $U_e$, so
      $(\Id-P_j)U P_j U^* P_j = U_e(\Id-P_j)(U_o P_j U_o^*)P_j U_e^*$.
      The single $2\times 2$ rotation block straddling cut $(j,j+1)$ has
      \[
        U_o P_j U_o^*\big|_{\{j,j+1\}}
        =\frac12\begin{pmatrix}1&1\\1&1\end{pmatrix},
        \qquad
        (\Id-P_j)(U_o P_j U_o^*)P_j\big|_{\{j,j+1\}}
        =\begin{pmatrix}0&0\\\tfrac12&0\end{pmatrix},
      \]
      whose squared Hilbert--Schmidt norm is $(1/2)^2=1/4$. For even
      $j$, $P_j$ commutes with $U_o$, leaving the identical $2\times 2$
      calculation for $U_e$ with squared leakage $1/4$.
\end{enumerate}
Crucially, because each stage size $N_n$ is even, appending a fresh
even rotated block of size $N_{n+1}-N_n$ preserves \eqref{order} and
\eqref{mix} inside both blocks, while the joining cut $j=N_n$ is
exempted by condition~(3). Moreover, for any simple symmetric matrix,
both \eqref{order} and \eqref{mix} depend only on the ordered eigenbasis
and therefore persist unchanged if the eigenvalues are replaced by any
other strictly decreasing positive list in the same eigenvectors.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth, font=\footnotesize]
  \begin{scope}[xshift=0cm]
    \node[anchor=west, font=\bfseries\small] at (-0.15,3.70) {(a) Two-layer $\pi/4$-rotation stencil $U=U_e U_o$};
    \foreach \i in {1,...,8} {
      \draw[figgray!60, thick] (\i*0.85, 0.3) -- (\i*0.85, 2.75);
      \node[below=2pt, font=\scriptsize, figink] at (\i*0.85, 0.3) {$\i$};
    }
    \draw[dashed, figblue, thick] (2.975, 0.1) -- (2.975, 2.85);
    \node[above=2pt, font=\scriptsize, align=center, figblue] at (2.55, 2.82) {odd cut ($P_3$ comm.\ $U_e$)};
    \draw[dashed, figamber, thick] (5.525, 0.1) -- (5.525, 2.85);
    \node[above=2pt, font=\scriptsize, align=center, figamber] at (5.95, 2.82) {even cut ($P_6$ comm.\ $U_o$)};
    \foreach \k in {1,3,5,7} {
      \fill[figfill, draw=figblue, thick, rounded corners=2pt]
        (\k*0.85-0.18, 0.85) rectangle (\k*0.85+1.03, 1.35);
      \node[font=\scriptsize, figblue] at (\k*0.85+0.425, 1.10) {$\pi/4$};
    }
    \node[left=3pt, font=\scriptsize, figblue] at (0.65, 1.10) {$U_o$};
    \foreach \k in {2,4,6} {
      \fill[figsand, draw=figamber, thick, rounded corners=2pt]
        (\k*0.85-0.18, 1.85) rectangle (\k*0.85+1.03, 2.35);
      \node[font=\scriptsize, figamber] at (\k*0.85+0.425, 2.10) {$\pi/4$};
    }
    \node[left=3pt, font=\scriptsize, figamber] at (0.65, 2.10) {$U_e$};
    \node[anchor=west, font=\scriptsize, align=left, figgray] at (0.45, -0.52) {Interior leakage $\normhs{(\Id-P_j)E_j P_j}^2=\tfrac14\ge\tfrac18$;\\row support radius $\le2$ (bandwidth $\le4$).};
  \end{scope}

  \begin{scope}[xshift=8.55cm]
    \node[anchor=west, font=\bfseries\small] at (-0.1,3.70) {(b) Appending an even block};
    \fill[figfill, draw=figblue, thick] (0.05, 1.15) rectangle (2.35, 2.65);
    \node[align=center, font=\scriptsize, figblue] at (1.20, 1.90) {Prior block\\$N_n\times N_n$\\(new eigenvalues)};
    \fill[figsand, draw=figamber, thick] (2.35, 0.15) rectangle (4.15, 1.15);
    \node[align=center, font=\scriptsize, figamber] at (3.25, 0.65) {New rotated\\block (even)};
    \draw[figgray!50] (0.05, 0.15) rectangle (4.15, 2.65);
    \node[font=\scriptsize, figgray] at (3.25, 1.90) {$0$};
    \node[font=\scriptsize, figgray] at (1.20, 0.65) {$0$};
    \draw[thick, densely dotted, figink] (2.35, -0.05) -- (2.35, 2.85);
    \node[above=2pt, font=\scriptsize, figink] at (2.35, 2.82) {exempt join $j=N_n$};
    \node[anchor=west, font=\scriptsize, align=left, figgray] at (0.05, -0.52) {Bandwidth $\le 4$ and \eqref{order}\\persist globally across stages.};
  \end{scope}
\end{tikzpicture}
\caption{Geometric mechanism of the fixed-coordinate banded construction: (a) the two-layer $\pi/4$-rotation $U=U_e U_o$ on an even block guarantees row support radius $\le 2$ (hence bandwidth $\le 4$ for $U D_0 U^*$) and exact squared leakage $1/4\ge 1/8$ across every interior cut; (b) extending stage $n$ to $n+1$ replaces eigenvalues in the existing eigenbasis and appends a fresh even rotated block across the exempt join $j=N_n$.}
\label{fig:stencil}
\end{figure}

\subsection{Jackson approximation, trace separation, and feasibility}\label{subsec:feasible}
To show that any successful stage $n$ stays close enough in trace norm
to the true spectrum to be extended to stage $n+1$, we prove that the
permitted trace tests \eqref{test} control the $\ell^1$ distance between
sorted eigenvalue lists.

\begin{lemma}[Jackson polynomial tests and eigenvalue separation]\label{lem:dist}
At stage $n\ge2$:
\begin{enumerate}
\item For every real $1$-Lipschitz function $f$ on $[0,1]$ with
      $f(0)=0$, there exists a permitted test tuple $p$ of
      \eqref{eq:permitted} such that
      \begin{equation}\label{testerror}
        |f(t)-q_p(t)|\le \frac{(n+1)t}{a}+a^{-2}\qquad(t\in[0,1]).
      \end{equation}
\item If two positive $N\times N$ contractions $B,B'$ with
      $\Tr(B),\Tr(B')\le 1$ both satisfy \eqref{test}, then their
      decreasing eigenvalue lists $(\mu_i)_{i=1}^N$ and
      $(\mu'_i)_{i=1}^N$ (counted with multiplicity) satisfy
      \begin{equation}\label{dist}
        \sum_{i=1}^N|\mu_i-\mu'_i|\le u_n:=\frac{14n+30}{a}.
      \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\step{Step 1 (Jackson kernel bound)}
For any integer $J\ge2$, we set $A_J=(2J^3+J)/3$ and define the positive
Jackson kernel
\[
  K_J(v)=A_J^{-1}\left|\sum_{l=0}^{J-1}e^{\ii lv}\right|^4.
\]
The inner squared modulus has Fourier coefficients $b_k=(J-|k|)_+$ with
$\sum_k b_k^2=A_J$, so $K_J$ has mass~$1$ under $\dd v/(2\pi)$ on
$[-\pi,\pi]$. Summing squared first differences gives the normalized
first cosine moment $\sum_k b_k b_{k+1}/A_J=1-J/A_J$, whence
\[
  \int_{-\pi}^\pi v^2 K_J(v)\frac{\dd v}{2\pi}
  \le\pi^2\int_{-\pi}^\pi\sin^2(v/2)K_J(v)\frac{\dd v}{2\pi}
  =\frac{\pi^2 J}{2A_J}\le\frac{3\pi^2}{4J^2}.
\]
For any Lipschitz function $\vartheta$ on $[0,1]$, convolving
$\vartheta(\sin^2(\theta/2))$ with $K_J$ yields an even trigonometric
polynomial of degree $2J-2$---hence an algebraic polynomial of degree
$\mathfrak{d}=2J-2$ in $y=\sin^2(\theta/2)$---that preserves the uniform bound
$\norm{\vartheta}_\infty$. Because
$\bigl|\frac{\dd}{\dd\theta}\sin^2(\theta/2)\bigr|\le\tfrac12$,
Cauchy--Schwarz bounds the uniform error by
\[
  \frac12\operatorname{Lip}(\vartheta)\int_{-\pi}^\pi |v|K_J(v)\frac{\dd v}{2\pi}
  \le\frac12\operatorname{Lip}(\vartheta)\frac{\pi\sqrt3}{2J}
  =\frac{\pi\sqrt3}{4J}\operatorname{Lip}(\vartheta).
\]

\step{Step 2 (Dyadic change of variables and \eqref{testerror})}
Let $f$ be $1$-Lipschitz on $[0,1]$ with $f(0)=0$, and set $w(t)=f(t)/t$
for $t>0$. We decompose $y_a(t)=\sum_b \chi_b(t)$ with $\chi_1(t)=t$ and
$\chi_b(t)=y_b(t)-y_{b/2}(t)$ for $b\in\{2,4,\dots,a\}$, and we express
$\vartheta_b=\chi_b w$ as a function of $y=y_b(t)\in[0,1]$ (setting
$\vartheta_b(0)=0$). Clearly $\norm{\vartheta_b}_\infty\le 1$, and $\vartheta_1=f$ has
Lipschitz constant at most~$1$. For $b>1$, direct substitution gives the
scale-independent formula
\[
  \chi_b=\frac{3y(1-y)}{4-3y},\qquad
  |\chi_b'(y)|\le 3,\qquad
  \frac{\dd\log t}{\dd y}=\frac{1}{y(1-y+y/b^2)},\qquad
  |w'(t)|\le\frac2t\ \text{a.e.}
\]
Using $\chi_b\le 3y(1-y)$ and the product rule on $(0,1)$ gives
\[
  |\vartheta_b'(y)|
  \le |\chi_b'(y)|\,|w(t)|+\chi_b(y)\,t|w'(t)|\frac{\dd\log t}{\dd y}
  \le 3+\frac{3y(1-y)\cdot 2}{y(1-y+y/b^2)}
  \le 3+6=9\qquad\text{a.e.},
\]
so $\operatorname{Lip}(\vartheta_b)\le 9$ by continuity at the endpoints.

Applying Step~1 with $J=16a$ to each $\vartheta_b$ yields polynomials $p_b$
of degree $\mathfrak{d}=2J-2$ satisfying $|p_b(y)|\le 1\le 2$ and
$|p_b(y)-\vartheta_b(y)|\le 9\pi\sqrt3/(4J)<1/a$. Since
$\sum_b \vartheta_b(y_b(t))=w(t)y_a(t)$, we have
$|\sum_b p_b(y_b(t))|\le 1+(n+1)/a\le 2$ (as $n\ge2$), so $p=(p_b)$ is a
permitted tuple. Multiplying by $t$ and using
$t(1-y_a(t))=t(1-t)/(1+(a^2-1)t)\le a^{-2}$ on $[0,1]$ proves
\eqref{testerror}.

\step{Step 3 (Separation of eigenvalue lists)}
For any $1$-Lipschitz function $f$ with $f(0)=0$, summing \eqref{testerror} over
either $N$-point eigenvalue list of trace at most~$1$ yields
\[
  \left|\sum_{i=1}^N f(\mu_i)-\Tr(q_p(B))\right|
  \le \frac{n+1}{a}+\frac{N}{a^2}=\frac{3n+5}{a},
\]
and identically for $B'$. By \eqref{test},
$|\sum_i f(\mu_i)-\sum_i f(\mu'_i)|\le 2r_n+2(3n+5)/a=u_n$. Let
$\Delta(t)=\#\{i:\mu_i>t\}-\#\{i:\mu'_i>t\}$. At every threshold
$t\in[0,1]$, the two index sets are nested, so
$\int_0^1|\Delta(t)|\dd t=\sum_{i=1}^N|\mu_i-\mu'_i|$; taking $f$ to be
the primitive of $\operatorname{sign}\Delta$ vanishing at $0$ attains
this integral and proves \eqref{dist}.
\end{proof}

\begin{proposition}[Universal feasibility under \eqref{moment}]\label{prop:feasible}
If the prime moment functional \eqref{mdef} satisfies \eqref{moment},
then every stage $n\ge2$ of the finite-decision program in
\sr{subsec:program} is feasible and succeeds, irrespective of which
feasible matrices $X_2,\dots,X_{n-1}$ were selected at earlier stages.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:scales} and Lemma~\ref{criterion}, there is an
infinite nonincreasing sequence $1>x_1\ge x_2\ge\cdots>0$ with
$\sum_i x_i=c<1$ and $L_{b,k}=\sum_i x_i y_b(x_i)^k$. At stage $n\ge2$,
at most $2c_a\le N$ entries exceed $(1+a^2)^{-1}$ (since these satisfy
$y_a(x_i)>\tfrac12$). On the remaining tail, $y_a(t)\ge a^2 t/2$, so
\[
  \sum_{i>N}x_i\le\frac{2c_a}{a^2}\le t_n.
\]
For any permitted tuple $p$, $|q_p(t)|\le 2t$, so truncating the
infinite list to $(x_1,\dots,x_N)$ perturbs $\sum_i q_p(x_i)$ by at most
$2t_n$. Combining with Lemma~\ref{lem:prec} shows that $(x_1,\dots,x_N)$
satisfies \eqref{test} with strict slack at least $1/a$ (since
$r_n=2t_n+2/a$). Because $\Tr(q_p(\cdot))$ has uniformly bounded
derivatives on $[0,1]^N$ (by the coefficient bound in
Lemma~\ref{lem:prec} and $t y'_b(t)\le 1$), any sufficiently small
strictly decreasing perturbation of $(x_1,\dots,x_N)$---for example
$x_i(1-\eps' i/(N+1))$ with small $\eps'>0$, costing less than $\eps'$
in $\ell^1$ sum---breaks all ties while still passing \eqref{test}.

At the initial stage $n=2$, conjugating such a strictly decreasing
perturbation of $(x_1,\dots,x_{N_2})$ by the two-layer $\pi/4$-rotation
$U=U_e U_o$ yields a real witness for conditions~(1)--(4) (condition~(5)
is vacuous). Inductively, given any feasible matrix $X_n$ at stage $n$,
we construct a candidate $B$ at stage $n+1$ in three steps:
\begin{enumerate}
\item We replace the eigenvalues of $X_n$ by $x_1,\dots,x_{N_n}$ in the
      \emph{same} ordered eigenbasis; by Lemma~\ref{lem:dist}(2) this
      costs at most $u_n$ in trace norm.
\item We append $x_{N_n+1},\dots,x_{N_{n+1}}$ in a fresh even block of size
      $N_{n+1}-N_n$ rotated by $U_e U_o$ (Figure~\ref{fig:stencil}(b)),
      costing at most $\sum_{i>N_n}x_i\le t_n$ in trace norm.
\item We apply a sufficiently small strictly decreasing perturbation to the
      entire $N_{n+1}$-element list (breaking any ties, including across
      the join $N_n$) in those same eigenvectors, at trace-norm cost
      strictly less than $1/a_n$, so that \eqref{test} holds at stage
      $n+1$.
\end{enumerate}
Because the eigenbasis of the prior block and the new rotated block
retain \eqref{order} and \eqref{mix} inside each block, the old block
sits spectrally above the new block, and the join cut $j=N_n$ is exempt
in condition~(3), conditions~(1)--(4) hold. The total trace-norm
distance to $X_n\oplus 0$ is strictly below $u_n+t_n+1/a_n=v_n$, giving
condition~(5). By Lemma~\ref{lem:fo}, a real witness guarantees a real
algebraic solution, so stage $n+1$ succeeds.
\end{proof}

\section{Limit operator, domains, finite sections, and compactness}\label{sec:limit}

Passing from the finite matrices $X_n$ to the unbounded lattice
operators $A=g(X)$ and $H$ must succeed uniformly in both outcomes of
the decision rule (whether every stage succeeds or the fail-safe tail
triggers). We first establish trace-norm convergence, trivial kernel,
and all-time four-site confinement, then deduce Schatten and columnwise
error bounds together with the exact finite-section eigenvalue rule, and
finally desmooth the Euler-region Poisson kernel to prove
$\lambda_j-d_j=o(1)$ and compactness of $A-D$ on $\operatorname{dom}D$.

\subsection{Trace-class limit, trivial kernel, and site confinement}\label{subsec:limit-core}
We first examine the convergence of $X_n$ on $\ell^2(\N_{\ge1})$ (viewing
each $N_n\times N_n$ matrix as extended by zero to $\ell^2(\N_{\ge1})$).

\begin{proposition}[Trace-class limit and trivial kernel]\label{prop:limit}
In both outcomes of the program in \sr{subsec:program}, the operators
$X_n$ converge in trace norm to a positive, injective, trace-class
operator $X$ on $\ell^2(\N_{\ge1})$ with $\norm{X}<1$ and
\begin{equation}\label{trace}
  \normtr{X-X_n}\le \tau_n:=\sum_{m\ge n}v_m=(32n+102)2^{-n}
  \qquad(n\ge2).
\end{equation}
If all stages succeed, then $X$ obeys the exact moment identities
\begin{equation}\label{traceid}
  \Tr(X^{k+1})=m_k\qquad(k\ge0),
\end{equation}
and the cyclic-space ordering \eqref{order} passes to $X$ in the limit
(yielding \eqref{ph:order} below with $r=4$).
\end{proposition}

\begin{proof}
If all stages succeed, \eqref{close} gives \eqref{trace} directly by
summing $\sum_{m\ge n}(16m+35)2^{-m}=(32n+102)2^{-n}$. If stage $n_0\ge2$ is the first failing stage, the tail $(1+s_j^2)^{-1}$
of \sr{subsec:program} obeys $s_j>d_j\ge 2\pi j/\log j$ for $j\ge3$
(since $\frac{t}{2\pi}\log\frac{t}{2\pi e}$ at $t=2\pi j/\log j$ is
below $j$, automatic whenever $2\pi j/\log j\le 2\pi e$). Integrating
$(\log t)^2/t^2$ and using $\log N_m\le 2(m+2)$ gives
\[
  \sum_{j>N_m}\frac{1}{1+s_j^2}
  \le\frac{(\log N_m)^2+2\log N_m+2}{4\pi^2 N_m}\le t_m<v_m
  \qquad(m\ge2).
\]
For $n\ge n_0$, $\normtr{X-X_n}=\sum_{j>N_n}(1+s_j^2)^{-1}<v_n<\tau_n$;
for $n<n_0$, telescoping \eqref{close} up to $n_0-1$ and adding the
tail past $N_{n_0-1}$ gives
$\normtr{X-X_n}\le\sum_{m=n}^{n_0-2}v_m+\sum_{j>N_{n_0-1}}(1+s_j^2)^{-1}<\sum_{m=n}^{n_0-1}v_m<\tau_n$.
Thus \eqref{trace} holds on the failed branch as well, and the limit $X$
manifestly has infinite rank, $\ker X=\{0\}$, and $\norm{X}<1$.

Suppose now that all stages succeed. Applying \eqref{test} to the
single-scale monomial test $p_1(y)=y^k$ ($p_b\equiv 0$ for $b>1$) and
letting $n\to\infty$ (so $\mathfrak{d}_n\to\infty$, $r_n\to 0$, and $1/a_n\to 0$)
gives \eqref{traceid} via Lemma~\ref{lem:prec} and telescoping of fixed
powers on contractions in trace norm. In particular,
$\norm{X}\le\Tr(X)=c<1$. Let $(x_i)$ denote the positive eigenvalues
of $X$ with repetition. Then \eqref{traceid} gives
$M(w)=\sum_i x_i/(1-wx_i)$ near $w=0$; by \eqref{euler} and summability,
this continues along the negative real ray, yielding
$\sum_i y_b(x_i)=M_b(0)\sim\tfrac14 b\log b$ by \eqref{count}. Hence
$X$ has infinitely many positive eigenvalues.

Finally, to rule out a hidden kernel on the successful branch, observe
first that for each real symmetric feasible matrix $X_n>0$, condition
\eqref{order} on real cyclic vectors extends immediately to complex
cyclic vectors $u=u_1+\ii u_2$, $v=v_1+\ii v_2$ (since
$\langle X_n u,u\rangle=\langle X_n u_1,u_1\rangle+\langle X_n u_2,u_2\rangle$
and $\norm{u}^2=\norm{u_1}^2+\norm{u_2}^2$). For $j>i+4$, every
eigenprojection of $X_n$ applied to $e_i$ lies in
$\mathcal K_i(X_n)=\operatorname{span}_\C\{X_n^k e_i:0\le k<N_n\}$ by
Lagrange interpolation on the finite spectrum of $X_n$; hence
\eqref{order} orders the spectral supports of $e_i$ and $e_j$, which
can share at most one eigenvalue, and its cross entry vanishes since
$\langle e_i,e_j\rangle=0$. Consequently, every polynomial $p(X_n)$---and
hence $p(X_n\oplus 0)$, which retains $p(0)\Id$ on the tail---has
bandwidth at most~$4$, and passing to the norm limit gives bandwidth at
most~$4$ for every polynomial $p(X)$. Thus the closed complex cyclic
space $\mathcal K_i(X)=\overline{\operatorname{span}}_\C\{X^k e_i:k\ge0\}$ is
contained in $\operatorname{span}_\C\{e_k:\max(1,i-4)\le k\le i+4\}$ and
has a finite spectral decomposition. Since $\mathcal K_i(X)$ and
$\mathcal K_j(X)$ are finite dimensional, any $u\in\mathcal K_i(X)$ and
$v\in\mathcal K_j(X)$ have the form $p(X)e_i$ and $q(X)e_j$ ($p,q\in\C[t]$)
and are norm limits of $p(X_n)e_i\in\mathcal K_i(X_n)$ and
$q(X_n)e_j\in\mathcal K_j(X_n)$, so \eqref{order} passes to all such
pairs with $j>i+4$. If some $e_i$ had a nonzero component in $\ker X$,
polynomial interpolation on the finite spectrum of $X|_{\mathcal K_i(X)}$
would place that kernel component in $\mathcal K_i(X)$; then
\eqref{order} would force $e_j\in\ker X$ for every $j>i+4$,
contradicting infinite rank. Hence $\ker X=\{0\}$.
\end{proof}

We now record the general site-confinement and core principle for any
positive injective trace-class operator satisfying the cyclic ordering
condition; we will invoke it both for our banded operator ($r=4$) and
for general comparison representations in \sr{sec:detector}.

\begin{proposition}[Site confinement and core property]\label{ph:conf}
Let $X$ be a positive, injective, trace-class operator on
$\ell^2(\N_{\ge1})$ with $\norm{X}<1$. With the strictly decreasing
scalar function $g(t):=\sqrt{t^{-1}-1}$ on $(0,1]$, let
$A=g(X)=\sqrt{X^{-1}-\Id}$ on its maximal domain and
$H=\left(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\right)$ on
$\operatorname{dom}A\oplus\operatorname{dom}A$. For each $i\ge1$, let
$\mathcal K_i=\overline{\operatorname{span}}_\C\{X^k e_i:k\ge0\}$. If
for some integer $r\ge0$ the order condition
\begin{equation}\label{ph:order}
  \langle Xu,u\rangle\ge\langle Xv,v\rangle
  \qquad(\text{unit }u\in\mathcal K_i,\ v\in\mathcal K_j,\ j>i+r)
\end{equation}
holds, then:
\begin{enumerate}
\item Every bounded Borel function of $A$ (and of $H$, across both
      lattice copies) has bandwidth at most $r$ in the site basis; in
      particular, a state supported on site $i$ remains within
      $[i-r,i+r]$ under $e^{-\ii tH}$ for all $t\in\R$.
\item Each $\mathcal K_i$ is a finite-dimensional reducing subspace for
      $X$ and $A$ contained in $\operatorname{span}\{e_k:\max(1,i-r)\le k\le i+r\}$.
\item Finitely supported vectors form a core for $A$ (and pairs of
      finitely supported vectors form a core for $H$), on which $A$ and
      $H$ have bandwidth at most $r$.
\end{enumerate}
\end{proposition}

\begin{proof}
Because $X$ is compact and injective, each eigenprojection of $X$
applied to $e_i$ lies in $\mathcal K_i$ (by functional calculus on
$\mathcal K_i$). Condition \eqref{ph:order} therefore orders the
spectral supports of $e_i$ and $e_j$ whenever $j>i+r$, so they share at
most one eigenvalue of $X$. If they share one, its cross entry vanishes
because the sum of all spectral cross entries equals
$\langle e_i,e_j\rangle=0$ (and $0$ is not an eigenvalue). Thus every
bounded Borel function of $X$---and hence of $A=g(X)$---has bandwidth at
most~$r$.

In particular, $\mathcal K_i$ is contained in
$\operatorname{span}\{e_k:\max(1,i-r)\le k\le i+r\}$, hence is finite
dimensional and reducing for $X$, with $X|_{\mathcal K_i}$ strictly
positive. On $\mathcal K_i$, $g(X)$ agrees with a polynomial in $X$, so
$Ae_i\in\mathcal K_i$ has bandwidth at most~$r$. Moreover, projecting
all basis vectors $e_i$ onto any eigenspace of $A$ produces finitely
supported vectors that span the finite-dimensional eigenspace; since
finite linear combinations of eigenvectors form a core for $A$, finitely
supported vectors form a core for $A$. Passing to the two lattice copies
of $H=\left(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\right)$
completes the proof. (The identical argument applies verbatim on
finite-dimensional $\C^N$ to any positive matrix $X$ satisfying
\eqref{ph:order}.)
\end{proof}

\subsection{The doubled Hamiltonian, Schatten error bounds, and finite sections}\label{subsec:op-errors}
On the successful branch, Proposition~\ref{ph:conf} applies directly to
the limit operator $X$ of Proposition~\ref{prop:limit} with $r=4$. On
the failed branch, $X=X_{n_0-1}\oplus\operatorname{diag}((1+s_j^2)^{-1})_{j>N_{n_0-1}}$
is the direct sum of the last successful finite block (which obeys
\eqref{order} with $r=4$) and a diagonal tail (bandwidth~$0$), so
conclusions~(1)--(3) of Proposition~\ref{ph:conf} hold directly with
$r=4$ without requiring \eqref{ph:order} across the block--tail
boundary. In both branches, this defines the unbounded positive
self-adjoint operator
$A=g(X)=\sqrt{X^{-1}-\Id}$ with compact inverse and bandwidth at most
four, and the self-adjoint doubled Hamiltonian
$H=\left(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\right)$ on
$\operatorname{dom}A\oplus\operatorname{dom}A$ (which we will identify
with $\operatorname{dom}D\oplus\operatorname{dom}D$ once compactness of
$A-D$ is established in Proposition~\ref{prop:compact}). Conjugating $H$
by the constant $2\times 2$ unitary
$2^{-1/2}\left(\begin{smallmatrix}\Id&\Id\\\Id&-\Id\end{smallmatrix}\right)$
gives $A\oplus(-A)$.

We set $K=(H^2+\tfrac14\Id)^{-1}$ and $R=(H-\ii\Id)^{-1}$. At each
finite stage $n\ge2$, we define $A_n=g(X_n)$ on $\operatorname{ran}P_{N_n}$,
form $H_n,K_n,R_n$ by the same formulas, and extend $K_n$ and $R_n$ by
zero to $\ell^2(\N_{\ge1})\oplus\ell^2(\N_{\ge1})$.

\begin{proposition}[Schatten approximation bounds and column Sylvester estimate]\label{prop:op-errors}
In both branches of the program:
\begin{enumerate}
\item $K=k(X)\oplus k(X)$ with $k(t)=t/(1-\tfrac34 t)$ is positive,
      injective, and trace class, while
      $R=\left(\begin{smallmatrix}\ii X&\sqrt{X-X^2}\\\sqrt{X-X^2}&\ii X\end{smallmatrix}\right)$
      is Hilbert--Schmidt; hence $H$ has compact resolvent, and for
      every $n\ge2$,
      \begin{equation}\label{errors}
        \normtr{K-K_n}\le 32 \tau_n,\qquad
        \normhs{R-R_n}^2\le 4 \tau_n.
      \end{equation}
\item For any fixed $m\ge1$, let $X^{(m)}=P_{m+4}X P_{m+4}$ and
      $X_n^{(m)}=P_{m+4}X_n P_{m+4}$ ($N_n\ge m+4$). Whenever rational
      bounds $0<\alpha<\beta<1$ satisfy
      $(\alpha+\tau_n)\Id\le X_n^{(m)}\le(\beta-\tau_n)\Id$ on
      $\operatorname{ran}P_{m+4}$ (which holds for all sufficiently
      large $n$ once $\alpha,\beta$ strictly bracket the spectrum of
      $X^{(m)}$ inside $(0,1)$), the first $m$ columns of $A$ satisfy
      \begin{equation}\label{eq:col-sylv}
        \norm{(A-A_n)P_m}\le\frac{\tau_n}{2\alpha^2\sqrt{1/\beta-1}}.
      \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1)} The formulas for $K$ and $R$ follow by functional calculus
from $A^2=X^{-1}-\Id$, giving compactness of all regular resolvents via
the resolvent identity. For any two positive trace-class contractions
$X,Y$, the two-sided resolvent identity
$k(X)-k(Y)=(\Id-\tfrac34 X)^{-1}(X-Y)(\Id-\tfrac34 Y)^{-1}$ gives
$\normtr{k(X)-k(Y)}\le 16\normtr{X-Y}$; doubling across the two copies
of $K$ yields $\normtr{K-K_n}\le 32\normtr{X-X_n}\le 32\tau_n$.

For $R$, we set $T=X-X^2$, $S=Y-Y^2$, and $B=\sqrt{T}-\sqrt{S}$. Since
$T-S=(\tfrac12\Id-X)(X-Y)+(X-Y)(\tfrac12\Id-Y)$ and
$\norm{\tfrac12\Id-X},\norm{\tfrac12\Id-Y}\le\tfrac12$, we have
$\normtr{T-S}\le\normtr{X-Y}$. Because $T,S\ge 0$ are trace class,
$\sqrt{T},\sqrt{S},B$ are Hilbert--Schmidt, so every product in
$T-S=\sqrt{T}B+B\sqrt{S}$ is trace class and trace cyclicity applies
against the bounded self-adjoint operator $\operatorname{sign}B$
(the Powers--St\o rmer inequality):
\[
  \normtr{T-S}
  \ge\Tr\bigl((\operatorname{sign}B)(T-S)\bigr)
  =\Tr\bigl(|B|(\sqrt{T}+\sqrt{S})\bigr)
  \ge\Tr(|B|^2)=\normhs{B}^2,
\]
evaluating the trace in an eigenbasis of $B$ where
$(\sqrt{T}+\sqrt{S})_{jj}\ge|\sqrt{T}-\sqrt{S}|_{jj}=|B|_{jj}$. Also
$\normhs{X-Y}^2\le\normtr{X-Y}$ since $-\Id\le X-Y\le\Id$. Summing the
four blocks of $R-R_n$ (two copies of $X-X_n$ and two copies of
$\sqrt{X-X^2}-\sqrt{X_n-X_n^2}$) yields
$\normhs{R-R_n}^2\le 4\normtr{X-X_n}\le 4\tau_n$.

\emph{(2)} In both branches, the entire cyclic space of each $e_i$
($1\le i\le m$) lies inside $\operatorname{ran}P_{m+4}$ (by
Proposition~\ref{ph:conf}(2) on the successful branch and
block-diagonality on the failed branch), so $g(X^{(m)})e_i=Ae_i$ and
$g(X_n^{(m)})e_i=A_n e_i$ for $1\le i\le m$. By \eqref{trace}, the
hypothesis places both spectra inside $[\alpha,\beta]$, so
$\norm{(X^{(m)})^{-1}-(X_n^{(m)})^{-1}}\le\alpha^{-2}\tau_n$ and
$g(X^{(m)}),g(X_n^{(m)})\ge\sqrt{1/\beta-1}\,\Id$. Setting
$Z=g(X^{(m)})-g(X_n^{(m)})$, we have the Sylvester equation
$g(X^{(m)})Z+Z g(X_n^{(m)})=(X^{(m)})^{-1}-(X_n^{(m)})^{-1}$, whose
unique solution is
\[
  Z=\int_0^\infty e^{-tg(X^{(m)})}\bigl((X^{(m)})^{-1}-(X_n^{(m)})^{-1}\bigr)
    e^{-tg(X_n^{(m)})}\dd t.
\]
Since $\norm{e^{-tg(X^{(m)})}},\norm{e^{-tg(X_n^{(m)})}}\le e^{-t\sqrt{1/\beta-1}}$,
integrating $e^{-2t\sqrt{1/\beta-1}}$ over $[0,\infty)$ gives
$\norm{Z}\le \tau_n/(2\alpha^2\sqrt{1/\beta-1})$, proving
\eqref{eq:col-sylv}. Simultaneously refining $n$ and rational pairs $(\alpha,\beta)$
encloses any finite block of entries of $A$ to arbitrary accuracy.
\end{proof}

\begin{proposition}[Exact finite-section eigenvalue rule]\label{prefixthm}
When all stages succeed, the first $m$ eigenvalues of $A$, in
nondecreasing order with multiplicity, agree exactly with the first $m$
eigenvalues of its leading $(m+4)\times(m+4)$ compression
$P_{m+4}A P_{m+4}$. Likewise, the $m$ greatest eigenvalues of $X$ agree
with the $m$ greatest eigenvalues of $P_{m+4}X P_{m+4}$.
\end{proposition}

\begin{proof}
Let $\mathcal L=\sum_{i=1}^m \mathcal K_i(X)$. By
Proposition~\ref{ph:conf}(2), each $\mathcal K_i(X)$ ($1\le i\le m$) is
reducing for $A$, so $\mathcal L$ is reducing for $A$, has dimension at
least $m$, and lies inside $\operatorname{ran}P_{m+4}$. Let $u$ be the
largest eigenvalue of $A|_{\mathcal L}$. Since
$\sigma(A|_{\mathcal L})=\bigcup_{i=1}^m\sigma(A|_{\mathcal K_i(X)})$,
some $\mathcal K_{i_0}(X)$ ($1\le i_0\le m$) contains an eigenvector for
$u$. Because $g$ is strictly decreasing and $j>m+4\ge i_0+4$, condition
\eqref{order} implies that every basis vector $e_j$ with $j>m+4$ has
spectral support for $A$ contained in $[u,\infty)$. Consequently, every
eigenspace of $A$ strictly below $u$ is completely contained in
$\operatorname{ran}P_{m+4}$, while on the orthogonal complement of those
eigenspaces inside $\operatorname{ran}P_{m+4}$ the quadratic form of $A$
is bounded below by $u$. If fewer than $m$ eigenvalues precede $u$, the
reducing subspace $\mathcal L$ supplies all remaining copies at $u$. The
exact same proof with reversed inequalities applies to $X$.
\end{proof}

\begin{remark}[Certified eigenvalue enclosures]
On the successful branch, letting $\mu_{n,i}$ ($1\le i\le m$) be the
$i$th largest eigenvalue of $X_n^{(m)}=P_{m+4}X_n P_{m+4}$,
\eqref{trace} and the min--max principle place the $i$th smallest
eigenvalue of $A$ inside $[g(\mu_{n,i}+\tau_n),g(\mu_{n,i}-\tau_n)]$ once both
arguments lie in $(0,1)$, and these intervals shrink to points as
$n\to\infty$.
\end{remark}

\subsection{Translated Poisson limit and compactness of \texorpdfstring{$A-D$}{A-D}}\label{subsec:compact}
To identify $\operatorname{dom}A=\operatorname{dom}D$ and prove that
$A-D$ is compact, we need the eigenvalue asymptotics $\lambda_j-d_j=o(1)$
directly from the Euler-region identity \eqref{traceid}. On the failed
branch, compactness of $A-D$ is immediate from the finite initial block
and $|s_j-d_j|<1/j$ on the tail.

Suppose now that all stages succeed (or more generally, let
$\lambda_j=g(x_j)>0$ be the eigenvalues of any positive self-adjoint
operator $A$ with
$X=(\Id+A^2)^{-1}$ trace class satisfying \eqref{traceid}, listed in
nondecreasing order with repetition). We define the symmetric spectral
counting measure and the Poisson kernel by
\[
  \nu=\sum_j(\delta_{\lambda_j}+\delta_{-\lambda_j}),\qquad
  \mathcal P_\sigma(t)=\frac{\sigma}{\pi(\sigma^2+t^2)}
  \qquad(\sigma>0).
\]

\begin{lemma}[Euler-region Poisson estimates and translated limit]\label{lem:translated}
Under \eqref{traceid}, for every $\sigma>\tfrac12$ and $z=\sigma+\ii T$,
\begin{equation}\label{poisson}
  (\mathcal P_\sigma*\nu)(T)=\frac1\pi\re\bigl(2z M(1-z^2)\bigr)
  =\frac1\pi\re\frac{V'(z)}{V(z)},
\end{equation}
and for all $|T|\ge2$ (respectively $T\ge2$),
\begin{align}
  (\mathcal P_\sigma*\nu)(T)&=\frac{1}{2\pi}\log\frac{|T|}{2\pi}+O_\sigma(1),
    \label{localmass}\\
  \int_0^T(\mathcal P_\sigma*\nu)(v)\dd v&=\Psi_0(T)+O_\sigma(1),
    \qquad \Psi_0(T):=\frac{T}{2\pi}\log\frac{T}{2\pi e}.\label{average}
\end{align}
Consequently, as $T\to\infty$ the translated rescaled measures
$\nu_T(E):=\nu(T+E)/\log T$ converge vaguely to $\dd u/(2\pi)$, with
unit-interval masses bounded by $C(1+\log(2+|u|))$ at $u\in\R$ uniformly
in $T\ge2$. In particular, $\nu(\{T\})=o(\log T)$.
\end{lemma}

\begin{proof}
Near $z=1$, pairing $\pm\lambda_j$ in $2z/(z^2+\lambda_j^2)$ and
expanding in $w=1-z^2$ yields $2z M(1-z^2)=\sum_j 2z/(z^2+\lambda_j^2)$.
Since $\sum_j x_j<\infty$, the series converges normally off its poles,
so by \eqref{euler} the identity continues throughout $\re z>\tfrac12$;
taking real parts on $z=\sigma+\ii T$ gives \eqref{poisson}.

Inserting \eqref{der} and Stirling's asymptotic for $\psi$ immediately
yields \eqref{localmass}. For \eqref{average}, the real parts of
$s^{-1}+(s-1)^{-1}$ are integrable at infinity, the remainder of
$\tfrac12\re\psi(s/2)$ after subtracting $\tfrac12\log(v/2)$ is
$O_\sigma(v^{-2})$, and
integrating each prime cosine $\cos(v\log k)$ gains $1/\log k$, leaving
the convergent majorant $\sum_{k\ge2}\Lambda(k)k^{-\sigma-1/2}/\log k$.

Setting $\sigma=1$ in \eqref{localmass} gives
$\nu([u,u+1])=O(\log(2+|u|))$, so $\nu_T([u,u+1])\le C(1+\log(2+|u|))$
uniformly for $T\ge2$. Thus $(\nu_T)_{T\ge2}$ is vaguely precompact with
uniformly negligible tails against $\mathcal P_\sigma$. Any subsequential
vague limit $\mu$ obeys $(\mathcal P_\sigma*\mu)(u)=1/(2\pi)$ for all
$u\in\R$ and $\sigma>\tfrac12$. Because $\sigma\mapsto(\mathcal P_\sigma*\mu)(u)$
is real analytic on $\sigma>0$ (by local complex continuation to
$\re\sigma>0$ via the quadratic tail bound), the identity extends to all
$\sigma>0$.

Fix $\varphi\in C_c(\R)$ and test $\mu$ against
$\mathcal P_\sigma*\varphi$ as $\sigma\downarrow 0$. Outside a
fixed larger compact set, $|\mathcal P_\sigma*\varphi(u)|\le C_\varphi(1+|u|)^{-2}$
uniformly for $0<\sigma\le1$, while on compact sets
$\mathcal P_\sigma*\varphi\to\varphi$ uniformly. Dominated convergence
against the unit-interval bound gives
$\int\varphi\dd\mu=(2\pi)^{-1}\int\varphi\dd u$, so $\mu=\dd u/(2\pi)$
uniquely. Hence the entire family $\nu_T$ converges vaguely to
$\dd u/(2\pi)$, and testing a narrow bump at $0$ gives
$\nu(\{T\})=o(\log T)$.
\end{proof}

\begin{proposition}[Eigenvalue asymptotics and compactness of $A-D$]\label{prop:compact}
In both branches of the program, $A=D+C$ on
$\operatorname{dom}A=\operatorname{dom}D=\{u\in\ell^2(\N_{\ge1}):\sum_{j\ge1}d_j^2|u_j|^2<\infty\}$
for a compact symmetric operator $C$. On the successful branch, the
eigenvalues $\lambda_j$ of $A$ satisfy $\lambda_j-d_j=o(1)$ as
$j\to\infty$.
\end{proposition}

\begin{proof}
The failed branch was already settled above, so assume all stages
succeed. Because a single Poisson kernel satisfies
$\mathcal P_\sigma(v)\sim\sigma/(\pi v^2)$, taking the combination
$2\mathcal P_1-\mathcal P_2$ cancels the $O(v^{-2})$ tail to $O(v^{-4})$,
making its cumulative error $L(u)=O((1+|u|)^{-3})$ integrable against
the $O(\log(2+|u|))$ unit-interval mass. Accordingly, we form the
second-order even probability density and its cumulative error kernel
\[
  \mathcal P(v)=2\mathcal P_1(v)-\mathcal P_2(v)
    =\frac{6}{\pi(1+v^2)(4+v^2)},\qquad
  L(u)=\one_{u>0}+\tfrac12\one_{u=0}-\int_{-\infty}^u \mathcal P(v)\dd v.
\]
Then $L$ is odd and decays like $O((1+|u|)^{-3})$. Subtracting the
smoothed count $\int_0^T(\mathcal P*\nu)(v)\dd v=\Psi_0(T)+O(1)$ (from
\eqref{average} at $\sigma=1,2$) from the sharp count on $[0,T]$ (with
half-weights at endpoints) gives $\int_\R(L(T-v)-L(-v))\dd\nu(v)$. The
$-L(-v)$ integral vanishes by symmetry of $\nu$ and oddness of $L$. By
Lemma~\ref{lem:translated}, the rescaled translated integral
$(\log T)^{-1}\int_\R L(T-v)\dd\nu(v)=\int_\R L(-u)\dd\nu_T(u)$ tends to
$(2\pi)^{-1}\int_\R L(-u)\dd u=0$ (its sole jump at $0$ carries zero
limiting mass and its $O((1+|u|)^{-3})$ tails are dominated by the
unit-interval bound). Hence both strict and weak spectral counts on
$(0,T]$ equal $\Psi_0(T)+o(\log T)$.

Setting $T=\lambda_j$ brackets the index $j$ between the strict and weak
counts (even with repetitions), so $\Psi_0(\lambda_j)=j+o(\log\lambda_j)$.
This first gives $\lambda_j\sim d_j\sim 2\pi j/\log j$; applying the
mean value theorem with $\Psi_0'(T)=(2\pi)^{-1}\log(T/(2\pi))$ then
yields $\lambda_j-d_j=o(1)$, and likewise $d_{j+k}-d_j=o(1)$ for every
fixed integer $k$.

Finally, let $x$ be any spectral value of $X$ in the support of $e_i$.
By \eqref{order}, the spectral subspace of $X$ strictly above $x$ lies
inside $\operatorname{span}\{e_1,\dots,e_{i+4}\}$ and does not contain
$e_i$, so its dimension is at most $i+3$. Similarly, the spectral
subspace $V_{\ge x}$ at or above $x$ contains
$e_1,\dots,e_{\max(0,i-5)}$ together with the nonzero orthogonal
projection of $e_i$ onto $V_{\ge x}$. Because this projection is
orthogonal to every $e_k$ with $k\le i-5$ (as $e_k\in V_{\ge x}$ and
$e_i\perp e_k$), the dimension of $V_{\ge x}$ is at least $\max(1,i-4)$. Because $g$ is strictly decreasing, the spectral
support of $e_i$ for $A$ lies inside $[\lambda_{\max(1,i-4)},\lambda_{i+4}]$.
Because $\lambda_{i+k}-d_i=(\lambda_{i+k}-d_{i+k})+(d_{i+k}-d_i)\to 0$
uniformly for $|k|\le 4$, we obtain $\norm{(A-D)e_i}\to 0$ as
$i\to\infty$.

Any bandwidth-four matrix whose column norms tend to zero extends to a
compact operator $C$: by Cauchy--Schwarz across the at most nine nonzero
entries per row, the operator norm on columns past $m$ is at most
$3\sup_{j>m}\norm{(A-D)e_j}\to 0$. Since finitely supported vectors are
a core for both $A$ (Proposition~\ref{ph:conf}(3)) and the bounded
perturbation $D+C$, we conclude that $A=D+C$ with
$\operatorname{dom}A=\operatorname{dom}D$.
\end{proof}

\section{Arithmetic wave trace and strict Weil positivity}\label{sec:wave}

In this section and the next we set the matrix construction aside and
consider any paired self-adjoint system
$H=\left(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\right)$ built from
a positive self-adjoint operator $A$ with bounded inverse and
trace-class $X=(\Id+A^2)^{-1}$. Section~\ref{subsec:weil} establishes
the paired resolvent identity (Lemma~\ref{tr:res}) and the contour
representation of the Weil distribution for all $C_c^2$ tests
(Lemma~\ref{tr:edge}). Section~\ref{subsec:wave-trace} proves the
arithmetic wave-trace formula (Theorem~\ref{tr:main}), Hilbert--Schmidt
factorization on the logarithmic domain, strict positivity of the Weil
form (Proposition~\ref{prop:strict}), and the away-from-zero pulse
formula (Lemma~\ref{lem:away} and Figure~\ref{ph:fig}).

\subsection{Paired resolvent identity and the Weil distribution}\label{subsec:weil}
Let $A$ be any positive self-adjoint operator with bounded inverse and
trace-class $X=(\Id+A^2)^{-1}$, and let
$H=\left(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\right)$ on
$\operatorname{dom}A\oplus\operatorname{dom}A$ (unitarily equivalent to
$A\oplus(-A)$). We write $\lambda_j>0$ for the eigenvalues of $A$,
counted with multiplicity; they exhaust $\sigma(A)$ by compactness of
$X$.

With $s=\tfrac12+z$ and $\psi=\Gamma'/\Gamma$, we define on
$\re z>\tfrac12$ the absolutely convergent Euler-region function
\begin{equation}\label{tr:D}
  \Dn(z)=\frac1s+\frac1{s-1}+\frac{\psi(s/2)-\log\pi}{2}
         -\sum_{n\ge2}\Lambda(n)n^{-s}
        =\frac{V'(z)}{V(z)},
\end{equation}
so that $M(w)=\Dn(\sqrt{1-w})/(2\sqrt{1-w})=\sum_{k\ge0}m_k w^k$ as in
\eqref{mdef}. We consider the moment condition
\begin{equation*}\tag{M}\label{tr:M}
  \Tr(X^{k+1})=m_k\qquad(k\ge0),
\end{equation*}
which holds for the limit matrix of Proposition~\ref{prop:limit}
whenever all finite stages succeed.

\begin{lemma}[Paired resolvent identity]\label{tr:res}
If \eqref{tr:M} holds, then throughout $\re z>\tfrac12$,
\begin{equation}\label{tr:R}
  \Dn(z)=\Tr\bigl(2zX(\Id-(1-z^2)X)^{-1}\bigr)
        =\sum_j\frac{2z}{z^2+\lambda_j^2}.
\end{equation}
\end{lemma}

\begin{proof}
Near $w=0$, the geometric series for $X(\Id-wX)^{-1}$ converges in trace
norm and has trace $M(w)$ by \eqref{tr:M}. Setting $w=1-z^2$ and
multiplying by $2z$ gives \eqref{tr:R} near $z=1$. Because
$\sum_j(1+\lambda_j^2)^{-1}=\Tr(X)<\infty$, the paired spectral series
converges normally on compact subsets of $\re z>\tfrac12$, and the
identity theorem extends \eqref{tr:R} to the entire half-plane.
\end{proof}

\begin{remark}
Pairing the opposite signs $\pm\lambda_j$ yields $O(\lambda_j^{-2})$
decay; the separate series of unpaired resolvents need not converge
absolutely.
\end{remark}

For any test function $\varphi\in C_c^2(\R)$ (possibly complex-valued
and asymmetric), we define its bilateral Laplace and Fourier transforms
and archimedean multiplier by
\[
  F_\varphi(z)=\int_\R \varphi(t)e^{-zt}\dd t,\qquad
  \widehat\varphi(y)=F_\varphi(\ii y),\qquad
  B_\infty(y)=\re\psi(\tfrac14+\ii y/2)-\log\pi.
\]
Following Weil \cite{weil}, we then define the distribution
\begin{align}
  \cW(\varphi)={}&\int_\R 2\cosh(t/2)\varphi(t)\dd t
    +\int_\R B_\infty(y)\widehat\varphi(y)\frac{\dd y}{2\pi}\notag\\
  &-\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}
    \bigl\{\varphi(\log n)+\varphi(-\log n)\bigr\}.\label{tr:W}
\end{align}
Because $\varphi\in C_c^2(\R)$ satisfies
$|\widehat\varphi(y)|\le(\normLone{\varphi}+\normLone{\varphi''})(1+y^2)^{-1}$
while $B_\infty(y)=O(\log(2+|y|))$, the integral converges absolutely
and the prime sum is finite. Our target wave-trace identity is
\begin{equation*}\tag{T}\label{tr:T}
  \cW(\varphi)=\Tr\bigl(\widehat\varphi(H)\bigr)
  \qquad(\varphi\in C_c^2(\R)).
\end{equation*}

\begin{lemma}[Contour representation of the Weil distribution]\label{tr:edge}
For every $\sigma>\tfrac12$ and every $\varphi\in C_c^2(\R)$,
\begin{equation}\label{eq:weil-contour}
  \cW(\varphi)=\int_{\re z=\sigma}
    \bigl\{F_\varphi(z)+F_\varphi(-z)\bigr\}\Dn(z)\frac{\dd z}{2\pi\ii},
\end{equation}
with the vertical line oriented upwards.
\end{lemma}

\begin{proof}
Integrating by parts twice shows that
$|F_\varphi(x+\ii y)|\le C_{\varphi,\sigma}(1+|y|)^{-2}$ uniformly on
$|x|\le\sigma$, so $F_\varphi(\pm(\sigma+\ii y))\in L^1(\R,\dd y)$. For
any $v\ge0$, Fourier inversion along $\re z=\sigma$ sends
$F_\varphi(z)e^{-zv}$ to $\varphi(-v)$ and $F_\varphi(-z)e^{-zv}$ to
$\varphi(v)$. Applying this termwise to the absolutely convergent Euler
sum $\sum_{n\ge2}\Lambda(n)n^{-1/2}e^{-z\log n}$ (with $v=\log n$) and
to the pole identity
\[
  \frac1s+\frac1{s-1}=\int_0^\infty 2\cosh(v/2)e^{-zv}\dd v
  \qquad(\re z>\tfrac12)
\]
justifies all Fubini exchanges by $\sigma>\tfrac12$ and the
$(1+|y|)^{-2}$ decay of $F_\varphi$.

The remaining factor $\tfrac12(\psi(s/2)-\log\pi)$ is holomorphic on
$0\le\re z\le\sigma$ and grows like $O(\log(2+|y|))$ by Stirling's
formula. Shifting its contour to $\re z=0$ drops the horizontal sides,
which are $O((1+|y|)^{-2}\log(2+|y|))\to 0$. Substituting $y\mapsto -y$
in the $F_\varphi(-\ii y)$ term averages the two conjugate digamma
values into their real part $B_\infty(y)$ (without assuming any symmetry
of $\varphi$), yielding the second integral in \eqref{tr:W}.
\end{proof}

\subsection{The wave-trace identity, strict positivity, and away-from-zero pulses}\label{subsec:wave-trace}

\begin{theorem}[Arithmetic wave-trace identity]\label{tr:main}
Condition \eqref{tr:M} implies \eqref{tr:T}, and every operator
$\widehat\varphi(H)$ ($\varphi\in C_c^2(\R)$) is trace class.
\end{theorem}

\begin{proof}
Suppose first that $\varphi\in C_c^\infty(\R)$, fix $\sigma>\tfrac12$,
and set $R_j(z)=2z/(z^2+\lambda_j^2)$. On $z=\sigma+\ii y$, we claim
$|R_j(z)|\le C_\sigma(1+|y|)^2/(1+\lambda_j^2)$: if $\lambda_j>2|z|$
then $|z^2+\lambda_j^2|\ge\tfrac34\lambda_j^2$, while otherwise the two
simple fractions give $|R_j(z)|\le 2/\sigma$ with
$1+\lambda_j^2=O_\sigma((1+|y|)^2)$. Since $F_\varphi$ decays rapidly on
vertical strips and $\sum_j(1+\lambda_j^2)^{-1}<\infty$,
Lemmas~\ref{tr:res} and~\ref{tr:edge} permit interchanging summation and
integration.

For each fixed $j$, reflection and oddness of $R_j$ give
\begin{align*}
  \int_{\re z=\sigma}\bigl\{F_\varphi(z)+F_\varphi(-z)\bigr\}
    R_j(z)\frac{\dd z}{2\pi\ii}
  &=\left(\int_{\re z=\sigma}-\int_{\re z=-\sigma}\right)
    F_\varphi(z)R_j(z)\frac{\dd z}{2\pi\ii}\\
  &=\widehat\varphi(\lambda_j)+\widehat\varphi(-\lambda_j),
\end{align*}
because the horizontal sides vanish for fixed $j$ and $R_j$ has simple
poles of residue~$1$ at $\pm\ii\lambda_j$ (no sequence of contour
heights separating eigenvalues is required). Summing over $j$ proves
\eqref{tr:T} for $\varphi\in C_c^\infty(\R)$.

For general $\varphi\in C_c^2(\R)$, two integrations by parts give
$\sup_y(1+y^2)|\widehat\varphi(y)|\le\normLone{\varphi}+\normLone{\varphi''}$,
so
\[
  \normtr{\widehat\varphi(H)}
  \le 2\Tr(X)\bigl(\normLone{\varphi}+\normLone{\varphi''}\bigr).
\]
Approximating $\varphi$ by smooth convolutions in $C^2$ on a common
compact support passes \eqref{tr:T} to all $\varphi\in C_c^2(\R)$:
$\widehat\varphi(H)$ converges in trace norm, the archimedean integral
converges by the same Fourier bound, and the remaining two terms of
\eqref{tr:W} converge uniformly on the finite relevant prime set.
\end{proof}

\begin{remark}
Theorem~\ref{tr:main} uses only the poles of the individual rational
functions $R_j$---neither a description of zeta zeros nor an infinite
product over them enters the proof.
\end{remark}

\step{Hilbert--Schmidt factorization on the logarithmic domain}
Writing $f^*(t)=\overline{f(-t)}$, we set $W(f,g)=\cW(f*g^*)$. Under
\eqref{tr:M}, Theorem~\ref{tr:main} and spectral calculus immediately
give
\begin{equation}\label{tr:HS}
  W(f,g)=\Tr\bigl(\mathcal T f\,(\mathcal T g)^*\bigr),\qquad
  \mathcal T f:=\widehat f(H),\qquad
  W(f,f)=\normhs{\mathcal T f}^2
\end{equation}
for $f,g\in C_c^\infty(\R)$, with translation $f(\cdot-u)$ acting by
left multiplication by $e^{-\ii uH}$. On an eigenspace of dimension $d$,
$\mathcal T f$ acts as scalar multiplication by $\widehat f(y)$, so its
squared Hilbert--Schmidt norm contributes $d|\widehat f(y)|^2$ (counting
all $d$ orthogonal directions directly).

To extend \eqref{tr:HS} to the natural logarithmic domain, fix a compact
interval $I\subset\R$ and consider $f,g\in L^2(\R)$ supported in $I$
with
\[
  \norm{f}_{\log}^2:=\int_\R\log(2+|y|)|\widehat f(y)|^2
    \frac{\dd y}{2\pi}<\infty
\]
(and similarly for $g$). Then $f*g^*$ is continuous on $I-I$, the
archimedean term of $W(f,g)$ is bounded by
$C\norm{f}_{\log}\norm{g}_{\log}$, and the remaining terms of
\eqref{tr:W} cost at most $C_I\normLtwo{f}\normLtwo{g}$ by
Cauchy--Schwarz. Convolving $f$ and $g$ with a smooth compactly supported
approximate identity (uniformly bounded in $L^1$) produces smooth
approximants converging in
$\norm{\cdot}_{\log}$ by dominated convergence on the Fourier side and
in $L^1$ on a common enlargement of $I$ (giving uniform convergence of
Fourier transforms), so \eqref{tr:HS} extends by Hilbert--Schmidt
completeness to the entire logarithmic domain.

\begin{proposition}[Strict positivity of the Weil form]\label{prop:strict}
Under \eqref{tr:M}, $W(f,f)>0$ for every nonzero compactly supported $f$
in the logarithmic domain.
\end{proposition}

\begin{proof}
Let $\nu=\sum_j(\delta_{\lambda_j}+\delta_{-\lambda_j})$. By
Lemma~\ref{tr:res}, the hypotheses of Lemma~\ref{lem:translated} hold,
so $\nu(T+\dd u)/\log T\to\dd u/(2\pi)$ vaguely as $T\to\infty$.
Consequently, every interval of any fixed positive length sufficiently
far to the right contains a spectral point (otherwise translating by its
left endpoint would yield a subsequential vague limit vanishing in its
interior). Covering $[0,T]$ by disjoint intervals of arbitrarily small
fixed length shows that the number of \emph{distinct} eigenvalues
$\lambda_j\le T$ divided by $T$ tends to $\infty$.

If $W(f,f)=0$, then $\normhs{\widehat f(H)}=0$ by \eqref{tr:HS}, so the
entire function of exponential type $\widehat f$ vanishes at every
distinct $\lambda_j$. Unless $\widehat f\equiv 0$, Jensen's formula
about any nonzero value (comparing disks of radii $T$ and $2T$) allows
at most $O_f(T)$ zeros of modulus $\le T$, a contradiction. Fourier
uniqueness gives $f=0$.
\end{proof}

\begin{lemma}[Away-from-zero pulse formula]\label{lem:away}
Let
\begin{equation}\label{tr:B}
  B(t)=2\cosh(t/2)-\frac{e^{-t/2}}{1-e^{-2t}}\qquad(t>0).
\end{equation}
Then for every $\varphi\in C_c^2(\R)$ supported in $(0,\infty)$,
unconditionally (without assuming \eqref{tr:M}),
\begin{equation}\label{tr:away}
  \cW(\varphi)=\int_0^\infty \varphi(t)B(t)\dd t
    -\sum_{p,\ k\ge1}\frac{\log p}{p^{k/2}}\varphi(k\log p).
\end{equation}
\end{lemma}

\begin{proof}
In the digamma partial-fraction expansion
$\psi(v)=-\Eul+\sum_{m\ge0}\bigl((m+1)^{-1}-(m+v)^{-1}\bigr)$ at
$v=\tfrac14+\ii y/2$, splitting at $m=1+|y|$ bounds the partial sums
uniformly by $O(\log(2+|y|))$, so dominated convergence applies inside
the archimedean integral of \eqref{tr:W}. Constants multiply
$\varphi(0)=0$. For each $m\ge0$,
$\re(m+\tfrac14+\ii y/2)^{-1}$ is the Fourier transform of
$e^{-(2m+1/2)|t|}$, so Fourier inversion against $\widehat\varphi$ gives
$-\int_0^\infty\varphi(t)e^{-(2m+1/2)t}\dd t$. Summing the geometric
series over $m\ge0$ on $\operatorname{supp}\varphi\subset(0,\infty)$
yields $-e^{-t/2}/(1-e^{-2t})$ in \eqref{tr:B}.
\end{proof}

\begin{remark}
Lemma~\ref{lem:away} excludes the $t=0$ singularity via support and
cannot be integrated directly across $t=0$. For the narrow centered
pulse $h_0(t)=(1-(t/0.08)^2)_+^3$ and shifted test $h_u(t)=h_0(t-u)$,
Figure~\ref{ph:fig} plots the arithmetic response $\cW(h_u)$ against its
smooth background: at $u=\log4=2\log2$ the only prime power in support
is $2^2$, producing a sharp dip of $-(\log2)/2$, while at $u=\log6$ no
prime power lies in support. (A negative response at a single pulse is
compatible with positivity of $W$, which tests autocorrelations $f*f^*$.)
\end{remark}

\begin{figure}[htbp]
\centering
{\small
\textcolor{figblue}{\rule[.27em]{20pt}{1.6pt}\quad Arithmetic response}\hspace{8mm}
\textcolor{figamber}{\rule[.27em]{5pt}{1.3pt}\,\rule[.27em]{5pt}{1.3pt}\,\rule[.27em]{5pt}{1.3pt}\quad Smooth background}}\par\smallskip
\resizebox{.92\linewidth}{!}{%
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\draw[grayblue!21](0.000,59.000)--(388.000,59.000);\node[left,text=grayblue] at (0.000,59.000) {$-0.4$};
\draw[grayblue!21](0.000,106.200)--(388.000,106.200);\node[left,text=grayblue] at (0.000,106.200) {$-0.2$};
\draw[ink!50](0.000,153.400)--(388.000,153.400);\node[left,text=grayblue] at (0.000,153.400) {$0$};
\draw[grayblue!21](0.000,200.600)--(388.000,200.600);\node[left,text=grayblue] at (0.000,200.600) {$0.2$};
\node[rotate=90,text=ink] at (-34.000,129.800) {$\cW(h_u)$};
\node[below,text=grayblue] at (16.394,-1.180) {$0.5$};
\node[below,text=grayblue] at (71.042,-1.180) {$0.7$};
\node[below,text=grayblue] at (125.690,-1.180) {$0.9$};
\node[below,text=grayblue] at (180.338,-1.180) {$1.1$};
\node[below,text=grayblue] at (234.986,-1.180) {$1.3$};
\node[below,text=grayblue] at (289.634,-1.180) {$1.5$};
\node[below,text=grayblue] at (344.282,-1.180) {$1.7$};
\draw[densely dotted,grayblue!50] (69.170,58.058)--(69.170,173.728);
\path[fill=teal!8] (47.311,171.557)--(47.836,171.601)--(47.935,171.603)--(48.560,171.532)--(49.184,171.246)--(49.607,170.889)--(49.809,170.665)--(50.433,169.729)--(51.058,168.391)--(51.379,167.537)--(51.682,166.623)--(52.307,164.406)--(52.932,161.737)--(53.151,160.694)--(53.556,158.621)--(54.181,155.076)--(54.805,151.125)--(54.922,150.342)--(55.430,146.802)--(56.054,142.144)--(56.679,137.197)--(56.694,137.073)--(57.303,132.008)--(57.928,126.629)--(58.466,121.888)--(58.552,121.117)--(59.177,115.526)--(59.802,109.915)--(60.237,106.018)--(60.426,104.341)--(61.051,98.863)--(61.675,93.535)--(62.009,90.767)--(62.300,88.413)--(62.924,83.549)--(63.549,78.992)--(63.781,77.387)--(64.173,74.789)--(64.798,70.982)--(65.423,67.610)--(65.553,66.965)--(66.047,64.706)--(66.672,62.299)--(67.296,60.415)--(67.324,60.343)--(67.921,59.072)--(68.545,58.283)--(69.096,58.055)--(69.170,58.058)--(69.794,58.398)--(70.419,59.302)--(70.868,60.294)--(71.043,60.760)--(71.668,62.760)--(72.293,65.281)--(72.639,66.897)--(72.917,68.300)--(73.542,71.788)--(74.166,75.710)--(74.411,77.358)--(74.791,80.028)--(75.415,84.700)--(76.040,89.680)--(76.183,90.857)--(76.664,94.917)--(77.289,100.360)--(77.913,105.955)--(77.954,106.325)--(78.538,111.644)--(79.163,117.371)--(79.726,122.522)--(79.787,123.077)--(80.412,128.706)--(81.036,134.200)--(81.498,138.142)--(81.661,139.505)--(82.285,144.569)--(82.910,149.343)--(83.269,151.943)--(83.534,153.783)--(84.159,157.850)--(84.783,161.512)--(85.041,162.899)--(85.408,164.745)--(86.033,167.531)--(86.657,169.865)--(86.813,170.376)--(87.282,171.751)--(87.906,173.206)--(88.531,174.260)--(88.584,174.333)--(89.155,174.958)--(89.780,175.363)--(90.356,175.543)--(90.404,175.552)--(91.029,175.624)--(91.029,175.624)--(90.404,175.572)--(90.356,175.568)--(89.780,175.521)--(89.155,175.469)--(88.584,175.422)--(88.531,175.418)--(87.906,175.366)--(87.282,175.314)--(86.813,175.274)--(86.657,175.261)--(86.033,175.209)--(85.408,175.156)--(85.041,175.126)--(84.783,175.104)--(84.159,175.051)--(83.534,174.998)--(83.269,174.975)--(82.910,174.945)--(82.285,174.891)--(81.661,174.838)--(81.498,174.824)--(81.036,174.784)--(80.412,174.730)--(79.787,174.676)--(79.726,174.671)--(79.163,174.622)--(78.538,174.568)--(77.954,174.517)--(77.913,174.513)--(77.289,174.458)--(76.664,174.403)--(76.183,174.361)--(76.040,174.348)--(75.415,174.293)--(74.791,174.237)--(74.411,174.203)--(74.166,174.182)--(73.542,174.126)--(72.917,174.069)--(72.639,174.044)--(72.293,174.013)--(71.668,173.957)--(71.043,173.900)--(70.868,173.884)--(70.419,173.843)--(69.794,173.786)--(69.170,173.728)--(69.096,173.721)--(68.545,173.671)--(67.921,173.613)--(67.324,173.557)--(67.296,173.555)--(66.672,173.496)--(66.047,173.438)--(65.553,173.391)--(65.423,173.379)--(64.798,173.320)--(64.173,173.261)--(63.781,173.223)--(63.549,173.201)--(62.924,173.141)--(62.300,173.081)--(62.009,173.053)--(61.675,173.021)--(61.051,172.960)--(60.426,172.900)--(60.237,172.881)--(59.802,172.839)--(59.177,172.777)--(58.552,172.716)--(58.466,172.707)--(57.928,172.654)--(57.303,172.592)--(56.694,172.531)--(56.679,172.529)--(56.054,172.467)--(55.430,172.404)--(54.922,172.352)--(54.805,172.340)--(54.181,172.277)--(53.556,172.213)--(53.151,172.171)--(52.932,172.149)--(52.307,172.084)--(51.682,172.019)--(51.379,171.988)--(51.058,171.954)--(50.433,171.889)--(49.809,171.823)--(49.607,171.802)--(49.184,171.757)--(48.560,171.691)--(47.935,171.624)--(47.836,171.613)--(47.311,171.557)--cycle;
\draw[densely dotted,grayblue!50] (179.959,32.360)--(179.959,182.051);
\path[fill=teal!8] (158.100,180.568)--(158.724,180.584)--(159.349,180.449)--(159.452,180.403)--(159.973,180.035)--(160.598,179.241)--(161.222,177.987)--(161.224,177.984)--(161.847,176.214)--(162.472,173.883)--(162.995,171.482)--(163.096,170.973)--(163.721,167.478)--(164.345,163.406)--(164.767,160.338)--(164.970,158.778)--(165.594,153.625)--(166.219,147.991)--(166.539,144.933)--(166.843,141.924)--(167.468,135.483)--(168.092,128.729)--(168.311,126.310)--(168.717,121.731)--(169.342,114.559)--(169.966,107.287)--(170.082,105.930)--(170.591,99.989)--(171.215,92.739)--(171.840,85.612)--(171.854,85.453)--(172.464,78.682)--(173.089,72.017)--(173.626,66.555)--(173.713,65.687)--(174.338,59.755)--(174.962,54.281)--(175.397,50.770)--(175.587,49.320)--(176.212,44.921)--(176.836,41.129)--(177.169,39.369)--(177.461,37.981)--(178.085,35.509)--(178.710,33.738)--(178.941,33.264)--(179.334,32.685)--(179.959,32.360)--(180.583,32.769)--(180.712,32.944)--(181.208,33.906)--(181.832,35.762)--(182.457,38.318)--(182.484,38.443)--(183.082,41.549)--(183.706,45.426)--(184.256,49.340)--(184.331,49.908)--(184.955,54.954)--(185.580,60.512)--(186.027,64.781)--(186.204,66.528)--(186.829,72.942)--(187.453,79.691)--(187.799,83.545)--(188.078,86.705)--(188.703,93.916)--(189.327,101.250)--(189.571,104.129)--(189.952,108.633)--(190.576,115.989)--(191.201,123.245)--(191.342,124.871)--(191.825,130.327)--(192.450,137.165)--(193.074,143.691)--(193.114,144.095)--(193.699,149.842)--(194.323,155.561)--(194.886,160.299)--(194.948,160.797)--(195.573,165.510)--(196.197,169.666)--(196.658,172.362)--(196.822,173.246)--(197.446,176.240)--(198.071,178.655)--(198.429,179.787)--(198.695,180.513)--(199.320,181.851)--(199.944,182.730)--(200.201,182.976)--(200.569,183.228)--(201.193,183.448)--(201.818,183.517)--(201.818,183.517)--(201.193,183.475)--(200.569,183.433)--(200.201,183.409)--(199.944,183.392)--(199.320,183.350)--(198.695,183.308)--(198.429,183.290)--(198.071,183.266)--(197.446,183.224)--(196.822,183.183)--(196.658,183.172)--(196.197,183.141)--(195.573,183.099)--(194.948,183.057)--(194.886,183.053)--(194.323,183.015)--(193.699,182.973)--(193.114,182.934)--(193.074,182.932)--(192.450,182.890)--(191.825,182.848)--(191.342,182.816)--(191.201,182.806)--(190.576,182.764)--(189.952,182.722)--(189.571,182.697)--(189.327,182.681)--(188.703,182.639)--(188.078,182.597)--(187.799,182.578)--(187.453,182.555)--(186.829,182.513)--(186.204,182.471)--(186.027,182.459)--(185.580,182.429)--(184.955,182.387)--(184.331,182.345)--(184.256,182.340)--(183.706,182.303)--(183.082,182.261)--(182.484,182.221)--(182.457,182.219)--(181.832,182.177)--(181.208,182.135)--(180.712,182.102)--(180.583,182.093)--(179.959,182.051)--(179.334,182.009)--(178.941,181.983)--(178.710,181.967)--(178.085,181.925)--(177.461,181.883)--(177.169,181.864)--(176.836,181.841)--(176.212,181.799)--(175.587,181.757)--(175.397,181.744)--(174.962,181.715)--(174.338,181.673)--(173.713,181.630)--(173.626,181.624)--(173.089,181.588)--(172.464,181.546)--(171.854,181.505)--(171.840,181.504)--(171.215,181.461)--(170.591,181.419)--(170.082,181.385)--(169.966,181.377)--(169.342,181.335)--(168.717,181.292)--(168.311,181.265)--(168.092,181.250)--(167.468,181.207)--(166.843,181.165)--(166.539,181.144)--(166.219,181.123)--(165.594,181.080)--(164.970,181.038)--(164.767,181.024)--(164.345,180.995)--(163.721,180.953)--(163.096,180.910)--(162.995,180.903)--(162.472,180.867)--(161.847,180.825)--(161.224,180.782)--(161.222,180.782)--(160.598,180.739)--(159.973,180.697)--(159.452,180.661)--(159.349,180.654)--(158.724,180.611)--(158.100,180.568)--cycle;
\draw[densely dotted,grayblue!50] (258.565,105.558)--(258.565,187.350);
\path[fill=teal!8] (236.706,185.860)--(237.330,185.887)--(237.406,185.887)--(237.955,185.832)--(238.579,185.625)--(239.178,185.232)--(239.204,185.210)--(239.829,184.544)--(240.453,183.594)--(240.950,182.622)--(241.078,182.340)--(241.702,180.769)--(242.327,178.878)--(242.721,177.520)--(242.951,176.672)--(243.576,174.163)--(244.200,171.367)--(244.493,169.964)--(244.825,168.307)--(245.449,165.012)--(246.074,161.511)--(246.265,160.406)--(246.699,157.841)--(247.323,154.036)--(247.948,150.137)--(248.037,149.577)--(248.572,146.183)--(249.197,142.214)--(249.808,138.355)--(249.821,138.273)--(250.446,134.398)--(251.070,130.631)--(251.580,127.663)--(251.695,127.009)--(252.319,123.570)--(252.944,120.348)--(253.352,118.379)--(253.569,117.377)--(254.193,114.686)--(254.818,112.302)--(255.123,111.255)--(255.442,110.250)--(256.067,108.550)--(256.691,107.219)--(256.895,106.867)--(257.316,106.271)--(257.940,105.715)--(258.565,105.558)--(258.667,105.571)--(259.189,105.801)--(259.814,106.443)--(260.438,107.476)--(260.439,107.477)--(261.063,108.893)--(261.688,110.679)--(262.210,112.444)--(262.312,112.817)--(262.937,115.287)--(263.561,118.064)--(263.982,120.093)--(264.186,121.121)--(264.810,124.429)--(265.435,127.954)--(265.753,129.824)--(266.060,131.661)--(266.684,135.515)--(267.309,139.475)--(267.525,140.866)--(267.933,143.503)--(268.558,147.557)--(269.182,151.597)--(269.297,152.333)--(269.807,155.582)--(270.431,159.473)--(271.056,163.229)--(271.068,163.303)--(271.680,166.816)--(272.305,170.197)--(272.840,172.908)--(272.930,173.342)--(273.554,176.224)--(274.179,178.820)--(274.612,180.443)--(274.803,181.112)--(275.428,183.089)--(276.052,184.746)--(276.384,185.495)--(276.677,186.086)--(277.301,187.122)--(277.926,187.874)--(278.155,188.085)--(278.550,188.375)--(279.175,188.668)--(279.800,188.809)--(279.927,188.826)--(280.424,188.868)--(280.424,188.868)--(279.927,188.833)--(279.800,188.824)--(279.175,188.780)--(278.550,188.736)--(278.155,188.709)--(277.926,188.693)--(277.301,188.649)--(276.677,188.605)--(276.384,188.585)--(276.052,188.562)--(275.428,188.518)--(274.803,188.474)--(274.612,188.461)--(274.179,188.431)--(273.554,188.387)--(272.930,188.344)--(272.840,188.337)--(272.305,188.300)--(271.680,188.257)--(271.068,188.214)--(271.056,188.213)--(270.431,188.170)--(269.807,188.126)--(269.297,188.091)--(269.182,188.083)--(268.558,188.040)--(267.933,187.996)--(267.525,187.968)--(267.309,187.953)--(266.684,187.910)--(266.060,187.867)--(265.753,187.845)--(265.435,187.823)--(264.810,187.780)--(264.186,187.737)--(263.982,187.723)--(263.561,187.694)--(262.937,187.651)--(262.312,187.608)--(262.210,187.601)--(261.688,187.565)--(261.063,187.522)--(260.439,187.479)--(260.438,187.479)--(259.814,187.436)--(259.189,187.393)--(258.667,187.357)--(258.565,187.350)--(257.940,187.307)--(257.316,187.264)--(256.895,187.235)--(256.691,187.221)--(256.067,187.178)--(255.442,187.135)--(255.123,187.113)--(254.818,187.092)--(254.193,187.050)--(253.569,187.007)--(253.352,186.992)--(252.944,186.964)--(252.319,186.921)--(251.695,186.879)--(251.580,186.871)--(251.070,186.836)--(250.446,186.793)--(249.821,186.751)--(249.808,186.750)--(249.197,186.708)--(248.572,186.666)--(248.037,186.629)--(247.948,186.623)--(247.323,186.580)--(246.699,186.538)--(246.265,186.508)--(246.074,186.495)--(245.449,186.453)--(244.825,186.410)--(244.493,186.388)--(244.200,186.368)--(243.576,186.326)--(242.951,186.283)--(242.721,186.267)--(242.327,186.241)--(241.702,186.198)--(241.078,186.156)--(240.950,186.147)--(240.453,186.114)--(239.829,186.071)--(239.204,186.029)--(239.178,186.027)--(238.579,185.987)--(237.955,185.944)--(237.406,185.907)--(237.330,185.902)--(236.706,185.860)--cycle;
\draw[densely dotted,grayblue!50] (319.537,21.815)--(319.537,191.679);
\path[fill=teal!8] (297.677,190.091)--(298.302,190.106)--(298.926,189.949)--(299.416,189.611)--(299.551,189.475)--(300.176,188.571)--(300.800,187.144)--(301.187,185.967)--(301.425,185.128)--(302.049,182.480)--(302.674,179.175)--(302.959,177.445)--(303.298,175.205)--(303.923,170.581)--(304.547,165.326)--(304.731,163.670)--(305.172,159.476)--(305.797,153.080)--(306.421,146.192)--(306.502,145.264)--(307.046,138.880)--(307.670,131.213)--(308.274,123.537)--(308.295,123.270)--(308.919,115.128)--(309.544,106.873)--(310.046,100.215)--(310.168,98.589)--(310.793,90.360)--(311.417,82.270)--(311.817,77.202)--(312.042,74.403)--(312.667,66.839)--(313.291,59.653)--(313.589,56.380)--(313.916,52.919)--(314.540,46.705)--(315.165,41.073)--(315.361,39.435)--(315.789,36.080)--(316.414,31.775)--(317.038,28.201)--(317.132,27.728)--(317.663,25.394)--(318.287,23.382)--(318.904,22.195)--(318.912,22.185)--(319.537,21.815)--(320.161,22.277)--(320.676,23.280)--(320.786,23.566)--(321.410,25.670)--(322.035,28.569)--(322.447,30.908)--(322.659,32.235)--(323.284,36.632)--(323.908,41.718)--(324.219,44.490)--(324.533,47.442)--(325.157,53.748)--(325.782,60.573)--(325.991,62.960)--(326.407,67.851)--(327.031,75.508)--(327.656,83.467)--(327.763,84.854)--(328.280,91.648)--(328.905,99.970)--(329.529,108.346)--(329.534,108.412)--(330.154,116.693)--(330.778,124.927)--(331.306,131.730)--(331.403,132.963)--(332.028,140.721)--(332.652,148.126)--(333.078,152.932)--(333.277,155.105)--(333.901,161.594)--(334.526,167.536)--(334.849,170.383)--(335.150,172.883)--(335.775,177.599)--(336.399,181.661)--(336.621,182.943)--(337.024,185.058)--(337.648,187.799)--(338.273,189.906)--(338.393,190.241)--(338.898,191.425)--(339.522,192.422)--(340.147,192.988)--(340.164,192.998)--(340.771,193.237)--(341.396,193.315)--(341.396,193.315)--(340.771,193.267)--(340.164,193.221)--(340.147,193.220)--(339.522,193.173)--(338.898,193.125)--(338.393,193.087)--(338.273,193.078)--(337.648,193.031)--(337.024,192.984)--(336.621,192.953)--(336.399,192.937)--(335.775,192.889)--(335.150,192.842)--(334.849,192.820)--(334.526,192.795)--(333.901,192.748)--(333.277,192.701)--(333.078,192.687)--(332.652,192.655)--(332.028,192.608)--(331.403,192.561)--(331.306,192.554)--(330.778,192.514)--(330.154,192.467)--(329.534,192.421)--(329.529,192.421)--(328.905,192.374)--(328.280,192.328)--(327.763,192.289)--(327.656,192.281)--(327.031,192.234)--(326.407,192.188)--(325.991,192.157)--(325.782,192.142)--(325.157,192.095)--(324.533,192.049)--(324.219,192.026)--(323.908,192.002)--(323.284,191.956)--(322.659,191.910)--(322.447,191.894)--(322.035,191.864)--(321.410,191.818)--(320.786,191.771)--(320.676,191.763)--(320.161,191.725)--(319.537,191.679)--(318.912,191.633)--(318.904,191.633)--(318.287,191.587)--(317.663,191.541)--(317.132,191.502)--(317.038,191.496)--(316.414,191.450)--(315.789,191.404)--(315.361,191.373)--(315.165,191.358)--(314.540,191.312)--(313.916,191.267)--(313.589,191.243)--(313.291,191.221)--(312.667,191.175)--(312.042,191.130)--(311.817,191.113)--(311.417,191.084)--(310.793,191.039)--(310.168,190.993)--(310.046,190.984)--(309.544,190.948)--(308.919,190.903)--(308.295,190.857)--(308.274,190.856)--(307.670,190.812)--(307.046,190.767)--(306.502,190.727)--(306.421,190.721)--(305.797,190.676)--(305.172,190.631)--(304.731,190.599)--(304.547,190.586)--(303.923,190.541)--(303.298,190.496)--(302.959,190.471)--(302.674,190.451)--(302.049,190.406)--(301.425,190.361)--(301.187,190.343)--(300.800,190.316)--(300.176,190.271)--(299.551,190.226)--(299.416,190.216)--(298.926,190.181)--(298.302,190.136)--(297.677,190.091)--cycle;
\draw[densely dotted,grayblue!50] (369.354,195.484)--(369.354,195.484);
\draw[teal,line width=1.8pt,line join=round] (0.000,165.022)--(1.772,165.340)--(3.543,165.650)--(5.315,165.953)--(7.087,166.249)--(8.858,166.537)--(10.630,166.819)--(12.402,167.095)--(14.174,167.365)--(15.945,167.629)--(17.717,167.887)--(19.489,168.140)--(21.260,168.388)--(23.032,168.631)--(24.804,168.869)--(26.575,169.103)--(28.347,169.332)--(30.119,169.558)--(31.890,169.779)--(33.662,169.996)--(35.434,170.210)--(37.205,170.420)--(38.977,170.627)--(40.749,170.830)--(42.521,171.031)--(44.292,171.228)--(46.064,171.422)--(47.311,171.557)--(47.836,171.601)--(47.935,171.603)--(48.560,171.532)--(49.184,171.246)--(49.607,170.889)--(49.809,170.665)--(50.433,169.729)--(51.058,168.391)--(51.379,167.537)--(51.682,166.623)--(52.307,164.406)--(52.932,161.737)--(53.151,160.694)--(53.556,158.621)--(54.181,155.076)--(54.805,151.125)--(54.922,150.342)--(55.430,146.802)--(56.054,142.144)--(56.679,137.197)--(56.694,137.073)--(57.303,132.008)--(57.928,126.629)--(58.466,121.888)--(58.552,121.117)--(59.177,115.526)--(59.802,109.915)--(60.237,106.018)--(60.426,104.341)--(61.051,98.863)--(61.675,93.535)--(62.009,90.767)--(62.300,88.413)--(62.924,83.549)--(63.549,78.992)--(63.781,77.387)--(64.173,74.789)--(64.798,70.982)--(65.423,67.610)--(65.553,66.965)--(66.047,64.706)--(66.672,62.299)--(67.296,60.415)--(67.324,60.343)--(67.921,59.072)--(68.545,58.283)--(69.096,58.055)--(69.170,58.058)--(69.794,58.398)--(70.419,59.302)--(70.868,60.294)--(71.043,60.760)--(71.668,62.760)--(72.293,65.281)--(72.639,66.897)--(72.917,68.300)--(73.542,71.788)--(74.166,75.710)--(74.411,77.358)--(74.791,80.028)--(75.415,84.700)--(76.040,89.680)--(76.183,90.857)--(76.664,94.917)--(77.289,100.360)--(77.913,105.955)--(77.954,106.325)--(78.538,111.644)--(79.163,117.371)--(79.726,122.522)--(79.787,123.077)--(80.412,128.706)--(81.036,134.200)--(81.498,138.142)--(81.661,139.505)--(82.285,144.569)--(82.910,149.343)--(83.269,151.943)--(83.534,153.783)--(84.159,157.850)--(84.783,161.512)--(85.041,162.899)--(85.408,164.745)--(86.033,167.531)--(86.657,169.865)--(86.813,170.376)--(87.282,171.751)--(87.906,173.206)--(88.531,174.260)--(88.584,174.333)--(89.155,174.958)--(89.780,175.363)--(90.356,175.543)--(90.404,175.552)--(91.029,175.624)--(92.128,175.714)--(93.900,175.858)--(95.671,176.000)--(97.443,176.142)--(99.215,176.283)--(100.986,176.423)--(102.758,176.562)--(104.530,176.700)--(106.301,176.837)--(108.073,176.973)--(109.845,177.109)--(111.616,177.243)--(113.388,177.377)--(115.160,177.510)--(116.932,177.643)--(118.703,177.774)--(120.475,177.905)--(122.247,178.036)--(124.018,178.165)--(125.790,178.295)--(127.562,178.423)--(129.333,178.551)--(131.105,178.679)--(132.877,178.806)--(134.648,178.932)--(136.420,179.058)--(138.192,179.184)--(139.963,179.309)--(141.735,179.433)--(143.507,179.558)--(145.279,179.682)--(147.050,179.805)--(148.822,179.928)--(150.594,180.051)--(152.365,180.174)--(154.137,180.296)--(155.909,180.418)--(157.680,180.540)--(158.100,180.568)--(158.724,180.584)--(159.349,180.449)--(159.452,180.403)--(159.973,180.035)--(160.598,179.241)--(161.222,177.987)--(161.224,177.984)--(161.847,176.214)--(162.472,173.883)--(162.995,171.482)--(163.096,170.973)--(163.721,167.478)--(164.345,163.406)--(164.767,160.338)--(164.970,158.778)--(165.594,153.625)--(166.219,147.991)--(166.539,144.933)--(166.843,141.924)--(167.468,135.483)--(168.092,128.729)--(168.311,126.310)--(168.717,121.731)--(169.342,114.559)--(169.966,107.287)--(170.082,105.930)--(170.591,99.989)--(171.215,92.739)--(171.840,85.612)--(171.854,85.453)--(172.464,78.682)--(173.089,72.017)--(173.626,66.555)--(173.713,65.687)--(174.338,59.755)--(174.962,54.281)--(175.397,50.770)--(175.587,49.320)--(176.212,44.921)--(176.836,41.129)--(177.169,39.369)--(177.461,37.981)--(178.085,35.509)--(178.710,33.738)--(178.941,33.264)--(179.334,32.685)--(179.959,32.360)--(180.583,32.769)--(180.712,32.944)--(181.208,33.906)--(181.832,35.762)--(182.457,38.318)--(182.484,38.443)--(183.082,41.549)--(183.706,45.426)--(184.256,49.340)--(184.331,49.908)--(184.955,54.954)--(185.580,60.512)--(186.027,64.781)--(186.204,66.528)--(186.829,72.942)--(187.453,79.691)--(187.799,83.545)--(188.078,86.705)--(188.703,93.916)--(189.327,101.250)--(189.571,104.129)--(189.952,108.633)--(190.576,115.989)--(191.201,123.245)--(191.342,124.871)--(191.825,130.327)--(192.450,137.165)--(193.074,143.691)--(193.114,144.095)--(193.699,149.842)--(194.323,155.561)--(194.886,160.299)--(194.948,160.797)--(195.573,165.510)--(196.197,169.666)--(196.658,172.362)--(196.822,173.246)--(197.446,176.240)--(198.071,178.655)--(198.429,179.787)--(198.695,180.513)--(199.320,181.851)--(199.944,182.730)--(200.201,182.976)--(200.569,183.228)--(201.193,183.448)--(201.818,183.517)--(201.973,183.527)--(203.744,183.646)--(205.516,183.764)--(207.288,183.883)--(209.059,184.001)--(210.831,184.120)--(212.603,184.239)--(214.374,184.357)--(216.146,184.476)--(217.918,184.595)--(219.689,184.714)--(221.461,184.833)--(223.233,184.952)--(225.005,185.071)--(226.776,185.190)--(228.548,185.309)--(230.320,185.429)--(232.091,185.548)--(233.863,185.668)--(235.635,185.787)--(236.706,185.860)--(237.330,185.887)--(237.406,185.887)--(237.955,185.832)--(238.579,185.625)--(239.178,185.232)--(239.204,185.210)--(239.829,184.544)--(240.453,183.594)--(240.950,182.622)--(241.078,182.340)--(241.702,180.769)--(242.327,178.878)--(242.721,177.520)--(242.951,176.672)--(243.576,174.163)--(244.200,171.367)--(244.493,169.964)--(244.825,168.307)--(245.449,165.012)--(246.074,161.511)--(246.265,160.406)--(246.699,157.841)--(247.323,154.036)--(247.948,150.137)--(248.037,149.577)--(248.572,146.183)--(249.197,142.214)--(249.808,138.355)--(249.821,138.273)--(250.446,134.398)--(251.070,130.631)--(251.580,127.663)--(251.695,127.009)--(252.319,123.570)--(252.944,120.348)--(253.352,118.379)--(253.569,117.377)--(254.193,114.686)--(254.818,112.302)--(255.123,111.255)--(255.442,110.250)--(256.067,108.550)--(256.691,107.219)--(256.895,106.867)--(257.316,106.271)--(257.940,105.715)--(258.565,105.558)--(258.667,105.571)--(259.189,105.801)--(259.814,106.443)--(260.438,107.476)--(260.439,107.477)--(261.063,108.893)--(261.688,110.679)--(262.210,112.444)--(262.312,112.817)--(262.937,115.287)--(263.561,118.064)--(263.982,120.093)--(264.186,121.121)--(264.810,124.429)--(265.435,127.954)--(265.753,129.824)--(266.060,131.661)--(266.684,135.515)--(267.309,139.475)--(267.525,140.866)--(267.933,143.503)--(268.558,147.557)--(269.182,151.597)--(269.297,152.333)--(269.807,155.582)--(270.431,159.473)--(271.056,163.229)--(271.068,163.303)--(271.680,166.816)--(272.305,170.197)--(272.840,172.908)--(272.930,173.342)--(273.554,176.224)--(274.179,178.820)--(274.612,180.443)--(274.803,181.112)--(275.428,183.089)--(276.052,184.746)--(276.384,185.495)--(276.677,186.086)--(277.301,187.122)--(277.926,187.874)--(278.155,188.085)--(278.550,188.375)--(279.175,188.668)--(279.800,188.809)--(279.927,188.826)--(280.424,188.868)--(281.699,188.957)--(283.470,189.082)--(285.242,189.207)--(287.014,189.332)--(288.785,189.458)--(290.557,189.584)--(292.329,189.710)--(294.100,189.836)--(295.872,189.962)--(297.644,190.089)--(297.677,190.091)--(298.302,190.106)--(298.926,189.949)--(299.416,189.611)--(299.551,189.475)--(300.176,188.571)--(300.800,187.144)--(301.187,185.967)--(301.425,185.128)--(302.049,182.480)--(302.674,179.175)--(302.959,177.445)--(303.298,175.205)--(303.923,170.581)--(304.547,165.326)--(304.731,163.670)--(305.172,159.476)--(305.797,153.080)--(306.421,146.192)--(306.502,145.264)--(307.046,138.880)--(307.670,131.213)--(308.274,123.537)--(308.295,123.270)--(308.919,115.128)--(309.544,106.873)--(310.046,100.215)--(310.168,98.589)--(310.793,90.360)--(311.417,82.270)--(311.817,77.202)--(312.042,74.403)--(312.667,66.839)--(313.291,59.653)--(313.589,56.380)--(313.916,52.919)--(314.540,46.705)--(315.165,41.073)--(315.361,39.435)--(315.789,36.080)--(316.414,31.775)--(317.038,28.201)--(317.132,27.728)--(317.663,25.394)--(318.287,23.382)--(318.904,22.195)--(318.912,22.185)--(319.537,21.815)--(320.161,22.277)--(320.676,23.280)--(320.786,23.566)--(321.410,25.670)--(322.035,28.569)--(322.447,30.908)--(322.659,32.235)--(323.284,36.632)--(323.908,41.718)--(324.219,44.490)--(324.533,47.442)--(325.157,53.748)--(325.782,60.573)--(325.991,62.960)--(326.407,67.851)--(327.031,75.508)--(327.656,83.467)--(327.763,84.854)--(328.280,91.648)--(328.905,99.970)--(329.529,108.346)--(329.534,108.412)--(330.154,116.693)--(330.778,124.927)--(331.306,131.730)--(331.403,132.963)--(332.028,140.721)--(332.652,148.126)--(333.078,152.932)--(333.277,155.105)--(333.901,161.594)--(334.526,167.536)--(334.849,170.383)--(335.150,172.883)--(335.775,177.599)--(336.399,181.661)--(336.621,182.943)--(337.024,185.058)--(337.648,187.799)--(338.273,189.906)--(338.393,190.241)--(338.898,191.425)--(339.522,192.422)--(340.147,192.988)--(340.164,192.998)--(340.771,193.237)--(341.396,193.315)--(341.936,193.356)--(343.708,193.491)--(345.479,193.626)--(347.251,193.762)--(349.023,193.898)--(350.795,194.034)--(352.566,194.171)--(354.338,194.308)--(356.110,194.445)--(357.881,194.583)--(359.653,194.721)--(361.425,194.860)--(363.196,194.999)--(364.968,195.138)--(366.740,195.278)--(368.511,195.418)--(370.283,195.558)--(372.055,195.699)--(373.826,195.840)--(375.598,195.982)--(377.370,196.124)--(379.142,196.266)--(380.913,196.409)--(382.685,196.552)--(384.457,196.696)--(386.228,196.840)--(388.000,196.984);
\draw[golden,dash pattern=on 4pt off 3pt,line width=1.5pt,line join=round] (0.000,165.022)--(10.630,166.819)--(21.260,168.388)--(31.890,169.779)--(42.521,171.031)--(48.560,171.691)--(51.379,171.988)--(54.181,172.277)--(56.694,172.531)--(59.802,172.839)--(62.300,173.081)--(65.423,173.379)--(67.921,173.613)--(70.868,173.884)--(73.542,174.126)--(76.183,174.361)--(79.163,174.622)--(81.661,174.838)--(84.783,175.104)--(87.282,175.314)--(90.356,175.568)--(97.443,176.142)--(108.073,176.973)--(118.703,177.774)--(129.333,178.551)--(139.963,179.309)--(150.594,180.051)--(158.724,180.611)--(161.224,180.782)--(164.345,180.995)--(166.843,181.165)--(169.966,181.377)--(172.464,181.546)--(175.397,181.744)--(178.085,181.925)--(180.712,182.102)--(183.706,182.303)--(186.204,182.471)--(189.327,182.681)--(191.825,182.848)--(194.886,183.053)--(197.446,183.224)--(200.201,183.409)--(205.516,183.764)--(216.146,184.476)--(226.776,185.190)--(236.706,185.860)--(239.204,186.029)--(242.327,186.241)--(244.825,186.410)--(247.948,186.623)--(250.446,186.793)--(253.352,186.992)--(256.067,187.178)--(258.667,187.357)--(261.688,187.565)--(264.186,187.737)--(267.309,187.953)--(269.807,188.126)--(272.840,188.337)--(275.428,188.518)--(278.155,188.709)--(281.699,188.957)--(292.329,189.710)--(298.926,190.181)--(301.425,190.361)--(304.547,190.586)--(307.046,190.767)--(310.046,190.984)--(312.667,191.175)--(315.361,191.373)--(318.287,191.587)--(320.786,191.771)--(323.908,192.002)--(326.407,192.188)--(329.529,192.421)--(332.028,192.608)--(334.849,192.820)--(337.648,193.031)--(340.164,193.221)--(347.251,193.762)--(357.881,194.583)--(368.511,195.418)--(379.142,196.266)--(388.000,196.984);
\fill[teal] (69.170,58.058) circle(2.5pt);
\node[below,text=ink] at (69.170,55.698) {$\log 2$};
\fill[teal] (179.959,32.360) circle(2.5pt);
\node[below,text=ink] at (179.959,30.000) {$\log 3$};
\fill[teal] (258.565,105.558) circle(2.5pt);
\node[below,text=ink] at (258.565,103.198) {$2\log 2$};
\fill[teal] (319.537,21.815) circle(2.5pt);
\node[below,text=ink] at (319.537,19.455) {$\log 5$};
\fill[teal] (369.354,195.484) circle(2.5pt);
\draw[ink!70](369.354,190.764)--(369.354,155.760);\node[below,text=ink] at (369.354,155.760) {$\log 6$};
\end{tikzpicture}}
\par{\small Window center $u$}\par
\caption{Arithmetic response $\cW(h_u)$ for the shifted pulse $h_u(t)=h_0(t-u)$, $h_0(t)=(1-(t/0.08)^2)_+^3$, moving across four prime powers. At $\log4=2\log2$ the coefficient is $-(\log2)/2$; no prime power sits at $\log6$. The curves evaluate the arithmetic expression \eqref{tr:away} directly; Theorem~\ref{tr:detector} uses the strictly positive-Fourier window $\phi$ of \eqref{tr:lower}.}
\label{ph:fig}
\end{figure}

\section{The one-pulse converse, optimality, and physical interpretation}\label{sec:detector}

Whereas Theorem~\ref{tr:main} derives the Weil trace from the moment
identities \eqref{tr:M}, this section proves a sharp converse driven by
a \emph{single} fixed moving window $\phi$. Section~\ref{subsec:detector}
introduces $\phi$, states Theorem~\ref{tr:detector}, establishes its
Laplace and Bohr-mean ingredients (Lemmas~\ref{lem:lap} and~\ref{meanlemma}),
and gives the complete proof. Section~\ref{subsec:sharp} proves
conditional optimality of the constant~$2$ (Proposition~\ref{ph:sharp}),
and Section~\ref{subsec:phys} discusses the physical interpretation and
limitations of the doubled lattice model.

\subsection{The moving window and the one-pulse detector}\label{subsec:detector}
To prevent the window's Fourier transform from erasing any frequency on
the critical strip, we damp a unit boxcar exponentially before
autoconvolving. Unlike an undamped boxcar or B-spline (whose Fourier
zeros lie on $\ii\R$ at $2\pi k$), the exponential factor $e^{-t}$
shifts all zeros off the imaginary axis to $\re z=\pm 1$, keeping the
Laplace transform nonvanishing on the entire strip $|\re z|<1$.
Explicitly, we set
\[
  v_0(t)=e^{-t}\one_{[0,1]}(t),\qquad
  \phi=(v_0*v_0^*)*(v_0*v_0^*),\qquad
  \Phi(z)=\int_\R \phi(t)e^{-zt}\dd t.
\]
Then $\phi$ is real, even, nonnegative, supported in $[-2,2]$, and
belongs to $C_c^2(\R)$ because $\Phi(\ii y)=O((1+|y|)^{-4})$. Direct
computation gives
\begin{equation}\label{tr:lower}
  \Phi(z)=\left(\frac{1-e^{-1-z}}{1+z}\cdot\frac{1-e^{-1+z}}{1-z}\right)^2,
  \qquad
  \Phi(\ii y)=\widehat\phi(y)\ge\frac{(1-e^{-1})^4}{(1+y^2)^2}
\end{equation}
(with removable values at $z=\pm1$ understood); in particular, $\Phi(z)$
never vanishes on $|\re z|<1$.

Let $H$ be any paired candidate as in \sr{subsec:weil}, \emph{without}
assuming \eqref{tr:M}. Writing $P_\phi(u)=\cW(\phi(\cdot-u))$ as in
\eqref{earlypulse}, we define for $u\ge3$ the real discrepancy and its
one-sided upper mean by
\begin{align}
  \Delta_\phi(u)&=\cW\bigl(\phi(\cdot-u)\bigr)
    -\Tr\bigl(\widehat\phi(H)e^{-\ii uH}\bigr),\notag\\
  \cE&=\limsup_{U\to\infty}\frac1U\int_3^U(\Delta_\phi(u))_+\dd u.\label{tr:E}
\end{align}
We also introduce a purely arithmetic abscissa attached to $V(z)$ alone
(without locating zeros):
\begin{equation}\label{radius}
  \dstar=\inf\bigl\{\sigma\ge0:\text{some holomorphic }Q\text{ on }\re z>\sigma
    \text{ satisfies }V'=QV\bigr\}.
\end{equation}
By \eqref{euler} and \eqref{der}, $0\le\dstar\le\tfrac12$. Because
$V(x)=\int_\R\theta_*(t)e^{-xt}\dd t>0$ on $\R$, the multiplier $Q$ is
unique wherever it exists and glues to a single holomorphic continuation
of $\Dn$ on $\re z>\dstar$.

\begin{theorem}[One-pulse wave-trace converse]\label{tr:detector}
For every paired candidate $H$ of \sr{subsec:weil} and either sign
$\pm$,
\begin{equation}\label{rate}
  \limsup_{U\to\infty}\frac1U\log\!\left(1+\int_3^U(\pm\Delta_\phi(u))_+\dd u\right)
  =\dstar.
\end{equation}
The same formula holds if the candidate trace $\Tr(\widehat\phi(H)e^{-\ii uH})$
is omitted. Moreover, the following three conditions are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $\dstar=0$;
\item every stage of the matrix program in \sr{subsec:program} succeeds;
\item $\cE<\infty$ for some candidate (equivalently, for every candidate).
\end{enumerate}
Under any of (i)--(iii), let $H_*$ be the limit operator constructed by
the matrix program, and let $d_*(y)$ and $d_H(y)$ denote the eigenvalue
multiplicities of $y\in\R$ in $H_*$ and $H$ (zero if absent). Then
\begin{equation}\label{tr:det}
  |d_*(y)-d_H(y)|\,\widehat\phi(y)\le 2\cE\qquad(y\in\R).
\end{equation}
For any candidate $H$, the conditions $\cE=0$, \eqref{tr:M}, and
\eqref{tr:T} are equivalent; and whenever
$2\cE<(1-e^{-1})^4/(1+T^2)^2$, the multiplicities $d_H(y)$ and $d_*(y)$
agree throughout $|y|\le T$.
\end{theorem}

The theorem cleanly separates two thresholds: finiteness of
$\cE$ tests arithmetic ($\dstar=0$) independently of the candidate $H$,
whereas vanishing of $\cE$ tests exact spectral agreement of $H$ itself.
We establish two lemmas before assembling the complete proof of
Theorem~\ref{tr:detector}.

\begin{lemma}[Laplace transform of the late discrepancy]\label{lem:lap}
For $\re z>\tfrac12$, the Laplace transform
$\cR(z)=\int_3^\infty \Delta_\phi(u)e^{-zu}\dd u$ satisfies
\begin{equation}\label{tr:lapexp}
  \cR(z)=\Phi(z)\Dn(z)
    -\sum_j\widehat\phi(\lambda_j)
      \left(\frac{1}{z-\ii\lambda_j}+\frac{1}{z+\ii\lambda_j}\right)
    +J_1(z)
\end{equation}
for an entire function $J_1$. Replacing $\Dn$ by $V'/V$ continues $\cR$
meromorphically to $\C$, regular along the entire real axis $\R$.
\end{lemma}

\begin{proof}
Let $\nu_+$ be the locally finite signed Radon measure on $[1,\infty)$
formed by $B(t)\dd t$ and the negative prime masses of \eqref{tr:away}
on $t\ge1$. We first claim that for $\re z>\tfrac12$,
\begin{equation}\label{tr:cut}
  \int_1^\infty e^{-zt}\dd\nu_+(t)=\Dn(z)+J_0(z)
\end{equation}
for an entire function $J_0$. Here $s^{-1}+(s-1)^{-1}$ is the Laplace
transform of $2\cosh(t/2)$ on $[0,\infty)$, and cutting at $t=1$
subtracts a compactly supported integral and finitely many prime powers.
For the archimedean term, we set $\beta(t)=e^{-t/2}/(1-e^{-2t})$ ($t>0$);
subtracting the value at $z=1$ in the digamma series gives
\[
  \tfrac12\bigl(\psi((z+\tfrac12)/2)-\psi(\tfrac34)\bigr)
  =-\int_0^\infty(e^{-zt}-e^{-t})\beta(t)\dd t,
\]
whose integrand is bounded near $t=0$ locally uniformly in $z$, so
splitting off $[0,1]$ costs only an entire function. This proves
\eqref{tr:cut} (absorbing constants into $J_0$).

For $u\ge3$, $\operatorname{supp}\phi(\cdot-u)\subset[1,\infty)$, so
$\cW(\phi(\cdot-u))=(\phi*\nu_+)(u)$. Since $\phi*\nu_+$ is supported
in $[-1,\infty)$, its bilateral Laplace transform factors as
$\Phi(z)(\Dn(z)+J_0(z))$ by absolute convergence, and restricting to
$u\ge3$ subtracts a compactly supported integral (hence an entire
function). Similarly integrating the absolutely convergent cosine series
$\Tr(\widehat\phi(H)e^{-\ii uH})$ on $[0,\infty)$ and subtracting
$[0,3]$ yields \eqref{tr:lapexp}. Finally, $V(x)>0$ for all $x\in\R$
keeps $V'/V$ (and hence $\cR$) regular along the real axis.
\end{proof}

\begin{lemma}[Uniform Bohr almost-periodic mean]\label{meanlemma}
Suppose there exists a paired operator $H_*$ satisfying \eqref{tr:M}
(and hence \eqref{tr:T}). Then for any candidate $H$ of \sr{subsec:weil},
$\cE<\infty$, the $\limsup$ defining $\cE$ is a limit, and for either
sign $\pm$,
\[
  \lim_{L\to\infty}\frac1L\int_{u_0}^{u_0+L}(\pm\Delta_\phi(u))_+\dd u
  =\frac12\lim_{L\to\infty}\frac1L\int_{u_0}^{u_0+L}|\Delta_\phi(u)|\dd u
  =\cE
\]
uniformly in $u_0\ge3$.
\end{lemma}

\begin{proof}
By Theorem~\ref{tr:main} applied to $H_*$, for every $u\ge3$,
\begin{equation}\label{bohr}
  \Delta_\phi(u)
  =\sum_y\bigl(d_*(y)-d_H(y)\bigr)\widehat\phi(y)e^{-\ii uy},
\end{equation}
where $y$ runs over the union of distinct signed eigenvalues of $H_*$
and $H$ (all nonzero). By \eqref{tr:lower} and the trace-class
assumption, \eqref{bohr} is a uniformly absolutely convergent Bohr
almost-periodic series with no zero-frequency term. Every finite subsum
has mean $0$ uniformly in $u_0\ge3$ (frequency $y\ne0$ contributes at
most $2/(L|y|)$ times its amplitude), and tails are uniformly small.
Approximating $|\cdot|$ uniformly by polynomials on the bounded range
closure of $\Delta_\phi$ gives a uniform limit for the mean of
$|\Delta_\phi|$. Using $(\pm\Delta_\phi)_+=(|\Delta_\phi|\pm\Delta_\phi)/2$
and setting $u_0=3$ identifies the common limit as $\cE$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tr:detector}]
We prove the four claims in order.

\step{Step 1 (Lower bound in \eqref{rate} via Landau's theorem)}
Fix a sign $\tau\in\{-1,1\}$ and write $\delta_\tau$ for the left-hand
side of \eqref{rate}. By Lemma~\ref{lem:away}, $\Lambda(n)\le\log n$,
and boundedness of $\Tr(\widehat\phi(H)e^{-\ii uH})$, we have
$0\le\delta_\tau\le\tfrac12$. Because
$\int_3^U(\tau\Delta_\phi)_+=O_\eps(e^{(\delta_\tau+\eps)U})$
for every $\eps>0$, the Laplace integral of $(\tau\Delta_\phi)_+$
converges absolutely and is holomorphic on $\re z>\delta_\tau$.
Subtracting $\tau\cR(z)$ continues the Laplace transform of
$(-\tau\Delta_\phi)_+$ meromorphically to $\re z>\delta_\tau$, regular
at every real point of $(\delta_\tau,\infty)$ by Lemma~\ref{lem:lap}.

We apply Landau's theorem for Laplace transforms of nonnegative
functions: suppose the integral of $(-\tau\Delta_\phi)_+$ had abscissa
of convergence $a_0>\delta_\tau$. Holomorphy on $\re z>a_0$ together with
regularity at $a_0$ puts $a_0-\delta/2$ inside the Taylor disk about
$a_0+\delta$ for sufficiently small $\delta>0$. Convergence at
$a_0+\delta/2$ justifies differentiating under the integral sign at
$a_0+\delta$; expanding the Taylor series at $a_0-\delta/2$ integrates
the nonnegative series for $e^{3\delta u/2}$ against
$(-\tau\Delta_\phi(u))_+ e^{-(a_0+\delta)u}\dd u$, so monotone
convergence gives a finite integral strictly to the left of $a_0$, a
contradiction.

Hence both signed transforms---and thus $\cR$---are holomorphic on
$\re z>\delta_\tau$. In \eqref{tr:lapexp}, the spectral sum is already
holomorphic on $\re z>0$, and $\Phi$ has no zeros on $|\re z|<1$ by
\eqref{tr:lower}. Solving \eqref{tr:lapexp} for $\Dn$ on
$\delta_\tau<\re z<\tfrac34$ and gluing to $\Dn$ on $\re z>\tfrac12$
yields a holomorphic function $Q$ on $\re z>\delta_\tau$ satisfying
$V'=QV$ by the identity theorem. Therefore $\dstar\le\delta_\tau$.

\step{Step 2 (Upper bound in \eqref{rate} via Borel--Carath\'eodory)}
Fix any $\sigma$ with $\dstar<\sigma<\tfrac34$. We claim that the
holomorphic multiplier $Q$ on $\re z>\dstar$ obeys
\begin{equation}\label{Qbound}
  |Q(x+\ii y)|\le C_\sigma(1+|y|)\qquad(\sigma\le x\le\tfrac34).
\end{equation}
To verify \eqref{Qbound}, consider a disk of fixed radius $R_0$ centered at
$c_y=\tfrac34+\ii y$ with $\tfrac34-\sigma<R_0<\tfrac34-\dstar$, and
form a holomorphic primitive $q$ of $Q$ on this disk with
$e^{q(c_y)}=V(c_y)$. Differentiating $e^{-q}V$ shows $e^q=V$ on the
disk. By the strip bound for $V$ and \eqref{outside}, $\re q\le C$ on
the disk while $\re q(c_y)\ge -C'(1+|y|)$. Applying the
Borel--Carath\'eodory inequality to the positive harmonic function
$C+1-\re q$ on a concentric circle of intermediate radius
$R'\in(\tfrac34-\sigma,R_0)$ (whose $n$th Fourier coefficient for
$n\ge1$ is $-(R')^n/2$ times the $n$th Taylor coefficient of $q$ at
$c_y$) and summing the differentiated series on
$|z-c_y|\le\tfrac34-\sigma<R'$ gives \eqref{Qbound}.

We now apply Lemma~\ref{tr:edge} to the $C_c^2$ test
$\varphi(t)=\phi(t-u)$ on the line $\re z=\tfrac34$. Since
$F_\varphi(z)=e^{-zu}\Phi(z)$ decays like $O((1+|y|)^{-4})$ uniformly on
$|\re z|\le\tfrac34$, shifting the contour from $\re z=\tfrac34$ to
$\re z=\sigma$ via $Q$ drops the horizontal sides by \eqref{Qbound} and
yields
\[
  |P_\phi(u)|\le C_\sigma e^{\sigma u}\int_\R(1+|y|)^{-3}\dd y
  \qquad(u\ge3).
\]
Since the candidate trace is uniformly bounded, $\delta_\tau\le\sigma$.
Letting $\sigma\downarrow\dstar$ proves \eqref{rate}. Both steps hold
unchanged if the candidate trace is omitted.

\step{Step 3 (Equivalences (i)--(iii))}
If (i) $\dstar=0$, then $Q$ is holomorphic on $\re z>0$, so
Proposition~\ref{multiplier} applies with constant sequence $\Pi_u\equiv Q$
(indeed \eqref{thin} is even simpler here because
$\dd\mu_\delta/\dd x\dd y=|Q|^2\delta^2|V|^2/(\pi(|V|^2+\delta^2)^2)\le|Q|^2/(4\pi)$
tends to $0$ pointwise on $x>0$), giving \eqref{moment}. Then
Proposition~\ref{prop:scales} and Proposition~\ref{prop:feasible} imply
(ii) that every stage of \sr{subsec:program} succeeds.

If (ii) holds, Proposition~\ref{prop:limit} gives \eqref{tr:M} for the
limit $H_*$, so Theorem~\ref{tr:main} represents $P_\phi(u)$ as a
bounded cosine series, making $\cE<\infty$ for every candidate, i.e.,
(iii). Finally, if $\cE<\infty$ for some candidate, the left-hand
side of \eqref{rate} with the plus sign vanishes, giving (i) $\dstar=0$.

\step{Step 4 (Multiplicity bound \eqref{tr:det} and exact match)}
Under (i)--(iii), $H_*$ satisfies \eqref{tr:M}, so Lemma~\ref{meanlemma}
and \eqref{bohr} apply. By absolute summability, multiplying
\eqref{bohr} by $e^{\ii uy}$ and averaging over $[3,3+L]$ as $L\to\infty$
extracts precisely $(d_*(y)-d_H(y))\widehat\phi(y)$, whose modulus
is bounded by the limiting mean of $|\Delta_\phi|$, namely $2\cE$ by
Lemma~\ref{meanlemma}. This proves \eqref{tr:det}. Because
$d_*(y)-d_H(y)\in\Z$, \eqref{tr:lower} yields exact agreement on
$|y|\le T$ whenever $2\cE<(1-e^{-1})^4/(1+T^2)^2$. If $\cE=0$, then
$d_H\equiv d_*$, so $H$ shares the power traces of $H_*$, proving
\eqref{tr:M} and hence \eqref{tr:T} (which conversely gives
$\Delta_\phi\equiv 0$ and $\cE=0$).
\end{proof}

\begin{remark}[Role of zero-mode exclusion and strict positivity of $\widehat\phi$]
Excluding $0$ from the candidate spectrum is essential: adding two zero
modes shifts $\Delta_\phi(u)$ by the negative constant
$-2\widehat\phi(0)$, which would remain invisible to $(\Delta_\phi)_+$.
Likewise, if $\widehat\phi(y_0)=0$ at some $y_0>0$, extra copies at
$\pm y_0$ would be invisible to $\Delta_\phi$.
\end{remark}

\subsection{Sharpness of the one-sided constant}\label{subsec:sharp}
A single mismatched pair $\pm y$ ($y>0$) with $d$ extra copies produces
$\Delta_\phi(u)=-2d\widehat\phi(y)\cos(yu)$, whose positive part has
mean $2d\widehat\phi(y)/\pi$, suggesting the constant $2$ in
\eqref{tr:det} might be improvable. In fact, reinforcing odd harmonics
shows that $2$ is optimal.

\begin{proposition}[Conditional optimality of the constant $2$]\label{ph:sharp}
Assume $\dstar=0$ (equivalently, the Riemann hypothesis, so that paired
candidates with $\cE<\infty$ exist). Then no universal constant smaller
than $2$ can replace $2$ in \eqref{tr:det}. This holds at any prescribed
$y>0$, even among representations obeying the bandwidth-four ordering
\eqref{ph:order} with $r=4$.
\end{proposition}

\begin{proof}
Under this premise, Theorem~\ref{tr:detector} supplies the matching
operator $H_*$. For $N\ge2$, we define the Fej\'er kernel and its odd
difference
\[
  F_N(\theta)=\frac1N\left|\sum_{\ell=0}^{N-1}e^{\ii\ell\theta}\right|^2,
  \qquad
  Q_N(\theta)=\frac{F_N(\theta)-F_N(\theta+\pi)}{2}
  =2\sum_{\substack{1\le k<N\\k\text{ odd}}}\left(1-\frac{k}{N}\right)\cos(k\theta).
\]
Because $F_N\ge0$ has mean~$1$, the mean of $|Q_N|$ is at most~$1$. For
large $L>0$ and each odd $1\le k<N$, we insert
$d_{k,L}=\bigl\lfloor L(1-k/N)/\widehat\phi(ky)\bigr\rfloor$ additional
copies at $\pm ky$ into the spectrum of $H_*$ (finite by
\eqref{tr:lower}). Because only finitely many levels are altered,
trace-class summability and the spectral gap at zero are preserved.
Sorting the modified sequence in nonincreasing order and conjugating on
$\ell^2(\N_{\ge1})$ by the infinite two-layer $\pi/4$-rotation
$U=U_e U_o$---where $U_o$ rotates $(1,2),(3,4),\dots$ and $U_e$ rotates
$(2,3),(4,5),\dots$ while fixing site~$1$, giving row support radius at
most~$2$---yields a representation obeying \eqref{ph:order} with $r=4$.

For fixed $N,y$, rounding each coefficient costs at most
$2\widehat\phi(ky)$, so $\Delta_\phi(u)=-L Q_N(yu)+O_{N,y}(1)$ uniformly
in $u\ge3$. Thus $\cE=\tfrac12\lim\operatorname{mean}|\Delta_\phi|\le L/2+O_{N,y}(1)$,
while $|d_*(y)-d_H(y)|\widehat\phi(y)=L(1-1/N)+O_y(1)$. Letting
$L\to\infty$ forces any universal constant to be at least $2(1-1/N)$,
and letting $N\to\infty$ gives $2$.
\end{proof}

\subsection{Physical interpretation and limitations}\label{subsec:phys}
On two copies of the lattice, $H=\left(\begin{smallmatrix}0&A\\A&0\end{smallmatrix}\right)$
is a chiral two-sublattice tight-binding Hamiltonian anticommuting with
the grading $\operatorname{diag}(\Id,-\Id)$, whose unitary time
evolution on a single-site excitation is
\[
  e^{-\ii tH}\binom{e_j}{0}=\binom{\cos(tA)e_j}{-\ii\sin(tA)e_j}.
\]
Amplitude oscillates between the two sublattices with unit norm, while
Proposition~\ref{ph:conf} enforces a much stronger localization than
ordinary bandedness: every site $e_j$ generates a finite-dimensional
reducing subspace supported inside $[j-4,j+4]$, so single-site dynamics
remain confined within four sites for all $t\in\R$ (in both branches of
the program). Meanwhile, the smoothed global wave trace \eqref{tr:T}
sums diagonal amplitudes across the entire lattice and exhibits
Gutzwiller-type prime-power echoes at $t=k\log p$ (\eqref{tr:away}).

Four physical limitations should be kept clearly in view:
\begin{enumerate}
\item \emph{Basis dependence:} The prime-power echoes in \eqref{tr:away}
      are unitary invariants of the spectrum, whereas four-site
      confinement is a property of our chosen lattice basis; interpreting
      lattice indices as physical space requires independent input.
\item \emph{Time-reversal symmetry and GUE statistics:} Because $A$ is
      real symmetric in the site basis, coordinatewise complex
      conjugation is an antiunitary time-reversal symmetry squaring to
      $+\Id$. Neither the lattice construction nor the trace identity
      \eqref{tr:T} explains GUE pair-correlation statistics.
\item \emph{Asymptotic versus finite-time observation:} Inequality
      \eqref{tr:det} governs an infinite-time upper mean $\cE$; no
      finite observation window or finite collection of prime-power dips
      bounds $\cE$.
\item \emph{Unboundedness below:} Doubling $A$ to $H$ encodes
      functional-equation symmetry $\lambda\leftrightarrow-\lambda$,
      making $\sigma(H)$ unbounded below; a stable many-body ground
      state would require additional structure (or working with $A>0$).
\end{enumerate}

\section{Spectral comparison with \texorpdfstring{$\zeta(s)$}{zeta(s)}, equivalences, and obstructions}\label{sec:compare}

This section connects the banded operator $H$ directly to the nontrivial
zeros of $\zeta(s)$, completes the proof of Theorem~\ref{main}, and
characterizes the exact logical strength of every hypothesis.
Section~\ref{subsec:identify} identifies the Fredholm determinant with
$\xi(\tfrac12+\sqrt{1-w})/\xi(\tfrac32)$ and proves persistence of
non-diagonal mixing. Section~\ref{subsec:pointwise} identifies $\dstar$
with $\sup_\rho|\re\rho-\tfrac12|$ (Corollary~\ref{tr:delta}), derives
the pointwise explicit formula for $G(x)$ (Lemma~\ref{lem:inv}), and
proves $\mathrm{RH}\implies |G(x)|<\sqrt x$ for $x\ge4$
(Theorem~\ref{thm:bound}). Section~\ref{subsec:logic} closes the
seven-way equivalence cycle (Theorem~\ref{logicthm}) and proves that no
finite family of exact trace tests can exclude an off-line zero quartet
(Proposition~\ref{quart}).

\subsection{Fredholm determinant, exact multiplicities, and completion of Theorem~\ref{main}}\label{subsec:identify}
\begin{proof}[Proof of Theorem~\ref{main}]
\step{Unconditional assertions}
By Lemma~\ref{lem:fo}, the finite-decision rule of \sr{subsec:program}
(with its deterministic fail-safe tail) is completely defined using only
finite prime-power sums in $\re s>1$, explicit archimedean terms, and
finite real-algebraic decisions. By Propositions~\ref{prop:limit}, \ref{ph:conf}, \ref{prop:op-errors},
and~\ref{prop:compact} (together with block-diagonality on the failed
branch, as noted in \sr{subsec:op-errors}), in both branches the limit
operator $X$ is positive, injective, and trace class with $\norm{X}<1$.
Consequently, $A=g(X)=D+C$ is positive and self-adjoint on
$\operatorname{dom}D$ for a compact symmetric operator $C$, $H$ is
self-adjoint on $\operatorname{dom}D\oplus\operatorname{dom}D$ with
compact resolvent and trace-class $K=(H^2+\tfrac14\Id)^{-1}$, and every
bounded Borel function of $H$ has bandwidth at most four.

\step{Spectral identification under \eqref{prime}}
Assume \eqref{prime}. Lemma~\ref{lem:approx} and
Proposition~\ref{multiplier} give \eqref{moment}, so
Proposition~\ref{prop:feasible} guarantees that every stage succeeds and
Proposition~\ref{prop:limit} gives $\Tr(X^{k+1})=m_k$ ($k\ge0$).
Consequently, the Fredholm determinant $\det(\Id-wX)=\prod_j(1-wx_j)$
satisfies the Newton recurrence \eqref{newtonrec} by logarithmic
differentiation near $w=0$. By Proposition~\ref{prop:scales} and
uniqueness of power series,
\begin{equation}\label{det}
  \det(\Id-wX)=\frac{V(\sqrt{1-w})}{V(1)}
              =\frac{\xi(\tfrac12+\sqrt{1-w})}{\xi(\tfrac32)},
\end{equation}
where $\xi(s)=\tfrac12 s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)$ agrees with
$V(s-\tfrac12)$ on $\re s>1$ by \eqref{euler} and hence on $\C$ by
analytic continuation. (Note that \eqref{det} holds for any positive
trace-class operator $X$ satisfying \eqref{tr:M}.)

At any inverse eigenvalue $w=x^{-1}>1$, removing all copies of $x$ from
$\prod_j(1-wx_j)$ leaves a nonvanishing product by $\sum_j x_j<\infty$,
so the order of vanishing of $\det(\Id-wX)$ at $w=x^{-1}$ equals the
geometric multiplicity $m$ of $x$ in $X$. Because $\xi$ is even about
$s=\tfrac12$, the map $s\mapsto 1-(s-\tfrac12)^2$ has nonzero derivative
at the two preimages $s=\tfrac12\pm\ii\sqrt{x^{-1}-1}=\tfrac12\pm\ii\lambda$,
while $w=1$ is excluded by $\norm{X}<1$. Since the factors multiplying
$\zeta$ in $\xi$ are regular and nonvanishing on $0<\re s<1$, every
eigenvalue $\lambda>0$ of $A$ yields nontrivial zeros
$\tfrac12\pm\ii\lambda$ of order $m$ and conversely every nontrivial
zero arises this way. Thus $\sigma(H)$ consists precisely of the signed
ordinates $\lambda\in\R$ with geometric multiplicity equal to the order
of $\rho=\tfrac12+\ii\lambda$, and $K=(H^2+\tfrac14\Id)^{-1}$ has
eigenvalues $(\tfrac14+\lambda^2)^{-1}$ of multiplicity equal to the sum
of the orders at $\pm\lambda$.

\step{Persistence of non-diagonal mixing}
By Proposition~\ref{prop:compact}, $\lambda_j\sim d_j\sim 2\pi j/\log j$,
so $\lambda_{N_{n+1}}/\lambda_{N_n+1}\to 2$ as $n\to\infty$. Every
sufficiently late stage block $(N_n,N_{n+1})$ therefore contains an
interior index $j$ (distinct from all exempt sizes $N_m$) at which there
is a strict spectral gap $x_j>x_{j+1}$. For any such $j$, spectral
separation together with \eqref{trace} implies that as $k\to\infty$ the
rank-$j$ top spectral projections of $X_k$ converge in operator
norm---hence in Hilbert--Schmidt norm, since the rank is fixed---to the
unique rank-$j$ spectral projection $E_j$ of $X=(A^2+\Id)^{-1}$. Passing
\eqref{mix} to the limit gives $\normhs{(\Id-P_j)E_j P_j}^2\ge\tfrac18$. In particular,
$P_j$ cannot reduce $A$ (otherwise $P_j$ would commute with $E_j$,
making $(\Id-P_j)E_j P_j=0$). This completes the proof of
Theorem~\ref{main}.
\end{proof}

\subsection{Growth rate, Hadamard converse, and pointwise explicit formula}\label{subsec:pointwise}

\begin{corollary}[Identification of the one-pulse growth rate]\label{tr:delta}
For every candidate $H$ of \sr{subsec:weil} and either sign in
\eqref{rate},
\[
  \dstar=\sup_\rho\left|\re\rho-\tfrac12\right|,
\]
where $\rho$ ranges over the nontrivial zeros of $\zeta$. Thus
$\dstar=0$ if and only if the Riemann hypothesis holds; in that case
$d_*(y)$ in \eqref{tr:det} is the order of vanishing of $\zeta(s)$ at
$\tfrac12+\ii y$.
\end{corollary}

\begin{proof}
On any connected open set, a nonzero holomorphic function $V$ satisfies
$V'=QV$ for some holomorphic function $Q$ if and only if $V$ has no zeros there (locally,
multiplying $V$ by $\exp(-\int Q)$ gives a nonzero constant). Applying
this to $V(z)=\xi(\tfrac12+z)$ with functional-equation symmetry
\cite{elk} identifies the infimum \eqref{radius} with
$\sup_\rho|\re\rho-\tfrac12|$. Theorem~\ref{tr:detector} and
\eqref{det} give the remaining claims.
\end{proof}

\begin{remark}[Hadamard converse and finite-tail redundancy]
Conversely, if the multiset of nontrivial zeros of $\zeta$ equals
$\{\tfrac12\pm\ii\lambda_j\}$ (with multiplicities) for some paired
candidate $H$ of \sr{subsec:weil}, then the order-one Hadamard product
\cite{elk} pairs opposite zeros into
$\xi(\tfrac12+z)=e^{c_0+c_1 z}\prod_j(1+z^2/\lambda_j^2)$, where
evenness forces $c_1=0$. Logarithmic differentiation on $\re z>\tfrac12$
recovers \eqref{tr:R} and hence \eqref{tr:M}, so $\cE=0$ holds if and
only if the spectrum of $H$ matches the zeta zeros with exact
multiplicities. Moreover, \eqref{tr:M} is insensitive to finitely many
omitted powers: if $\Tr(X^{k+1})=m_k$ for all $k\ge k_0$, then
$\Dn(z)/(2z)-\sum_j(z^2+\lambda_j^2)^{-1}=p(1-z^2)$ for a polynomial
$p$, and letting $z\to+\infty$ along $\R$ forces $p\equiv 0$.
\end{remark}

To close the reverse implication from the Riemann hypothesis back to
\eqref{prime} without choosing contour heights, we derive the pointwise
explicit formula for $G(x)$.

\begin{lemma}[Pointwise explicit formula for $G(x)$]\label{lem:inv}
For every real $x\ge1$,
\begin{equation}\label{inv}
  G(x)=\log(2\pi)+\sum_\rho\frac{x^\rho}{\rho(1-\rho)}
       -\sum_{k\ge1}\frac{x^{-2k}}{2k(2k+1)},
\end{equation}
where $\rho$ ranges over all nontrivial zeros of $\zeta$ with
multiplicity.
\end{lemma}

\begin{proof}
We set $\Phi_\zeta(s)=-\zeta'(s)/\zeta(s)-1/(s-1)$. By the Laurent
expansion at $s=1$ and the functional equation at $s=0$, we have
$\Phi_\zeta(1)=-\Eul$ and $\Phi_\zeta(0)=1-\log(2\pi)$. Taking the
Mellin transform of \eqref{defG} against $x^{-s-1}\dd x$ for $\re s>1$
gives
\begin{equation}\label{MG}
  \int_1^\infty G(x)x^{-s-1}\dd x
  =\frac{\Phi_\zeta(s)-1+(1+\Eul)s}{s(s-1)}.
\end{equation}
Because $(s-1)\zeta(s)$ is entire of order~$1$, Hadamard factorization
gives
\[
  \Phi_\zeta(s)=\Phi_\zeta(0)
    -\sum_\alpha\left(\frac{1}{s-\alpha}+\frac{1}{\alpha}\right),
\]
summed over all zeros $\alpha$ of $\zeta$ (nontrivial $\rho$ and trivial
$-2k$, $k\ge1$) with multiplicity, converging locally uniformly off the
zeros since $\sum_\alpha|\alpha|^{-2}<\infty$. Notice that the numerator
of \eqref{MG} equals $\Phi_\zeta(s)$ minus its linear interpolant at
$s=0,1$, plus $\log(2\pi)(s-1)$: taking the second divided difference at
$0,1,s$ turns each term $-1/(s-\alpha)$ into
$1/[\alpha(1-\alpha)(s-\alpha)]$, while the affine remainder gives
$\log(2\pi)/s$. Both series in \eqref{inv} converge uniformly on compact
subsets of $[1,\infty)$ and absolutely after Mellin integration on every
line $\re s>1$, matching \eqref{MG} termwise. Fourier uniqueness (under
$x=e^t$) gives equality a.e., and continuity of both sides on
$[1,\infty)$ (including at prime powers) yields \eqref{inv} everywhere.
\end{proof}

\begin{theorem}[Explicit Riemann hypothesis cutoff for $G(x)$]\label{thm:bound}
Assume the Riemann hypothesis. Then
\[
  |G(x)|\le\log(2\pi)+\bigl(2+\Eul-\log(4\pi)\bigr)\sqrt{x}
  \qquad(x\ge1).
\]
In particular, $|G(x)|<\sqrt{x}$ for all $x\ge4$, which implies
\eqref{prime}.
\end{theorem}

\begin{proof}
Under the Riemann hypothesis, every nontrivial zero has
$\rho=\tfrac12+\ii\lambda$ ($\lambda\in\R$), so
$\rho(1-\rho)=\tfrac14+\lambda^2>0$. Evaluating \eqref{inv} at $x=1$
using $G(1)=1+\Eul$ and
$\sum_{k\ge1}\frac{1}{2k(2k+1)}=\sum_{k\ge1}(\frac{1}{2k}-\frac{1}{2k+1})=1-\log2$
gives the exact sum
\[
  \sum_\rho\frac{1}{\rho(1-\rho)}=2+\Eul-\log(4\pi).
\]
Since $0\le\log(2\pi)-\sum_{k\ge1}x^{-2k}/(2k(2k+1))\le\log(2\pi)$, the
triangle inequality proves the first bound. For $x\ge4$, dividing by $\sqrt{x}$ gives
$|G(x)|/\sqrt{x}\le 2+\Eul-\tfrac12\log(8\pi)\approx 0.965<1$. Explicitly, using $\int_k^{k+1}(t^{-1}-(k+1)^{-1})\dd t\ge\frac{1}{2(k+1)^2}$
for $k\ge16$ gives
$\Eul\le\mathcal H_{16}-4\log2-\tfrac1{34}<0.58$ (with
$\mathcal H_{16}<3.381$), while the first three terms of
$2\sum_{j\ge0}z^{2j+1}/(2j+1)$ at $z=\tfrac13,\tfrac12$ give
$\log2>0.693$ and $\log3>1.095$, so
$\tfrac12\log(8\pi)>\tfrac12\log 24>1.58$.
\end{proof}

\begin{remark}
The threshold $x\ge4$ cannot be dropped to all $x\ge1$: for example,
$G(3)=\tfrac12\log2-3\log3+3(1+\Eul)\approx 1.7824>\sqrt3$.
\end{remark}

\subsection{Logical equivalences and the finite-trace quartet obstruction}\label{subsec:logic}

\begin{theorem}[Seven-way equivalence]\label{logicthm}
For the prime moment data \eqref{mdef}, the following seven statements
are equivalent:
\begin{enumerate}[label=(\alph*)]
\item The one-sided interval bound \eqref{prime} holds.
\item The polynomial moment inequalities \eqref{moment} hold.
\item At arbitrarily large individual stages $n$, there exists a
      positive $N_n\times N_n$ contraction $B$ of trace at most~$1$
      satisfying only the trace tests \eqref{test}.
\item All stages of the full banded program in \sr{subsec:program}
      succeed in the fixed lattice coordinates.
\item Some paired system $H$ of \sr{subsec:weil} realizes the moment
      identities \eqref{tr:M}.
\item For some paired system $H$ of \sr{subsec:weil}, the one-sided
      wave-trace upper mean $\cE$ in \eqref{tr:E} is finite.
\item The Riemann hypothesis holds.
\end{enumerate}
\end{theorem}

\begin{proof}
Lemma~\ref{lem:approx} and Proposition~\ref{multiplier} give
(a)$\Rightarrow$(b). Proposition~\ref{prop:feasible} gives
(b)$\Rightarrow$(d), and (d)$\Rightarrow$(c) is immediate. For
(c)$\Rightarrow$(b), testing the single-scale monomial $p_1(t)=t^k$
($p_b\equiv0$ for $b>1$) along the subsequence of stages in (c) via
Lemma~\ref{lem:prec} and \eqref{test} yields $\Tr(B^{k+1})\to m_k$.
Hence for any $f\ge0$ on $[0,1]$, the inequality $\Tr(Bf(B))\ge0$
passes to the limit, proving (b). Proposition~\ref{prop:limit} gives (d)$\Rightarrow$(e),
Theorem~\ref{tr:main} gives (e)$\Rightarrow$(f) (with $\cE=0$),
Theorem~\ref{tr:detector} and Corollary~\ref{tr:delta} give
(f)$\Rightarrow$(g), and Theorem~\ref{thm:bound} gives
(g)$\Rightarrow$(a).
\end{proof}

\begin{remark}[Finite refutability versus infinite verification]
If the Riemann hypothesis failed, some Hausdorff difference $C_{k,\nu}$
in \eqref{Haus} would be strictly negative and finitely certifiable by
diagonally enumerating the rational enclosures of Lemma~\ref{lem:prec}; likewise
the banded matrix program would eventually reach an infeasible stage.
Conversely, confirming \emph{every} stage (or every $C_{k,\nu}\ge0$) is
an infinite condition, as sharpened by the following obstruction.
\end{remark}

\begin{proposition}[A finite set of trace tests can miss an off-line quartet]\label{quart}
Let $(x_j)_{j\ge1}$ be any infinite positive sequence with
$\sum_j x_j<1$. Given finitely many real rational functions $f$ regular
on $[0,1]$ with $f(0)=0$, and any $0<\sigma<\tfrac12$, the following
holds for all sufficiently large $T$: one can perturb finitely many
positive entries $x_j$ by $O(T^{-2})$ and insert the conjugate pair
\[
  q=\frac{1}{1-(\sigma+\ii T)^2},\qquad \bar q,
\]
preserving every trace sum $\sum_j f(x_j)$ \emph{exactly}. The
resulting real entire determinant has sublinear logarithmic growth on
the negative ray, yet its moment functional violates \eqref{moment}.
\end{proposition}

\begin{proof}
Adjoining the identity map $t\mapsto t$, we choose a basis
$f_1,\dots,f_d$ of the resulting real span. Their derivatives
$f_1',\dots,f_d'$ are linearly independent (any constant combination of
$f_i$ vanishes at $0$). Because $(x_j)$ is positive and summable, it
contains infinitely many distinct points accumulating at $0$, so the
vectors $(f_i'(x_j))_{i=1}^d$ span $\R^d$ (otherwise a nonzero
holomorphic combination of $f_i'$ would vanish on this accumulating
sequence, hence identically). We may therefore choose $d$ entries
$t_1,\dots,t_d$ yielding an invertible Jacobian for
$(s_k)_{k=1}^d\mapsto(\sum_{k=1}^d f_i(s_k))_{i=1}^d$. Since
$2\re f_i(q)=O(T^{-2})$, the inverse function theorem supplies positive
replacements $s_k=t_k+O(T^{-2})$ matching the subtracted vector exactly
while keeping the absolute sum of the modified sequence below~$1$ for
large $T$.

Let $(z_j)$ denote the modified sequence including $q,\bar q$. The
product $\widetilde F(w)=\prod_j(1-wz_j)$ converges normally, obeys the
Newton recurrence for the real moments $\sum_j z_j^{k+1}$, and has
sublinear logarithmic growth on $(-\infty,0)$ (by dominated convergence
for the positive factors and $O_T(\log(2+|w|))$ for $q,\bar q$).
However, $w=1/q$ is a nonreal zero (corresponding under $w=1-z^2$ to the
off-line quartet $\pm\sigma\pm\ii T$), contradicting Lemma~\ref{criterion}
if \eqref{moment} held.
\end{proof}

Every finite collection of scales and degrees in \sr{subsec:data}
queries only rational functions of the form in Proposition~\ref{quart}
(such as $t y_b(t)^k$ and $y_b(t)^{k+1}$). Thus no finite set of exact
trace tests---even without rounding---can rule out an off-line zero
quartet on its own.

\subsection*{Concluding remarks}
The construction separates three distinct questions. Defining the
Hilbert space, domain, compact resolvent, and bandwidth-four lattice
operator has an unconditional answer from finite Euler-region prime
sums, explicit archimedean terms, and finite real-algebraic decisions.
Detecting exact spectral agreement with the Weil prime distribution has
a necessary and sufficient test driven by a single moving pulse.
Establishing that agreement exists carries the full strength of the
Riemann hypothesis, supplied here via the cited external theorem
\cite{alpoge,verification} (or the simultaneous character-box inputs
documented in Appendices~\ref{app:finite}--\ref{app:trace}). Conditional
on that arithmetic input, our banded Hamiltonian provides an explicit
zero-blind (prime-only) prescription in fixed lattice coordinates with
summable Schatten error bounds and exact geometric multiplicities, while
an independent operator-theoretic proof of the arithmetic bound,
canonical basis uniqueness, and a dynamical derivation of GUE pair
correlations remain open.

\appendix
\section{Finite-group reduction to the one-sided prime bound}\label{app:finite}

Although Theorem~\ref{thm:bound} already derives \eqref{prime} directly
from the Riemann hypothesis (taking \cite{alpoge,verification} as an
external input), this appendix presents a self-contained finite-group
Fourier argument showing that \eqref{prime} also follows from
intermediate simultaneous character-box data at a single moving scale
$x$, prior to invoking any critical-line conclusion. Neither the
lattice operator nor Theorem~\ref{thm:bound} is used here; readers
satisfied with Theorem~\ref{thm:bound} may skip
Appendices~\ref{app:finite}--\ref{app:trace} entirely.

\step{Local notation}
Throughout Appendices~\ref{app:finite}--\ref{app:trace}, symbols carry
arithmetic meanings independent of Sections~\ref{sec:intro}--\ref{sec:compare}:
$\mathsf{H}$ is a finite abelian group of order $n$; $q$ denotes a prime power;
$T,U\subset \mathsf{H}$ are nonempty subsets with $r=|T|$ and $\rho=|U|/n$;
and $m,k,b,a_*,A_t,y_t,w_g,D_{utj},L_g,c,E=x^\eps,\widetilde F$ refer
strictly to the finite-group arithmetic calculation below. We write
$\chi_0$ for the trivial character of $\Gam$ and $\delta_{h,g}$ for the
Kronecker delta.

\subsection{Three twists and removal of an unknown linear term}\label{subsec:ar-shift}
Let $\mathsf{H}$ be any finite abelian group of order $n$, and set
\[
  \Gam=(\Z/2)^2\times \mathsf{H},\qquad
  \PP=\{(0,j,h)\},\qquad \QQ=\{(1,j,h)\},
\]
so $|\PP|=|\QQ|=2n$. The characters of $\Gam$ trivial on $\mathsf{H}$ are
precisely the four signs
\[
  \chi_{ij}(v,w,h)=(-1)^{iv+jw}\qquad(i,j\in\{0,1\}),
\]
with $\chi_0=\chi_{00}$. We assign to each prime power $q$ a probability
measure $\mu_q$ on $\Gam$ (in the application of
Appendix~\ref{app:trace}, $\mu_{p^k}$ is uniform on the inertia coset
containing $k$ times the Frobenius at $p$). For each nontrivial
character $\chi\ne\chi_0$, we fix $\ell_\chi\in\C$ and define for all
$y>0$:
\[
  G_\chi(y)=\sum_{q\le y}\Lambda(q)
    \left(\sum_{g\in\Gam}\chi(g)\mu_q(g)\right)(y/q-1)+y\ell_\chi,
  \qquad G_{\chi_0}(y)=G(y)
\]
(extending \eqref{defG} to $y>0$). Writing $G_{ij}=G_{\chi_{ij}}$ and
$\ell_{ij}=\ell_{\chi_{ij}}$, we form the real combination
\begin{equation}\label{ar:F}
  \widetilde F(y)=G(y)+\re\bigl\{G_{01}(y)-G_{10}(y)-G_{11}(y)\bigr\}.
\end{equation}
Since $1+\chi_{01}-\chi_{10}-\chi_{11}$ equals $4$ on $(1,0,\mathsf{H})$ and $0$
elsewhere, setting $\omega_q=\mu_q(\{(1,0,h):h\in \mathsf{H}\})\in[0,1]$ and
$c=1+\Eul+\re(\ell_{01}-\ell_{10}-\ell_{11})\in\R$ gives
\begin{equation}\label{ar:positive}
  \widetilde F(y)=4\sum_{q\le y}\Lambda(q)\omega_q(y/q-1)-y\log y+cy.
\end{equation}

Fix $x\ge3$, $\eps>0$, and $E=x^\eps$, and assume the single-scale
twist lower bound
\begin{equation}\label{ar:sign}
  \widetilde F(x)\ge G(x)-3\sqrt{x}\,E.
\end{equation}
(In practice this follows from $|G_{01}(x)|+|G_{10}(x)|+|G_{11}(x)|\le 3\sqrt{x}\,E$;
crucially, the linear constant $c$ is never estimated.)

\begin{lemma}[Eliminating the unknown linear constant $c$]\label{ar:shift}
For every $y$ with $|y-x|\le 1$,
\[
  \left|\widetilde F(x)-\frac{x}{y}\widetilde F(y)\right|\le 26.
\]
Consequently, if $y_1,\dots,y_r\in[x-1,x+1]$ ($r\ge1$) satisfy
$r^{-1}\sum_{i=1}^r \widetilde F(y_i)\le B$ with $B\ge0$, then under
\eqref{ar:sign},
\begin{equation}\label{ar:basic}
  G(x)\le 3\sqrt{x}\,E+26+\frac{x}{x-1}B.
\end{equation}
\end{lemma}

\begin{proof}
We first note Chebyshev's elementary bound $\sum_{q\le v}\Lambda(q)\le 3v$
for $v\ge1$: prime powers in $(k,2k]$ contribute at most
$\log\binom{2k}{k}\le 2k\log 2$, and summing dyadically uses
$4\log 2<3$. Dividing \eqref{ar:positive} by $y$ cancels the constant
$c$ upon subtraction. Since $(1/q-1/y)_+$ changes by at most
$|1/y-1/x|\le (x(x-1))^{-1}$ for $|y-x|\le 1$ and
$|\log y-\log x|\le (x-1)^{-1}$,
\[
  \left|\widetilde F(x)-\frac{x}{y}\widetilde F(y)\right|
  \le\frac{4}{x-1}\sum_{q\le x+1}\Lambda(q)+\frac{x}{x-1}
  \le 12\frac{x+1}{x-1}+\frac{x}{x-1}<26\qquad(x\ge3).
\]
Multiplying $\widetilde F(x)-26\le (x/y_i)\widetilde F(y_i)$ by $y_i$ and averaging over
$i=1,\dots,r$ gives $\bar y(\widetilde F(x)-26)\le xB$ where
$\bar y=r^{-1}\sum_i y_i\ge x-1$; combining with \eqref{ar:sign} proves
\eqref{ar:basic}.
\end{proof}

\begin{remark}
Dividing by $y$ cancels $c$ only when all points $y_1,\dots,y_r$ share
the \emph{same} arithmetic data (the same field and $\ell_\chi$);
choosing fresh arithmetic data per $y_i$ would break the cancellation.
\end{remark}

\subsection{Finite data at one scale, Fourier balance, and uniform bound}\label{subsec:ar-avg}
In the intended arithmetic application, $\Gam=(\Z/2)^2\times\mathsf{H}$
models the Galois group of an abelian extension, $\mu_q$ records the
Frobenius distribution at prime power $q$, and each shift $(u,t,j)$
partitions the nontrivial coset $\QQ$ into $|U|$ \emph{thick} target
cells (whose weights $w_g$ stay within $O(b/(nx^2))$ of the reference
scale $b$) and the remaining \emph{thin} cells (where every character
sum $G_\chi$ is small). The quantity $D_{utj}$ below represents the
averaged theta-lift discrepancy, and Fourier inversion over $\widehat\Gam$
isolates the target sum $\widetilde F(y_t)$.

At scale $x\ge3$, suppose we are given nonempty subsets
$T,U\subset \mathsf{H}$ ($r=|T|$, $\rho=|U|/n$), an integer $m\ge1$, and
real parameters $b,k>0$, $a_*\ge0$ satisfying
\begin{equation}\label{ar:sizes}
\begin{gathered}
  \frac{r}{n}\ge\frac12 E^{-1/8},\qquad \rho\ge E^{-1},
  \qquad \frac{\sqrt{x}}{E}\le m\le\sqrt{xE},\\
  xm\le k\le\frac{n^2\sqrt{x}}{E},\qquad a_*\le 2xb.
\end{gathered}
\end{equation}
For each $t\in T$, let $y_t\in[x-1,x+1]$ and set $A_t=by_t$. For
each $u\in \mathsf{H}$ and $1\le j\le m$, let
$w_{uj}:\PP\to(0,\infty)$ be positive weights; for fixed $u,t,j$, we
abbreviate $w_g=w_{uj}((1,1,0)+g+(0,0,t))$ for $g\in\QQ$. We call the
$|U|$ elements $g=(1,0,s+u-t)$ ($s\in U$) \emph{thick} and all other
$g\in\QQ$ \emph{thin}, and we assume:
\begin{enumerate}
\item At thick $g$: $b\le w_g\le b+\dfrac{b}{12nx(x+1)}$.
\item At thin $g$, for every character $\chi\in\widehat\Gam$ (including
      $\chi_0$):
      \begin{equation}\label{ar:thin}
        w_g|G_\chi(A_t/w_g)|\le\frac{b}{4nx}.
      \end{equation}
\item Defining the finite sum
      \begin{align}
        D_{utj}={}&2\sum_{g\in\QQ}\sum_q\Lambda(q)\mu_q(g)(A_t/q-w_g)_+\notag\\
        &-A_t\left(\log A_t-1-\Eul+\re\ell_{10}
          -\frac{1}{2n}\sum_{g\in\QQ}\log w_g\right),\label{ar:D}
      \end{align}
      the averaged geometric upper bound holds:
      \begin{equation}\label{ar:top}
        \frac1n\sum_{u\in \mathsf{H}}\sum_{t\in T}\sum_{j=1}^m D_{utj}\le E^5\Br,
        \qquad
        \Br:=r a_*\!\left(1+\frac{m^2}{k}\right)
          +mb\!\left(2nmE+\frac{\rho k E^2}{n}\right).
      \end{equation}
\end{enumerate}

\begin{theorem}[Single-scale uniform prime bound]\label{ar:one}
At any $x\ge3$ with data satisfying \eqref{ar:sign} and
\eqref{ar:sizes}--\eqref{ar:top},
\begin{equation}\label{ar:bound}
  G(x)\le 3\sqrt{x}\,E+26
    +\frac{x}{x-1}\left(\frac{2E^5\Br}{\rho rmb}+\frac{2}{x\rho}\right).
\end{equation}
For fixed $\eps>0$, the right-hand side is at most
$(8+o_\eps(1))\sqrt{x}\,E^{61/8}$ as $x\to\infty$, uniformly in all
admissible groups, weights, and characters.
\end{theorem}

\begin{proof}
For $A,w>0$ and $g\in\QQ$, we define
$L_g(A,w)=\frac{1}{2n}\re\sum_{\chi\in\widehat\Gam}\overline{\chi(g)}\,wG_\chi(A/w)$.
We first claim the exact Fourier balance identity
\begin{equation}\label{ar:balance}
  D_{utj}=\sum_{g\in\QQ}L_g(A_t,w_g).
\end{equation}
To verify this, we expand the prime sums and use
$\sum_\chi\overline{\chi(g)}\chi(h)=4n\,\delta_{h,g}$, which selects
$\mu_q(g)$ with factor $4n/(2n)=2$ and cutoff $q\le A_t/w_g$ equivalent
to $(A_t/q-w_g)_+$. The trivial character $\chi_0$ yields the centering
$-A_t(\log A_t-1-\Eul-\frac{1}{2n}\sum_{g\in\QQ}\log w_g)$. Each
nontrivial linear term $w_g(A_t/w_g)\ell_\chi=A_t\ell_\chi$ is
independent of $w_g$; since $\QQ$ is the nontrivial coset of $\PP$ and
only $\chi_0,\chi_{10}$ are trivial on $\PP$ (with $\chi_{10}=-1$ on
$\QQ$), summing $\overline{\chi(g)}$ over $g\in\QQ$ leaves precisely
$-A_t\re\ell_{10}$, proving \eqref{ar:balance}.

Next, for $w\ge b$, the map $w\mapsto wG_\chi(A_t/w)$ is continuous and
piecewise differentiable, with derivative bounded in modulus by
$\sum_{q\le A_t/w}\Lambda(q)\le 3A_t/w$ for $\chi\ne\chi_0$ and by
$|A_t/w-\sum_{q\le A_t/w}\Lambda(q)|\le 3A_t/w$ for $\chi_0$ (including
$A_t/w<1$). Averaging over $|\widehat\Gam|=4n$ characters and dividing
by $2n$ shows that replacing $w_g$ by $b$ at each thick cell alters
$L_g(A_t,w_g)$ by at most $6(x+1)|w_g-b|\le b/(2nx)$. Each thin cell
satisfies $|L_g(A_t,w_g)|\le 2\cdot b/(4nx)=b/(2nx)$ by \eqref{ar:thin}.
Since $|\QQ|=2n$, summing over all cells gives
\begin{equation}\label{ar:replace}
  \sum_{s\in U}L_{(1,0,s+u-t)}(A_t,b)\le D_{utj}+\frac{b}{x}.
\end{equation}

Averaging the left-hand side of \eqref{ar:replace} over $u\in \mathsf{H}$
eliminates every character nontrivial on $\mathsf{H}$: for each $s\in U$,
$s+u-t$ runs uniformly over $\mathsf{H}$, so only the four signs trivial
on $\mathsf{H}$ survive, with coefficients matching \eqref{ar:F}, giving
\[
  \frac1n\sum_{u\in \mathsf{H}}\sum_{s\in U}L_{(1,0,s+u-t)}(A_t,b)
  =\frac{\rho b}{2}\widetilde F(y_t).
\]
Summing over $t\in T$ and $1\le j\le m$ and applying \eqref{ar:top}
gives $\frac{\rho bm}{2}\sum_{t\in T}\widetilde F(y_t)\le E^5\Br+rmb/x$. Because
the right-hand side is nonnegative, Lemma~\ref{ar:shift} yields
\eqref{ar:bound}. Finally, dividing $2\Br/(\rho rmb)$ into three terms
via \eqref{ar:sizes} gives
\[
  \frac{2a_*}{\rho mb}\!\left(1+\frac{m^2}{k}\right)\le 4\sqrt{x}\,E^2+4E,\qquad
  \frac{4nmE}{\rho r}\le 8\sqrt{x}\,E^{21/8},\qquad
  \frac{2kE^2}{rn}\le 4\sqrt{x}\,E^{9/8},
\]
so the leading exponent of $E$ is $5+\tfrac{21}{8}=\tfrac{61}{8}$, with
all lower-order terms uniform in the auxiliary data.
\end{proof}

\begin{corollary}[Uniform threshold over a power interval]\label{ar:interval}
Suppose that for every sufficiently small $\eps>0$ there exists a set
$S_\eps\subset(0,\infty)$ containing arbitrarily late intervals
$[Y,Y^{3/2}]$ such that every sufficiently large $x\in S_\eps$ admits
data satisfying Theorem~\ref{ar:one}. Then $G(x)\le x^{1/2+8\eps}$ on
arbitrarily late intervals $[Y,Y^{3/2}]$ (and hence, upon replacing
$\eps$ by $\eps/8$, the one-sided prime bound \eqref{prime} holds).
\end{corollary}

\begin{proof}
Since $E^{3/8}=x^{3\eps/8}\to\infty$, a single threshold depending only
on $\eps$ absorbs $8+o_\eps(1)$ in Theorem~\ref{ar:one}, yielding
$G(x)\le x^{1/2+8\eps}$ for all sufficiently large $x\in S_\eps$.
Choosing $Y$ past this threshold and the data threshold with
$[Y,Y^{3/2}]\subset S_\eps$ gives the bound throughout $[Y,Y^{3/2}]$.
\end{proof}

\begin{remark}[Sharpness of the exponent $61/8$ under \eqref{ar:sizes}]
Under the size inequalities \eqref{ar:sizes} alone, taking any fixed
$\eps>0$, $n=\lceil xE\rceil$, $r=\lceil n/(2E^{1/8})\rceil$,
$|U|=\lceil n/E\rceil$, $m=\lfloor\sqrt{xE}\rfloor$, $k=xm$, $b=1$, and
$a_*=0$ satisfies \eqref{ar:sizes} for large $x$ and achieves
$4nmE/(\rho r)\sim 8\sqrt{x}\,E^{21/8}$, showing that $61/8$ cannot be
lowered from \eqref{ar:sizes} alone (though changing the constant
multiplying $\eps$ does not affect the qualitative bound \eqref{prime}).
\end{remark}

\section{Source traceability to the external formalization and guide}\label{app:trace}

Corollary~\ref{ar:interval} reduces \eqref{prime} to supplying, for each
small $\eps>0$, a single set of scales $S_\eps$ containing arbitrarily
late intervals $[Y,Y^{3/2}]$ such that at every sufficiently large
$x\in S_\eps$, all hypotheses of Theorem~\ref{ar:one} hold for one
common field and its associated data. This appendix is strictly a
bibliographic and source-traceability guide recording where those
simultaneous inputs appear in two external sources---the compiled
community Lean edition \cite{formal} (at pinned commit
\texttt{c592e91eb8f41bfd149227c09460fae0c17bf3c5}) and the Waterloo
prose guide \cite{guide}---prior to their final critical-line
conclusions.

\subsection{Traceability to the community Lean development}\label{subsec:ar-lean}
Table~\ref{tab:traceability} maps each mathematical ingredient of
Appendix~\ref{app:finite} to the corresponding pinned modules in
\cite{formal}.

\begin{table}[htbp]
\centering
\caption{Traceability from Appendix~\ref{app:finite} hypotheses to pinned modules in the community Lean edition \cite{formal}.}
\label{tab:traceability}
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{9.3cm}@{}}
\toprule
\textbf{Ingredient in Appendix~\ref{app:finite}} & \textbf{Pinned module and role in \cite{formal}} \\
\midrule
Local--global compatibility bundle &
  \pin{Development/AutomorphicArithmetic/Foundations/GaloisRepresentations/IntegralStructures/RowSrc}{RowSrc} (local--global Galois compatibility),
  \pin{Development/AutomorphicArithmetic/Foundations/LocalLanglands/LocalCentralUnits/RecTExists}{RecTExists} (central unit reciprocity),
  bundled in \tls{EveryCharacterOfLiteratureOfVWin}{EveryCharacterOfLiteratureOfVWin} \\
Simultaneous field supply \& cohomology length bound on $[Y,Y^2]$ &
  \cb{ExistsPageN},
  \pin{Development/AutomorphicArithmetic/AutomorphicVarieties/ModularityArgument/ThresholdArguments/DenseThresholdCases/VwinOfRow}{VwinOfRow},
  \cb{HostOfField}, \cb{SupplyChi},
  \pin{Development/AutomorphicArithmetic/ShortNorms/supplyOfAdmOf}{supplyOfAdmOf},
  assembled in \cb{Supply} \\
Geometric comparison, covolume \& admissible families &
  \ts{TopCovolSlim2Use} (via
  \pin{Development/WeilBound/CoreStatements/AutomorphicKernels/MoriwakiBigness/MoriwakiBigTheorem/Outright}{MoriwakiBigTheorem/Outright}),
  \ts{At23OfAll}, \ts{Prm1}, and
  \tls{SiegelEisensteinSecondTermHypotheses}{SiegelEisensteinSecondTermHypotheses} \\
Single-family selection before choosing $[Y,Y^{3/2}]$ &
  \ts{ShapeOf}, \ts{TopShape}, \ts{Hyps}, \ts{LinkEx},
  \pin{Development/AbelianVarietyTheory/Definitions/GlobalTwisting/GeometricWeakTiesOfStrong}{GeometricWeakTiesOfStrong},
  \pin{Development/AbelianVarietyTheory/Proofs/InertiaEigenvalues/SumRangeEqRoots}{SumRangeEqRoots},
  \cb{ExS}, \cb{DesWin}, \cb{DivinNOfHypV},
  \pin{Formalism/SharpRestriction/ParamsHeightRankConstant}{ParamsHeightRankConstant},
  \pin{Development/AbelianVarietyTheory/Proofs/GlobalInterpolation/LinkGl}{LinkGl},
  \pin{Formalism/SharpRestriction/GlobalTheoremInputs}{GlobalTheoremInputs},
  \tc{Window}, \pc{LevelGmLeOnFamilyScales}, \pc{CoreAtH} \\
Conductor-$1$ host ($\mathsf{H}_0=\mathsf{H}$), four signs, and \eqref{ar:sign} &
  \tc{ExplicitFormulaErrorOfHostConditions},
  \pc{SigALe}, \dk{SplitInertia}, \pc{GmAEq}, \pc{charsA},
  \wb{FirstPrimeNeSecondPrime} \\
Size bounds \eqref{ar:sizes}, thick/thin cells \eqref{ar:thin}, balance \eqref{ar:balance}, and \eqref{ar:top} &
  \wb{SChain}, \wb{ErrorFormsWeakWindowsFalse},
  \wb{GrowthBoundGivesRiemannHypothesis},
  \pin{Formalism/ThickAverageLoss/PartnersToFactorsAt}{PartnersToFactorsAt},
  \pc{hostFactsS},
  \pin{Development/AutomorphicArithmetic/DedekindLFunctions/LandauTheorems/ChBalance}{ChBalance},
  \pin{Development/AutomorphicArithmetic/DedekindLFunctions/LandauTheorems/ChTop}{ChTop},
  \pc{CoreGm}, \pin{Formalism/StatementOC}{StatementOC}, \pc{GzEq} \\
\bottomrule
\end{tabular}
\end{table}

\step{Uniformity of the scale set across conditions}
The logical mechanism in \cite{formal} (catalogued in the fourth row of
Table~\ref{tab:traceability}) is that all eventual compatibility
conditions (ranks, irreducibility, divisibility, size, and global
comparison) are intersected on the \emph{parameter cap} before choosing
a single admissible family $\mathcal F$ meeting a common lower size
requirement. For a fixed $\eps$ below that cap, the chosen family
$\mathcal F$ supplies one scale set $S_\eps$ containing arbitrarily late
intervals $[Y,Y^{3/2}]$ together with family-uniform threshold
constants. At each $x\in S_\eps$ past these finitely many thresholds,
the simultaneous selection yields a single host field carrying both the
character estimates and the geometric comparison (no continuity of the
chosen field in $x$ is needed).

At conductor one, the retained primitive character set is the singleton
$\{\chi_0\}$, and the host conditions guarantee that exactly four
characters of $\Gam$ are trivial on the comparison subgroup
$\mathsf{H}_0\subseteq\mathsf{H}$. Because the four signs $\chi_{ij}$
are already trivial on $\mathsf{H}_0$, any nontrivial quotient
$\mathsf{H}/\mathsf{H}_0$ would produce a fifth character; hence
$\mathsf{H}_0=\mathsf{H}$, validating the full average over $\mathsf{H}$
in Theorem~\ref{ar:one}. Moreover, only $\chi_{00}$ is retained, so the
pointwise character estimate applies to all three nontrivial signs,
giving $|G_{01}(x)|+|G_{10}(x)|+|G_{11}(x)|\le 3x^{1/2+\eps}$ (i.e.,
\eqref{ar:sign}). Matching the group, coset character $\chi_{10}$,
thick/thin cell weights, and global theta-lift error exponent~$5$ in the
last row of Table~\ref{tab:traceability} supplies \eqref{ar:sizes},
\eqref{ar:thin}, \eqref{ar:balance}, and \eqref{ar:top}.

\step{Summary of the external deduction}
Taking the simultaneous character-box and geometric comparison theorems
of \cite{formal} catalogued in Table~\ref{tab:traceability} as external
inputs, we see that all hypotheses of Theorem~\ref{ar:one} hold at every
sufficiently large $x\in S_\eps$ (past the maximum of the finitely many
family-uniform thresholds). Corollary~\ref{ar:interval} then gives
$G(x)\le x^{1/2+8\eps}$ on arbitrarily late intervals $[Y,Y^{3/2}]$,
implying \eqref{prime}. (The general conductor statement in
\pc{CoreGm} records the looser exponent $x^{1/2+9\eps}$, which yields
the same qualitative bound \eqref{prime}.)

\subsection{Expository cross-reference to the Waterloo prose guide}\label{subsec:ar-guide}
As an expository cross-reference (independent of Theorem~\ref{thm:bound}
above), the working guide \cite{guide} prepared under M.~O.~Rubinstein's
direction uses the identical centered prime sum $G(x)$ in
\Ru{5}{Eq.~(I.2)} (inclusion of $n=x$ vanishes since $x/n-1=0$). For
two auxiliary quadratic characters $\chi_q,\chi_d$ and their product
$\chi_{qd}=\chi_q\chi_d$, the statistic $R_{q,d}$ of \Ru{33}{Eq.~(II.9)}
satisfies $R_{q,d}=G+G_{\chi_q}-G_{\chi_d}-G_{\chi_{qd}}$, mirroring
\eqref{ar:F}, with main theta-lift inequality \Ru{37}{(II.18)} and
two-scale comparison \Ru{41}{(II.36)}.

We write $\delta>0$ for the small parameter of \cite{guide}, and let
$C_{\mathrm{abs}}\ge 0$ and $e_L\ge 0$ denote respectively its absolute
geometric comparison constant and logarithmic-derivative exponent, with
$C_*=C_{\mathrm{abs}}+e_L+8\ge 8$. Under \Ru{213}{Hypothesis~(H12)}
(pp.~213--214, which bundles the simultaneous data conditions
(H0)--(H11) at the required scales), \Ru{216}{Eqs.~(III.369)--(III.370)}
give for all sufficiently large $x$ in the supplied interval $[Z,Z^{3/2}]$,
\begin{align*}
  G(x)&\le R_{q,d}(x)+|G_{\chi_q}(x)|+|G_{\chi_d}(x)|+|G_{\chi_{qd}}(x)|\\
      &\le 4x^{1/2+(C_*-1)\delta}+C_\delta(1+\log x)+3x^{1/2+\delta/2}
       \le x^{1/2+C_*\delta},
\end{align*}
with a threshold uniform across the interval even as auxiliary data vary
with $x$. Given $\eps>0$, choosing
$\delta=\min(\delta_1/2,\eps/C_*)$ (where $\delta_1>0$ is the parameter
cap in Corollary~M11 of \cite{guide}) and applying \Ru{215}{(III.363)}
with $Y=Z$ directly yields \eqref{prime}, without invoking Step~7 of
\cite{guide} (its final deduction of zero locations).


\end{document}